\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{xcolor}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Yau's Nodal Conjecture Holds on Smooth Surfaces with Boundary},
  pdfauthor={Dave Goel}
}

\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Open Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Yau's Nodal Conjecture on Smooth Surfaces with Boundary]{Yau's Nodal Conjecture Holds\\ on Smooth Surfaces with Boundary}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25323554}{December 17, 2026, 21:08 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/DVBHF.NXZUU}{mathpreprints.org/DVBHF.NXZUU}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
In 1982 Yau asked whether the zero set of a Laplace eigenfunction with eigenvalue $\lambda$ has size comparable to $\sqrt{\lambda}$. For smooth metrics the lower bound is known in all dimensions, but the upper bound can fail from dimension three on. We prove that the upper bound, length at most $C\sqrt{\lambda}$, holds on every compact smooth Riemannian surface with $C^{1,1}$ boundary. One constant, which depends only on the surface, covers Dirichlet, Neumann, and nonnegative Robin conditions, even when the condition changes from one boundary component to the next. Earlier sharp upper bounds are for real-analytic metrics, flat domains, or surfaces without boundary. In the proof we add one variable to make the eigenfunction harmonic. A three-dimensional frequency function then controls its growth near the boundary, and inside the surface we convert that growth into length. Our argument also handles variable Robin weights, smooth Schr\"odinger operators, and fixed Robin coefficients of either sign on $C^{2,1}$ boundaries.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]
\item \textbf{2026-12-17, 21:08 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25323554}{doi:10.5281/zenodo.25323554} (latest \href{https://doi.org/10.5281/zenodo.25323553}{25323553}) $\cdot$ \href{https://github.com/david44hello/paper_yau-nodal-conjecture-surfaces-boundary/tree/v1}{GitHub v1} $\cdot$ \href{https://mathpreprints.org/DVBHF.NXZUU/mv1/}{MathPreprints} $\cdot$ \href{https://hexagonmath.org/2612.03673}{Hexagon 2612.03673}
\item \textbf{2026-12-23, 01:22 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25548351}{doi:10.5281/zenodo.25548351} $\cdot$ \href{https://github.com/david44hello/paper_yau-nodal-conjecture-surfaces-boundary/tree/v2}{GitHub v2}
\item \textbf{2026-12-24, 04:42 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25578934}{doi:10.5281/zenodo.25578934} $\cdot$ \href{https://github.com/david44hello/paper_yau-nodal-conjecture-surfaces-boundary/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean~4 source: \url{https://github.com/david44hello/paper_yau-nodal-conjecture-surfaces-boundary/tree/main/lean}}

\section{Introduction}\label{sec:1}

An eigenfunction $u$ of the Laplacian on a compact surface, $-\Delta_g u = \lambda u$, oscillates on the length scale $\lambda^{-1/2}$. Its zero set, the nodal set, is a union of curves, and we expect its length to be of order $\sqrt{\lambda}$. On compact surfaces this is Problem~74 in Yau's 1982 list \cite{Yau82}. Br\"uning \cite{Bru78} had proved the lower bound on closed surfaces, and Yau asked for an upper bound of the same order. Soon both bounds were studied on closed manifolds of every dimension $n$, in the form
\[
c\sqrt{\lambda} \le \mathcal{H}_g^{n-1}(\{u = 0\}) \le C\sqrt{\lambda}.
\]
For smooth metrics the lower bound holds in all dimensions \cite{Bru78, Log18b}. The upper bound holds on closed surfaces \cite{Ope26}, but in every dimension $n \ge 3$ there are closed smooth manifolds where it fails \cite{Ope26b, Ope26c}. For $n \ge 4$ we also find examples with boundary in Proposition~\ref{prop:7.1}. Dimension two is thus the natural setting for the upper bound, and in this paper we prove it for smooth surfaces with boundary, with one constant for all Dirichlet, Neumann, and nonnegative Robin conditions.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_robin_parameter.pdf}
\caption{Where the sharp upper bound $\mathcal{H}_g^1(Z_u) \le C\sqrt{\lambda}$ is known for the condition $\partial_\nu u + \mu u = 0$ on a surface with boundary, for large $\lambda$. Gray: we know of no sharp bound. Pale: earlier work, for flat domains \cite{Zhu23, LMNN21, Faz24, CY24, LTY26} and for analytic surfaces \cite{DF90b, Zhu23}. Bold: Theorems~\ref{thm:1.1} and~\ref{thm:1.4}(b). For $\mu \ge 0$ each bold cell contains the earlier results of its row. For $\mu < 0$ our constant depends on a bound for $\mu$; in the analytic case \cite{Zhu23} has the stronger bound $C(|\mu| + \sqrt{\lambda})$.}
\label{fig:landscape}
\end{figure}

Let $(M, g)$ be a compact connected smooth two-dimensional Riemannian manifold with nonempty $C^{1,1}$ boundary $\partial M$, where the metric $g$ is $C^\infty$ up to $\partial M$. Write $\Delta_g = \operatorname{div}_g \nabla_g$ for the negative-definite Laplace--Beltrami operator, $\nu$ for the outward $g$-unit normal along $\partial M$, and $Z_u := \{x \in M^\circ : u(x) = 0\}$ for the interior nodal set of a real function $u$ on $M$, measured by one-dimensional Riemannian Hausdorff measure $\mathcal{H}_g^1$.

Let $\Gamma_1, \dots, \Gamma_m$ be the connected components of $\partial M$. For $\boldsymbol{\mu} = (\mu_1, \dots, \mu_m) \in [0, \infty]^m$ consider
\begin{equation}\label{eq:1.1}
-\Delta_g u = \lambda u \quad \text{in } M^\circ, \qquad \mathcal{B}_{\mu_j} u = 0 \quad \text{on } \Gamma_j \quad (j = 1, \dots, m),
\end{equation}
where $\mathcal{B}_{\mu} u := \partial_\nu u + \mu u$ for $\mu < \infty$ (Neumann if $\mu = 0$, Robin if $\mu > 0$) and $\mathcal{B}_\infty u := u$ (Dirichlet).

In weak form, an eigenfunction $u \in H^1(M)$ of \eqref{eq:1.1} belongs to the closed subspace $H^1_{\Gamma_D}(M) := \{w \in H^1(M) : w|_{\Gamma_j} = 0 \text{ whenever } \mu_j = \infty\}$ and satisfies
\begin{equation}\label{eq:1.2}
\int_M \langle \nabla_g u, \nabla_g \varphi \rangle_g \, d\operatorname{vol}_g + \sum_{\substack{j=1 \\ \mu_j < \infty}}^m \mu_j \int_{\Gamma_j} u \varphi \, d\sigma_g = \lambda \int_M u \varphi \, d\operatorname{vol}_g \qquad \forall \varphi \in H^1_{\Gamma_D}(M).
\end{equation}
By elliptic regularity, $u \in C^\infty(M^\circ) \cap H^2(M)$, and $u \in C^{1,\alpha}(\overline{M})$ for all $\alpha \in (0, 1)$.

\begin{theorem}[Yau's upper bound on surfaces with $C^{1,1}$ boundary]\label{thm:1.1}
Let $(M, g)$ be a compact connected smooth Riemannian surface with nonempty $C^{1,1}$ boundary $\partial M = \bigsqcup_{j=1}^m \Gamma_j$, where $g \in C^\infty(\overline{M})$. There is a constant $C(M, g)$ such that for all $\lambda > 0$ and all $\boldsymbol{\mu} \in [0, \infty]^m$, every nontrivial real eigenfunction $u$ of \eqref{eq:1.1} with eigenvalue $\lambda$ satisfies
\begin{equation}\label{eq:1.3}
\mathcal{H}_g^1\bigl(\{x \in M^\circ : u(x) = 0\}\bigr) \le C(M, g)\sqrt{\lambda}.
\end{equation}
\end{theorem}

We get the same constant $C(M, g)$ for all Dirichlet problems ($\mu_j \equiv \infty$), all Neumann problems ($\mu_j \equiv 0$), and all nonnegative Robin problems uniformly in the parameter. The same constant works when the condition changes from one component $\Gamma_j$ to another; within one component the condition does not change. The matching lower bound for large $\lambda$ is known, and we state both bounds together in Corollary~\ref{cor:1.5}.

\subsection{Earlier Work and the Obstacle at a Curved Boundary}

For real-analytic metrics, Donnelly and Fefferman proved both bounds, first on closed manifolds \cite{DF88} and later on manifolds with real-analytic boundary for Dirichlet and Neumann eigenfunctions \cite{DF90b}. Without analyticity, Br\"uning \cite{Bru78} proved the lower bound on closed surfaces and Logunov \cite{Log18b} proved it in all dimensions. On manifolds with boundary, Ariturk \cite[Theorem~1.1]{Ari13} had earlier found weaker lower bounds, of order $\lambda^{1/6}$ on surfaces.

Upper bounds without analyticity are harder. On closed smooth surfaces, Donnelly and Fefferman \cite{DF90a} and Dong \cite{Don92} proved $C\lambda^{3/4}$, and Logunov and Malinnikova \cite{LM18} improved the exponent to $3/4 - \beta$ for a small $\beta > 0$. The sharp bound $C\sqrt{\lambda}$ on closed smooth surfaces was reached in \cite{Ope26}, with the growth-to-length comparison of Roy-Fortin \cite{RF15a, RF15b} that goes back to Nazarov, Polterovich, and Sodin \cite{NPS05}. In higher dimensions, Hardt and Simon \cite{HS89} proved $C\lambda^{C\sqrt{\lambda}}$ and Logunov \cite{Log18a} proved a polynomial bound. For some smooth metrics in dimension $n \ge 3$ the sharp bound fails: there are examples on $S^3$ and $S^2 \times \mathbb{T}^2$ \cite{Ope26b}, and examples on $S^4 \times S^1$ whose nodal volume exceeds $\sqrt{\lambda}$ by a positive power of $\lambda$ \cite{Ope26c}.

Flat domains are a separate case, since the Euclidean Laplacian is analytic in the interior. Logunov, Malinnikova, Nadirashvili, and Nazarov \cite{LMNN21} proved the sharp Dirichlet bound on $C^1$ domains. Fazliani \cite{Faz24} and Chen and Yang \cite{CY24} proved it for Neumann eigenfunctions on $C^{1,1}$ domains, and H.~Liu, Tian, and Yang \cite{LTY26} proved it for all positive Robin parameters uniformly. For Robin parameters $\mu$ of either sign, Zhu \cite{Zhu23} proved the bound $C(|\mu| + \sqrt{|\lambda|})$ for large $|\mu|$ or $|\lambda|$ on analytic domains and analytic manifolds with boundary. In dimension $n \ge 3$ the same paper has the bound $C(|\mu| + \sqrt{|\lambda|})^\beta$ with some $\beta > 1$ on smooth domains and smooth compact manifolds with boundary. These papers also build on work of F.~Liu, Tian, and Yang \cite{LTY24}, Li and Wang \cite{LW23}, and Garofalo and Lin \cite{GL87}. For Steklov eigenfunctions, which are harmonic functions with $\partial_\nu u = \sigma u$ on $\partial M$, we refer to \cite{Dec24, XZ26}.

Apart from the analytic case, we know of no sharp upper bound for curved surfaces with boundary in the literature. In Figure~\ref{fig:landscape} we compare the earlier results with ours.

On a curved smooth surface with a $C^{1,1}$ boundary, neither the method for flat domains nor the one for closed surfaces works by itself. The proofs for flat domains rely on the Donnelly--Fefferman bound for analytic metrics inside small interior cubes \cite[eq.~(4.2)]{LTY26}, which is not available when the metric is merely smooth. The proof for closed surfaces \cite{Ope26} uses isothermal charts, in which $g = p\,(dx_1^2 + dx_2^2)$, and its Carleman estimate needs a bounded gradient of the conformal factor $p$.

If the boundary is $C^{2,\alpha}$ ($0 < \alpha < 1$), flattening it conformally and reflecting produces a new conformal factor that is still Lipschitz, which is enough for the Carleman estimate in \cite{Ope26}. Hence the closed-surface method, with small changes, handles Dirichlet and Neumann conditions on $C^{2,\alpha}$ boundaries, even when the condition differs from one component to another. Once the boundary is only $C^{1,1}$, however, the second derivatives of the flattening map, and with them the gradient of the new factor, are in general unbounded. Robin conditions leave a boundary term containing $\mu$, however smooth the boundary is. That is why $C^{1,1}$ boundaries and uniform Robin bounds need a different argument.

Our way around this obstacle is never to reflect the two-dimensional equation. Following \cite{LTY26}, we reflect only the harmonic lift $e^{\sqrt{\lambda}\,t}u(x)$ in three dimensions, where Lipschitz coefficients are already enough for the frequency function, while inside the surface we stay in smooth isothermal charts of a slightly larger surface. The two parts meet on small squares $Q_0$ inside $M$ near $\partial M$, where we prove, in Theorem~\ref{thm:1.2}(a),
\[
\mathcal{H}^1(Q_0 \cap Z_u)
\le C\ell_0^2 \sqrt{\lambda} + C\ell_0\bigl(1 + E(Q_0, 0)\bigr)
\]
for every side $\ell_0 \le 1$ and every size of the growth $E(Q_0, 0)$, defined in \eqref{eq:1.4} as the log-ratio of the $L^2$ norms of $u$ on a large and on a small disk around $Q_0$. When we sum over all squares, the first term adds up to at most $C\sqrt{\lambda}$ times the area, and the second term is linear in the growth, so the three-dimensional doubling bound controls its sum.

\subsection{Idea of the Proof}\label{sec:idea}

Let us sketch how the proof of Theorem~\ref{thm:1.1} works (see Figure~\ref{fig:bridge}). Put $k = \sqrt{\lambda}$ and consider the harmonic lift
\[
h(x, t) = e^{kt} u(x) \qquad \text{on } M \times \mathbb{R},
\]
whose zero set is $Z_u \times \mathbb{R}$. After we straighten $\partial M$ in a collar, we reflect $h$ evenly for Neumann and Robin conditions and oddly for Dirichlet. Because the reflected equation has Lipschitz coefficients and, for Robin conditions, a boundary term with a good sign, its frequency function is almost monotone uniformly in the Robin parameter. The doubling index of $h$ on a ball is the logarithm of the quotient of $\max |h|$ on the doubled ball and $\max |h|$ on the ball itself. Chaining three-ball inequalities shows that this index is at most $C(1 + k)$ on all small balls. For a cube $Q$, write $\mathcal{N}(Q)$ for the largest index among balls centered in $Q$ whose radius is at most a fixed multiple of its side.

\begin{figure}[b]
\centering
\includegraphics[width=\textwidth]{figures/fig2_boundary_cubes.pdf}
\caption{A vertical section through the boundary cubes, drawn with $J = 3$ for the zero set $Z_u$ (blue) of a sum of four waves with Neumann condition. Only the half $s \ge 0$ of each cube is shown. When the next generation of cubes is removed from a cube $Q$, the layer $U(Q)$ remains. Cubes without zeros are discarded. The label ``index at most half'' marks the cube of Lemma~\ref{lem:4.4} schematically. Each layer is covered by squares $Q_0$ whose larger disks (dashed, not to scale) stay away from the boundary.}
\label{fig:bridge}
\end{figure}

Now take a small cube $Q$ of side $\ell$ centered on $\partial M$ and split it into $J^3$ smaller cubes, where $J$ is a fixed large odd integer, keeping the $J^2$ cubes that meet $\partial M$ as the next generation. None has a larger index than $Q$. If $\mathcal{N}(Q)$ is large, then at least one of them has at most half that index. If $\mathcal{N}(Q)$ is bounded, then at least one of them has no zeros inside $M$ and can be dropped. If we assign each cube $Q$ the weight $(1 + \mathcal{N}(Q))\,\ell^2$, then in either case the sum of weights shrinks by a fixed factor from one generation to the next, so the sum over all generations is at most a constant times the initial weight.

Once we remove the next generation from $Q$, the layer that remains lies at distance comparable to $\ell$ from $\partial M$. Around each of its points a disk of radius comparable to $\ell$ stays inside $M$, and there we have smooth isothermal coordinates. On a square $Q_0$ of side $\ell_0$ comparable to $\ell$, the doubling index of $h$ controls the growth of $u$ itself,
\[
E(Q_0, 0) \le C + k\ell_0 + C\,\mathcal{N}(Q),
\]
since on a $t$-interval of half-length $\ell_0$ the function $e^{kt}$ stays within a factor $e^{k\ell_0}$ of its value at the midpoint, and this value drops out of the ratio. Theorem~\ref{thm:1.2}(a) then converts this growth into length: the zero set of $u$ inside the layer of $Q$ has length at most $Ck\ell^2 + C\ell\,(1 + \mathcal{N}(Q))$.

Integrating over the $t$-interval of $Q$ (of length $\ell$) produces $Ck\ell^3$, which is comparable to $k$ times the volume of the layer, plus $C(1 + \mathcal{N}(Q))\,\ell^2$, which is comparable to the weight of $Q$. As we sum over all layers, the volume terms add up to at most $Ck$ and the weights add up to at most a constant times the first weight, which is again at most $C(1 + k)$. Away from $\partial M$, we invoke Theorem~\ref{thm:1.2}(b) on compact subsets of the interior. Finally, any eigenfunction with zeros has $\lambda$ bounded below by the first positive Neumann eigenvalue, which lets us absorb the additive constant.

While Section~\ref{sec:3} follows \cite{Ope26} and Section~\ref{sec:4} follows \cite{LTY26}, two steps here are new. First, we prove Theorem~\ref{thm:1.2}(a) for squares of arbitrary side and arbitrary initial growth with a linear bound in the growth. In \cite{Ope26} the initial growth is bounded; here we treat separately the paths in the subdivision tree on which the growth starts large. Second, on each layer we pass from the three-dimensional doubling index to the two-dimensional growth, and this step needs no analyticity. Since we reflect only the lift, the two-dimensional equation keeps its smooth coefficients, and Theorem~\ref{thm:1.2}(a) applies to it.

\subsection{Further Results}

Our second main result is the local inequality between length and growth behind Theorem~\ref{thm:1.1}. For solutions of $\Delta_g u + \lambda u = 0$, it shows that on a compact part of any smooth surface the zero set has length at most a constant times the sum of $1 + \sqrt{|\lambda|}$ and the log-growth of $u$. Let $\Omega \subset \mathbb{R}^2$ be a connected open planar domain, let $p \in C^\infty(\Omega)$ satisfy $0 < p_- \le p(x) \le p_+$ and $\|\nabla p\|_{L^\infty(\Omega)} \le \Lambda_p$, and keep the fixed disk ratio $R = 1000$ of~\cite{Ope26}. For any closed coordinate square $Q_0 \subset \Omega$ of side $\ell_0$ and center $x_{Q_0}$ with $D_{2R\ell_0}(x_{Q_0}) \subset \Omega$ (so $D_{R\ell_0}(x_{Q_0}) \Subset \Omega$), we define the unweighted logarithmic $L^2$-growth
\begin{equation}\label{eq:1.4}
E(Q_0, 0) := \log \frac{\|u\|_{L^2(D_{R\ell_0}(x_{Q_0}))}}{\|u\|_{L^2(D_{\ell_0}(x_{Q_0}))}},
\end{equation}
where $D_r(x)$ is the open Euclidean disk of radius $r$ centered at $x$ and the norms are unnormalized Euclidean $L^2$ norms.

\begin{theorem}[Length and growth inside a surface]\label{thm:1.2}
\leavevmode
\begin{enumerate}
\item[(a)] Let $\Omega \subset \mathbb{R}^2$ be a connected open domain, let $p \in C^\infty(\Omega)$ satisfy $0 < p_- \le p(x) \le p_+$ and $\|\nabla p\|_{L^\infty(\Omega)} \le \Lambda_p$, let $V \in C^\infty(\Omega; \mathbb{R})$ satisfy $\|V\|_{W^{1,\infty}(\Omega)} := \|V\|_{L^\infty(\Omega)} + \|\nabla V\|_{L^\infty(\Omega)} < \infty$, and let $\lambda \in \mathbb{R}$. Set $k_{\lambda, V} := \sqrt{|\lambda| + 1 + \|V\|_{W^{1,\infty}(\Omega)}} \ge 1$. There exists a finite constant $C = C(p_+, \Lambda_p) > 0$, independent of $\lambda$, $V$, $u$, $\ell_0$, and $E(Q_0, 0)$, such that every nonzero real solution $u \in C^\infty(\Omega)$ of
\begin{equation}\label{eq:1.5}
\Delta u + p(x)\bigl(\lambda - V(x)\bigr) u = 0 \qquad \text{in } \Omega
\end{equation}
and every closed coordinate square $Q_0 \subset \Omega$ of arbitrary side $\ell_0 \in (0, 1]$ satisfying $D_{2R\ell_0}(x_{Q_0}) \subset \Omega$ obey
\begin{equation}\label{eq:1.6}
\mathcal{H}^1(Q_0 \cap Z_u) \le C \ell_0^2 k_{\lambda, V} + C \ell_0 \bigl(1 + E(Q_0, 0)\bigr).
\end{equation}
When $V \equiv 0$ and $\lambda > 0$, the same bound holds with $k_{\lambda, V}$ replaced by $\sqrt{\lambda}$.

\item[(b)] Let $(M, g)$ be any smooth connected Riemannian surface (possibly noncompact, incomplete, or with a boundary of any kind), and let $\emptyset \neq K \Subset U \Subset M^\circ$ be a compact subset inside a relatively compact connected open neighborhood $U$. There are constants $\Lambda \ge 1$ and $\ell_* \in (0, 1]$, depending only on $(K, U, g)$, with the following property. Let $\ell_0 \in (0, \ell_*]$, and put $r_0 := \ell_0 / \Lambda$ and $r_1 := \Lambda R \ell_0$. Then $B_g(x, r_1) \Subset U$ for all $x \in K$, and there is a constant $C = C(K, U, g, \ell_0) > 0$ such that for every $\lambda \in \mathbb{R}$ and every $V \in C^\infty(U; \mathbb{R})$ with $\|V\|_{W^{1,\infty}_g(U)} < \infty$, every nonzero real solution of $-\Delta_g u + V u = \lambda u$ in $U$ obeys
\begin{equation}\label{eq:1.7}
\mathcal{H}_g^1(K \cap Z_u) \le C\left(k_{\lambda, V, U} + \sup_{x \in K} \log \frac{\|u\|_{L^2(B_g(x, r_1))}}{\|u\|_{L^2(B_g(x, r_0))}}\right),
\end{equation}
where $k_{\lambda, V, U} := \sqrt{|\lambda| + 1 + \|V\|_{W^{1,\infty}_g(U)}}$.
\end{enumerate}
\end{theorem}

Notice that \eqref{eq:1.7} is linear in the log-growth, and that it needs neither compactness of $M$, nor boundary regularity, nor analyticity. On squares of fixed size with $E(Q_0, 0) \le C\sqrt{\lambda}\,\ell_0$, part~(a) with $V \equiv 0$ already follows from \cite[Theorem~5.5 and Lemma~6.2]{Ope26}. Next we allow a variable positive weight in the Robin condition.

\begin{theorem}[Variable Robin weights]\label{thm:1.3}
Let $(M, g)$ be a compact connected smooth Riemannian surface with nonempty $C^{1,1}$ boundary $\partial M = \bigsqcup_{j=1}^m \Gamma_j$, and let $\sigma \in C^{0,1}(\partial M)$ be a strictly positive Lipschitz function ($\min_{\partial M} \sigma \ge \sigma_0 > 0$). There is a constant $C(M, g, \sigma)$ such that for all $\lambda > 0$ and all $\boldsymbol{\alpha} = (\alpha_1, \dots, \alpha_m) \in [0, \infty]^m$, every nontrivial real eigenfunction of $-\Delta_g u = \lambda u$ in $M^\circ$ with boundary condition $\partial_\nu u + \alpha_j \sigma(x) u = 0$ on $\Gamma_j$ (for $\alpha_j < \infty$) and $u = 0$ on $\Gamma_j$ (for $\alpha_j = \infty$) satisfies
\begin{equation}\label{eq:1.8}
\mathcal{H}_g^1(Z_u) \le C(M, g, \sigma)\sqrt{\lambda}.
\end{equation}
\end{theorem}

In the proof we also get a doubling bound for the lift of $u$ that is uniform in $\boldsymbol{\alpha}$. We can apply it at all small scales, so the vanishing order of $u$ at every point of $\overline{M}$, which is the largest $N$ with $u = O(r^N)$ at distance $r$, is at most $C(1 + \sqrt{\lambda})$. For constant Robin coefficients in dimension at least three, Li and Wang \cite[Theorem~1.2]{LW23} proved such uniform bounds and left variable coefficients open. On surfaces we cover all weights $\alpha_j \sigma$ for a fixed function $\sigma$.

Next we allow a smooth potential and Robin coefficients of either sign.

\begin{theorem}[Schr\"odinger operators and Robin coefficients of either sign]\label{thm:1.4}
\leavevmode
\begin{enumerate}
\item[(a)] Let $(M, g)$ be a compact connected smooth Riemannian surface with nonempty $C^{1,1}$ boundary $\partial M = \bigsqcup_{j=1}^m \Gamma_j$, let $V \in C^\infty(\overline{M})$ be real-valued, and let $\sigma \in C^{0,1}(\partial M)$ satisfy $\sigma \ge \sigma_0 > 0$. There is a constant $C(M, g, V, \sigma)$ such that for all $\lambda \in \mathbb{R}$ and all $\boldsymbol{\alpha} \in [0, \infty]^m$, every nontrivial real eigenfunction of
\begin{equation}\label{eq:1.9}
-\Delta_g u + V(x) u = \lambda u \quad \text{in } M^\circ, \qquad \mathcal{B}_{\alpha_j \sigma} u = 0 \quad \text{on } \Gamma_j \quad (j = 1, \dots, m)
\end{equation}
satisfies
\begin{equation}\label{eq:1.10}
\mathcal{H}_g^1(Z_u) \le C(M, g, V, \sigma)\bigl(1 + \sqrt{\lambda_+}\bigr), \qquad \lambda_+ := \max\{\lambda, 0\}.
\end{equation}

\item[(b)] Suppose in addition that $\partial M$ is $C^{2,1}$ and $\tau \in C^{1,1}(\partial M)$ is any fixed real-valued function of arbitrary sign (including any fixed negative constant $\tau \equiv \mu < 0$). Let $\partial M = \Gamma_D \sqcup \Gamma_R$ be any partition into unions of connected components. There is a constant $C(M, g, V, \tau)$ such that for all $\lambda \in \mathbb{R}$, every nontrivial real eigenfunction of $-\Delta_g u + V(x) u = \lambda u$ in $M^\circ$ with $u = 0$ on $\Gamma_D$ and $\partial_\nu u + \tau(x) u = 0$ on $\Gamma_R$ satisfies
\begin{equation}\label{eq:1.11}
\mathcal{H}_g^1(Z_u) \le C(M, g, V, \tau)\bigl(1 + \sqrt{\lambda_+}\bigr).
\end{equation}
\end{enumerate}
\end{theorem}

When $V$ is arbitrary or $\tau$ is negative, we cannot drop the additive $1$ in \eqref{eq:1.10}--\eqref{eq:1.11}. Although the spectrum stays discrete for fixed $(M, g, V, \tau)$, eigenfunctions with $Z_u \neq \emptyset$ already appear at $\lambda \le 0$. On the unit disk with $V \equiv 0$ and $\tau \equiv -1$, the function $u(x_1, x_2) = x_1$ has $\lambda = 0$. On any surface, subtracting a large constant $c$ from $V$ moves higher Neumann eigenvalues below zero.

When $V \equiv 0$ and $\mu_j \ge 0$ as in Theorems~\ref{thm:1.1} and~\ref{thm:1.3}, however, any eigenfunction with $Z_u \neq \emptyset$ satisfies
\[
\lambda \ge \lambda_2^{\mathrm{Neu}}(M, g) > 0,
\qquad
1 + \sqrt{\lambda} \le C(M, g)\sqrt{\lambda}.
\]
So the additive constant can be absorbed. We prove the first inequality at the end of Section~\ref{sec:5}.

\begin{corollary}[Both bounds for large eigenvalues]\label{cor:1.5}
Let $(M, g)$ be as in Theorem~\ref{thm:1.1}. There are constants $c, C, \lambda_0 > 0$, depending only on $(M, g)$, such that every eigenfunction $u$ of \eqref{eq:1.1} with $\lambda \ge \lambda_0$ and any $\boldsymbol{\mu} \in [0, \infty]^m$ satisfies
\[
c\sqrt{\lambda} \le \mathcal{H}_g^1(Z_u) \le C\sqrt{\lambda}.
\]
\end{corollary}

\begin{proof}
The upper bound is Theorem~\ref{thm:1.1}, and the lower bound is Logunov's local theorem \cite[Theorem~1.1]{Log18b}. That result says that every solution of $\Delta_g u + \lambda u = 0$ in a geodesic ball $B$ of radius $1$ satisfies $\mathcal{H}_g^1(Z_u \cap B) \ge c\sqrt{\lambda}$ whenever $\lambda \ge \lambda_0$, where $c$ and $\lambda_0$ depend only on the metric and on $B$, with no boundary condition needed. We fix one ball $B \Subset M^\circ$ and scale the metric by a constant so that its radius is $1$.
\end{proof}

We need a threshold for the lower bound, since first Dirichlet and first positive Robin eigenfunctions have no zeros in $M^\circ$.

\begin{remark}[Bounded families of Robin coefficients]\label{rem:1.6}
In \eqref{eq:1.11} the constant depends on $\tau$ only through an upper bound for $\|\tau\|_{C^{1,1}(\partial M)}$. In particular, for each $\mu_* > 0$ one constant serves all constant coefficients $\tau \equiv \mu$ with $|\mu| \le \mu_*$. We prove this at the end of Appendix~\ref{app:D}.
\end{remark}

\subsection{Organization of the Paper}

In Section~\ref{sec:2} we set up the charts and the reflection. In Section~\ref{sec:3} we treat the interior and prove Theorem~\ref{thm:1.2}, and in Section~\ref{sec:4} we bound the growth near the boundary. In Section~\ref{sec:5} we combine both parts and prove Theorems~\ref{thm:1.1} and~\ref{thm:1.3}, and in Section~\ref{sec:6} we prove Theorem~\ref{thm:1.4}. We place the longer technical proofs in Appendices~\ref{app:A}--\ref{app:D}.

\section{The Atlas and the Boundary Collar}\label{sec:2}

Throughout this section, $(M, g)$ is a compact connected smooth surface with nonempty $C^{1,1}$ boundary $\partial M = \bigsqcup_{j=1}^m \Gamma_j$. We realize $M$ as a compact $C^{1,1}$ submanifold-with-boundary of a slightly larger smooth surface without boundary; in local smooth coordinates covering $\overline{M}$, the boundary $\partial M$ is a $C^{1,1}$ graph and $g_{ij} \in C^\infty(\overline{M})$.

\subsection{A Larger Surface and Its Isothermal Charts}
\label{sec:2.1}

Isothermal charts that are adapted to a $C^{1,1}$ boundary need not have a smooth conformal factor. We therefore extend $(M, g)$ across its boundary to a smooth surface $(\widehat{M}, \hat{g})$ and fix a finite smooth isothermal cover of $\overline{M}$:
\[
\overline{M} \Subset \widehat{M}, \qquad
\hat{g}|_{\overline{M}} = g, \qquad
\overline{M} \subset \bigcup_{\beta=1}^{N_0} W_\beta^0, \qquad
W_\beta^0 \Subset W_\beta.
\]
The next lemma records the uniform bounds on this cover.

\begin{lemma}[Extension and isothermal atlas]\label{lem:2.1}
There exists an open smooth Riemannian surface $(\widehat{M}, \hat{g})$ without boundary such that $\overline{M} \subset \widehat{M}$ is compactly contained, $\hat{g}|_{\overline{M}} = g$, and for any given smooth potential $V \in C^\infty(\overline{M})$ there exists $\widehat{V} \in C^\infty(\widehat{M})$ with $\widehat{V}|_{\overline{M}} = V$. There also exists a finite open cover $\{(W_\beta, \psi_\beta)\}_{\beta=1}^{N_0}$ of $\overline{M}$ by smooth isothermal coordinate charts $\psi_\beta : W_\beta \to \Omega_\beta \subset \mathbb{R}^2$ on $(\widehat{M}, \hat{g})$ and smaller compactly contained open sets $W_\beta^0 \Subset W_\beta$ still covering $\overline{M}$ such that:
\begin{enumerate}
\item In each chart $(W_\beta, \psi_\beta)$, the metric takes the diagonal conformal form $\hat{g} = p_\beta(x)(dx_1^2 + dx_2^2)$ with $p_\beta \in C^\infty(\overline{\Omega_\beta})$, satisfying uniform global bounds
\begin{equation}\label{eq:2.1}
0 < p_{\min} \le p_\beta(x) \le p_{\max}, \qquad \|\nabla p_\beta\|_{L^\infty(\Omega_\beta)} \le L_p \qquad (\beta = 1, \dots, N_0).
\end{equation}
\item Every chart map $\psi_\beta$ is uniformly bi-Lipschitz between $(W_\beta, d_{\hat{g}})$ and $(\Omega_\beta, |\cdot|)$ with a common constant $\Theta_0 \ge 1$, and there exists a Lebesgue number $\delta_{\mathrm{iso}} > 0$ such that every $\hat{g}$-geodesic ball $B_{\hat{g}}(x, \delta_{\mathrm{iso}})$ centered at $x \in \overline{M}$ lies inside $W_\beta^0$ for at least one $\beta \in \{1, \dots, N_0\}$.
\end{enumerate}
\end{lemma}

In Appendix~\ref{app:A} we prove Lemma~\ref{lem:2.1}: we extend $g$ and $V$ locally, patch the extensions with a partition of unity, and use compactness of $\overline{M}$.

By Lemma~\ref{lem:2.1}, on every interior square $Q_0 \subset \psi_\beta(W_\beta^0 \cap M^\circ)$ whose $2R$-dilated disk $D_{2R\ell_0}(x_{Q_0})$ stays in $\psi_\beta(W_\beta \cap M^\circ)$, we keep the same coefficient bounds $(p_{\min}, p_{\max}, L_p)$, no matter how close $Q_0$ is to $\partial M$ or how small $\ell_0$ is. On each such square $Q_0$, the PDE $-\Delta_g u + V u = \lambda u$ in $M^\circ$ reads in isothermal coordinates as
\begin{equation}\label{eq:2.2}
\Delta u + \bigl(\lambda p_\beta(x) - p_\beta(x) V(x)\bigr) u = 0,
\end{equation}
with $p_\beta, V \circ \psi_\beta^{-1} \in C^\infty(\overline{\Omega_\beta})$.

\subsection{The Boundary Collar}
\label{sec:2.2}

The lift of an eigenfunction lives on the product
\begin{equation}\label{eq:2.3}
D := M^\circ \times \mathbb{R}, \qquad \overline{D} = \overline{M} \times \mathbb{R}, \qquad \partial D = \partial M \times \mathbb{R}, \qquad \bar{g} := g \oplus dt^2,
\end{equation}
embedded inside $\widehat{D} := \widehat{M} \times \mathbb{R}$ with product metric $\hat{g} \oplus dt^2$. With $d = 3$ for the ambient dimension of $D$, the inward $\bar{g}$-unit normal to $\partial D$ at $(x, t) \in \partial M \times \mathbb{R}$ is $(-\nu(x), 0)$, independent of $t$. Since $\partial M$ is $C^{1,1}$ and $g \in C^\infty(\overline{M})$, we straighten $\partial D$ locally via a curved-surface version of the mollified normal collar map of~\cite{Faz24, LW23, LTY26}, keeping exact $\bar{g}$-orthogonality along the boundary and Lipschitz regularity of the pullback metric coefficients.

\begin{lemma}[Normal collar at a $C^{1,1}$ boundary]\label{lem:2.2}
For every boundary point $x_0 \in \partial M$ belonging to a component $\Gamma_j$, there exist an ambient smooth coordinate patch $(U_0, \xi)$ of $\widehat{M}$ around $x_0$, an open coordinate cylinder $U = I_{x_1} \times \mathbb{R} \times (-s_*, s_*) \subset \mathbb{R}^3$ (with coordinates $y = (z, s) = (x_1, t, s)$ symmetric about $\Pi_0 := \{s = 0\}$), and a $C^{1,1}$ diffeomorphism $\Phi : U \to \Phi(U) \subset \widehat{M} \times \mathbb{R}$ of the product form $\Phi(x_1, t, s) = (\Phi_M(x_1, s), t)$ such that:
\begin{enumerate}
\item $\Phi(U \cap \{s > 0\}) = \Phi(U) \cap D$, $\Phi(U \cap \{s = 0\}) = \Phi(U) \cap (\Gamma_j \times \mathbb{R})$, and $\Phi_M(x_1, 0) = \gamma(x_1)$ is a $C^{1,1}$ unit-speed (with respect to $g$) parametrization of a boundary arc of $\Gamma_j$.

\item At $s = 0$, the normal velocity equals the exact $g$-unit inward normal:
\begin{equation}\label{eq:2.4}
\partial_s \Phi_M(x_1, 0) = n_{\mathrm{in}}(x_1) := -\nu(\gamma(x_1)), \qquad g\bigl(\gamma'(x_1), n_{\mathrm{in}}(x_1)\bigr) = 0, \qquad |n_{\mathrm{in}}(x_1)|_g = 1.
\end{equation}

\item On $U \cap \{s > 0\}$, define the pullback metric tensor $G(y) := D\Phi(y)^T (\bar{g} \circ \Phi(y)) D\Phi(y)$, the symmetric uniformly elliptic matrix $A(y) := \sqrt{\det G(y)}\, G(y)^{-1}$, and the boundary surface weight $b(z) := \sqrt{\det(G|_{\Pi_0}(z))}$. Then $A$ and $b$ are independent of $t$, Lipschitz continuous on $U \cap \{s \ge 0\}$ (with uniform ellipticity $\lambda_0 I_3 \le A(y) \le \Lambda_{\mathrm{ell}} I_3$, Lipschitz norm $\|A\|_{C^{0,1}} + \|b\|_{C^{0,1}} \le L_0$, and $b(z) \equiv 1$ under unit-speed boundary parametrization, or more generally $0 < b_0 \le b \le b_1$), and satisfy exact block orthogonality along $\Pi_0$:
\begin{equation}\label{eq:2.5}
G_{3\alpha}(z, 0) = A_{3\alpha}(z, 0) = 0 \qquad (\alpha = 1, 2).
\end{equation}

\item For any $h \in H^1_{\mathrm{loc}}(\overline{D})$ solving $-\operatorname{div}_{\bar{g}}(\omega(x)\nabla_{\bar{g}} h) + q(x) h = 0$ in $D$ (with $\omega \in C^{0,1}(\overline{M})$ strictly positive and $q \in C^{0,1}(\overline{M})$ nonnegative) and boundary condition $\omega \partial_{\nu_{\bar{g}}} h + \tilde{\mu}(x) h = 0$ on $\Gamma_j \times \mathbb{R}$ (with $\tilde{\mu} \in C^{0,1}(\Gamma_j)$ nonnegative), the pullback $v := h \circ \Phi$ on $U \cap \{s > 0\}$ satisfies the weak formulation
\begin{equation}\label{eq:2.6}
\int_{U \cap \{s > 0\}} \bigl(\widetilde{A}(y) \nabla v \cdot \nabla \varphi + \mathcal{V}(y) v \varphi\bigr)\,dy + \int_{U \cap \{s = 0\}} \tilde{b}(z) v \varphi\,dz = 0 \qquad \forall \varphi \in C_c^\infty(U),
\end{equation}
where $\widetilde{A}(y) := (\omega \circ \Phi_M)(y) A(y)$, $\mathcal{V}(y) := \sqrt{\det G(y)}\,(q \circ \Phi_M)(y)$, and $\tilde{b}(z) := (\tilde{\mu} \circ \gamma)(x_1)\, b(z)$.
\end{enumerate}
\end{lemma}

We define the collar map by
\[
\Phi_M(x_1, s) = \gamma(x_1) + s\, n_{|s|}(x_1),
\]
where $n_{|s|}$ is the inward normal averaged over scale $|s|$. The normal itself is only Lipschitz, but this average makes $\Phi_M$ a $C^{1,1}$ map. At $s = 0$ the average agrees with the exact normal, so we get \eqref{eq:2.5}; we verify the details in Appendix~\ref{app:A}.

\subsection{Even and Odd Reflection}
\label{sec:2.3}

As in~\cite[Section~2]{LTY26}, we put $I_- := \operatorname{diag}(1, 1, -1)$ and reflect the coefficients across $\Pi_0 = \{s = 0\}$ for $s > 0$ by
\begin{equation}\label{eq:2.9}
\widetilde{A}(z, -s) := I_- \widetilde{A}(z, s) I_-, \qquad \mathcal{V}(z, -s) := \mathcal{V}(z, s).
\end{equation}
The entries $\widetilde{A}_{3\alpha}$ ($\alpha = 1, 2$) change sign under reflection, but by \eqref{eq:2.5} they vanish on $\Pi_0$, while the other entries extend evenly. Hence $\widetilde{A}$ is Lipschitz, symmetric, and uniformly elliptic on $U$, and $\mathcal{V}$ is Lipschitz and nonnegative.

\emph{Neumann and Robin components ($\mu_j \in [0, \infty)$ or $\alpha_j \in [0, \infty)$).} We extend $v$ evenly by $v(z, -s) := v(z, s)$ for $s > 0$. If we test \eqref{eq:2.6} with $\varphi(z, s) = \psi(z, s) + \psi(z, -s)$ for $\psi \in C_c^\infty(U)$ and use $\varphi(z, 0) = 2\psi(z, 0)$, we get the symmetric weak equation on all of $U$:
\begin{equation}\label{eq:2.10}
\int_U \bigl(\widetilde{A} \nabla v \cdot \nabla \psi + \mathcal{V} v \psi\bigr)\,dy + 2 \int_{\Pi_0 \cap U} \tilde{b}(z) v \psi\,dz = 0 \qquad \forall \psi \in H_c^1(U),
\end{equation}
with one-sided conormal jump $e_3 \cdot (\widetilde{A} \nabla v)^\pm = \pm \tilde{b}(z) v$ on $\Pi_0$.

\emph{Dirichlet components ($\mu_j = \infty$ or $\alpha_j = \infty$).} Here $v|_{\Pi_0} = 0$, so we extend $v$ oddly by $v(z, -s) := -v(z, s)$ for $s > 0$. Since $v \in H^1_{\mathrm{loc}}(U)$, we test the interior equation on $U \cap \{s > 0\}$ with $\varphi(z, s) = \psi(z, s) - \psi(z, -s) \in H_0^1(U \cap \{s > 0\})$ for $\psi \in C_c^\infty(U)$ and change variables $s \mapsto -s$, so we get the interface-free equation on all of $U$:
\begin{equation}\label{eq:2.11}
\int_U \bigl(\widetilde{A} \nabla v \cdot \nabla \psi + \mathcal{V} v \psi\bigr)\,dy = 0 \qquad \forall \psi \in H_c^1(U).
\end{equation}

Recall that $\partial M = \bigsqcup_{j=1}^m \Gamma_j$ has finitely many pairwise disjoint compact connected components. Choose each collar chart $(U_\gamma, \Phi_\gamma)$ from Lemma~\ref{lem:2.2} small enough that
\[
\Phi_\gamma(U_\gamma) \cap (\partial M \times \mathbb{R})
\subset \Gamma_j \times \mathbb{R}
\]
for a single index $j$. By compactness of $\partial M$, finitely many such collars cover a fixed neighborhood of $\partial M \times [-3/2, 3/2]$.

We cover the remaining compact interior of $M^\circ \times [-3/2, 3/2]$ by finitely many smooth product charts $W_\beta \times \mathbb{R}$ from Lemma~\ref{lem:2.1}. On each interior chart, $-\operatorname{div}_{\bar{g}}(\omega \nabla_{\bar{g}} h) + q h = 0$ takes the interface-free form \eqref{eq:2.11} with
\[
\widetilde{A}_{\mathrm{int}}(x, t)
= \omega(x)\,\operatorname{diag}\bigl(1, 1, p_\beta(x)\bigr),
\qquad
\mathcal{V}_{\mathrm{int}}(x, t) = p_\beta(x) q(x).
\]
All ellipticity, Lipschitz, and overlap constants here depend only on $(M, g)$, along with $\sigma, V, \tau$ in Theorems~\ref{thm:1.3}--\ref{thm:1.4}. They are independent of $\lambda$, $\mu_j$, and $\alpha_j$.

\section{Growth and Length Inside the Surface}\label{sec:3}

In this section we prove Theorem~\ref{thm:1.2} by checking that the closed-surface argument of \cite{Ope26} works on squares of every side, with one crucial change, which concerns squares on which $u$ grows fast from the start. For a square $Q_0$ of side $\ell_0$ and the frequency $k > 0$ in \eqref{eq:3.1}, set
\[
N(Q_0) = \frac{E(Q_0, 0)}{k \ell_0}.
\]
On a closed surface, unique continuation bounds $N(Q_0)$ on squares of a fixed size \cite[Proposition~2.5]{Ope26}, and the proof in \cite{Ope26} begins there. In Section~\ref{sec:5}, however, we must handle arbitrarily small squares near $\partial M$, and on them $N(Q_0)$ can be arbitrarily large.

Two requirements follow: our constants must be independent of $\ell_0$ and $N(Q_0)$, and our final estimate must be linear in $E(Q_0, 0)$. Keeping $R := 1000$ as in \cite[Definition~3.1]{Ope26}, we write
\[
D_r(a) := \{x \in \mathbb{R}^2 : |x - a| < r\}, \qquad D_r := D_r(0),
\]
and work with unnormalized Euclidean $L^2$ norms, planar Lebesgue area $|E|$, and one-dimensional Euclidean Hausdorff measure $\mathcal{H}^1$.

\subsection{Coefficients and Growth}
\label{sec:3.1}

Fix a nonempty connected open set $\Omega \subset \mathbb{R}^2$ and constants $\Lambda_0, \Lambda_1 \in (0, \infty)$. Define the smooth coefficient class
\[
\mathcal{P}(\Omega; \Lambda_0, \Lambda_1)
:= \left\{ q \in C^\infty(\Omega; \mathbb{R}) :
\begin{aligned}
\|q\|_{L^\infty(\Omega)} &\le \Lambda_0, \\
\|\nabla q\|_{L^\infty(\Omega)} &\le \Lambda_1
\end{aligned}
\right\}.
\]
We impose no sign condition on $q \in \mathcal{P}(\Omega; \Lambda_0, \Lambda_1)$. Fix $k > 0$ and $q \in \mathcal{P}(\Omega; \Lambda_0, \Lambda_1)$, and let $u \in C^\infty(\Omega; \mathbb{R})$ solve
\begin{equation}\label{eq:3.1}
\Delta u + k^2 q(x) u = 0 \qquad \text{in } \Omega,
\end{equation}
and suppose that $u$ is not identically zero.

\begin{lemma}[The growth is well defined]\label{lem:3.1}
For every nonzero real solution $u \in C^\infty(\Omega)$ of \eqref{eq:3.1} on a connected open domain $\Omega \subset \mathbb{R}^2$, one has $\|u\|_{L^2(G)} > 0$ on every nonempty open subset $G \subset \Omega$. Hence, for every closed square $Q \subset \Omega$ of side $s = s(Q) \in (0, 1]$ and center $x_Q$ satisfying $D_{Rs}(x_Q) \Subset \Omega$, and every $b \in \mathbb{R}^2$, the tilted logarithmic growth and normalized quantities
\begin{align}
E(Q, b) &:= \log \frac{\|e^{-k b \cdot (x - x_Q)} u\|_{L^2(D_{Rs}(x_Q))}}{\|e^{-k b \cdot (x - x_Q)} u\|_{L^2(D_s(x_Q))}}, \notag \\
m(Q, b) &:= \frac{E(Q, b)}{K_Q}, \qquad N(Q) := m(Q, 0), \label{eq:3.2}
\end{align}
where $K_Q := k s(Q)$, are finite, nonnegative, and satisfy
\begin{equation}\label{eq:3.3}
N(Q) \le m(Q, b) + (R + 1)|b|.
\end{equation}
\end{lemma}

Both parts are proved in Appendix~\ref{app:B}: the first is unique continuation, while \eqref{eq:3.3} comes from comparing $e^{-kb\cdot(x - x_Q)}$ on the two disks. Notice that the first statement extends to any connected surface, since if $u$ vanishes on a nonempty open set then the interior of $\{u = 0\}$ is both open and, by Lemma~\ref{lem:3.1} in connected charts, closed, so $u \equiv 0$; any nontrivial eigenfunction is therefore nontrivial on every coordinate disk.

Here is why we introduce the tilt $b$. If $u$ grows like $e^{a \cdot x}$, then $E(Q, 0)$ is essentially proportional to the side of $Q$, and so is $K_Q$, which prevents $N(Q)$ from shrinking when we subdivide $Q$. A suitable tilt $b$ cancels that exponential factor. On average over the child squares the leftover growth then drops faster than the side, and we can sum the changes of the tilt along a descending path.

We call a closed square $Q \subset \Omega$ \emph{admissible} if $s(Q) \le 1$ and $D_{Rs(Q)}(x_Q) \Subset \Omega$. Fix an integer $A \ge 2$. When we divide $Q$ into $A^2$ congruent closed subsquares we get its immediate children $q \prec Q$, and iterating $d \ge 0$ times builds the $A$-adic tree $\mathcal{T}_d(Q_0)$ of root $Q_0$ and depth $d$, with terminal squares $\mathcal{T}_{\mathrm{term}}(Q_0)$ of side $s_{\mathrm{term}} = A^{-d} s(Q_0)$. Whenever $Q_0$ satisfies $D_{2R s(Q_0)}(x_{Q_0}) \subset \Omega$, every $Q \in \mathcal{T}_d(Q_0)$ is admissible since
\[
D_{R s(Q)}(x_Q) \Subset D_{2R s(Q_0)}(x_{Q_0}) \subset \Omega.
\]
Under the same margin, let $m \ge 2$ satisfy $R A^{-m} \le 1/4$, and take an extended-grid square $I$ of side $A^{-m} s(Q^p)$ (from continuing the $A$-adic grid of a parent square $Q^p$ beyond $Q^p$) whose rescaled center lies in $D_3$ relative to $Q^p \subset Q_0$. Then
\[
D_{2R s(I)}(x_I) \Subset D_{5 s(Q^p)}(x_{Q^p})
\Subset D_{6 s(Q_0)}(x_{Q_0})
\Subset D_{2R s(Q_0)}(x_{Q_0}) \subset \Omega,
\]
so every such extended-grid square is admissible too.

\subsection{Uniform Constants}
\label{sec:3.2}

In the next proposition we collect the results from \cite[Sections~2--6]{Ope26} that we need. What matters is that the constants stay the same for all coefficients in $\mathcal{P}(\Omega; \Lambda_0, \Lambda_1)$ and all sides $\ell_0 \in (0, 1]$, with no dependence on $N(Q_0)$. In part~(1) we turn growth into length below the wavelength scale, and in part~(2) we make one subdivision step. In part~(3) we control the growth along a random uniform path that moves at each step to one of the $A^2$ children with equal probability. Stopped descent bounds the expected sum of the growth along such a path. Each square $Q$ at which the growth becomes large again has a nearby set $Y_Q$ whose points lie in few smaller squares of that kind, so we can bound their total area by packing. The reader may first go to Theorem~\ref{thm:3.3} and see how we use each part.

\begin{proposition}[Constants independent of the scale]\label{prop:3.2}
Fix $\Lambda_0, \Lambda_1 > 0$ and $R = 1000$. There exist constants depending only on $\Lambda_0, \Lambda_1$, and $R$ as follows:
\begin{enumerate}
\item \emph{(Wavelength threshold and local nodal bound.)} There exist $\varepsilon = \varepsilon(\Lambda_0) \in (0, 1]$ and $C_{\mathrm{RF}} > 0$ such that for every connected open $\Omega \subset \mathbb{R}^2$, every $q \in \mathcal{P}(\Omega; \Lambda_0, \Lambda_1)$, every $k > 0$, every nonzero real solution $u$ of \eqref{eq:3.1}, and every admissible square $I \subset \Omega$ of side $s$ with $k s \le \varepsilon$,
\begin{equation}\label{eq:3.4}
\mathcal{H}^1(I \cap Z_u) \le C_{\mathrm{RF}}\, s \bigl(1 + E(I, 0)\bigr).
\end{equation}

\item \emph{(One subdivision step.)} There exist an integer $A > 10 R$ and constants $C_0 \ge 1$ and $C_1 > 0$ such that for every admissible square $Q$ of side $s \le 1$, every $k > 0$, every $q \in \mathcal{P}(\Omega; \Lambda_0, \Lambda_1)$, every nonzero solution $u$ of \eqref{eq:3.1}, every $b \in \mathbb{R}^2$, and every $S > 0$ with $K = ks$ and $B = Kb$ satisfying
\begin{equation}\label{eq:3.5}
S \ge C_0, \qquad E(Q, b) \le S, \qquad \frac{K}{S + |B|} \le \frac{1}{C_0}, \qquad \frac{K^2 s}{S(S + |B|)} \le \frac{1}{C_0},
\end{equation}
there exist vectors $b_q \in \mathbb{R}^2$ for the children $q \prec Q$ such that
\begin{equation}\label{eq:3.6}
\operatorname{avg}_{q \prec Q} |b_q - b| \le C_1 \frac{S}{K}, \qquad \operatorname{avg}_{q \prec Q} m(q, b_q) \le \frac{1}{2} \frac{S}{K}.
\end{equation}

\item \emph{(Descent, stability, and persistence at fixed lower scale bound $a_0 := \varepsilon / A$.)} With $a_0 := \varepsilon / A > 0$ fixed, there exist constants $L = 2 C_0(R + 1) > 0$, $C_{\mathrm{st}} > 0$, $H > L$, $\delta > 0$, and an integer $J \ge 0$ (all depending only on $\Lambda_0, \Lambda_1, R$) such that for every root square $Q_0 \subset \Omega$ with $s(Q_0) \le 1$ and $D_{2R s(Q_0)}(x_{Q_0}) \subset \Omega$, every finite $A$-adic subdivision tree $\mathcal{T}_d(Q_0)$ satisfying $K_Q \ge a_0$ for all $Q \in \mathcal{T}_d(Q_0)$, every $q \in \mathcal{P}(\Omega; \Lambda_0, \Lambda_1)$, and every nonzero solution $u$ of \eqref{eq:3.1}:

\begin{itemize}
\item \emph{(Stopped descent.)} Starting at any subtree root $I \in \mathcal{T}_d(Q_0)$ (or an admissible extended-grid square whose required disks lie in $D_{2R s(Q_0)}(x_{Q_0})$ and whose descendants down to the terminal level satisfy $K_Q \ge a_0$) with any tilt $b_I$, and at every continuing square $Q$ (where $N(Q) > L$ or $|b| > L$) selecting child tilts satisfying \eqref{eq:3.6} for the prescribed parameter $S := E(Q, b) + C_0 + K_Q s(Q)$ before the child is chosen, until any stopping time $T$ (no later than the terminal level), the random uniform path $(Q_i, b_i)_{i=0}^T$ satisfies
\begin{equation}\label{eq:3.7}
\mathbb{E}\!\left[\sum_{i=0}^T m(Q_i, b_i) + \sum_{i=0}^{T-1} |b_{i+1} - b_i|\right] \le C_{\mathrm{st}}\bigl(m(I, b_I) + 1\bigr).
\end{equation}

\item \emph{(Entry upper bound and nearby persistence witness.)} Suppose $\mathcal{F} \subset \mathcal{T}_d(Q_0) \setminus \{Q_0\}$ is any family of squares such that (a) every $Q \in \mathcal{F}$ and its parent $Q^p$ satisfy $N(Q^p) \le H < N(Q)$, and (b) along every descending grid path in $\mathcal{T}_d(Q_0)$, any two distinct squares $F_1 \supsetneq F_2$ in $\mathcal{F}$ are separated by at least one intermediate square $S$ ($F_1 \supsetneq S \supsetneq F_2$) with $N(S) \le L$. Then every $Q \in \mathcal{F}$ obeys
\begin{equation}\label{eq:3.8}
N(Q) \le A^2\Bigl(\frac{1}{2} + (R + 1) C_1\Bigr)\!\left(H + \frac{C_0}{a_0}\right),
\end{equation}
and admits a measurable set $Y_Q \subset D_* Q$, where $D_* := 20 A$, such that
\begin{equation}\label{eq:3.9}
|Y_Q| \ge \delta |Q| \qquad \text{and} \qquad \#\{F \in \mathcal{F} : s(F) < s(Q),\; y \in F\} \le J \quad \text{for a.e. } y \in Y_Q.
\end{equation}
\end{itemize}
\end{enumerate}
\end{proposition}

We give the proof in Appendix~\ref{app:B}, where we follow \cite[Sections~2--6]{Ope26} step by step. The main steps go by contradiction: we rescale a failing sequence of squares to unit size and rule out its subharmonic limit profile. When we rescale a square of side $s \le 1$, the new coefficient $p(X) = q(x_Q + sX)$ satisfies
\[
\|p\|_{L^\infty} \le \Lambda_0,
\qquad
\|\nabla p\|_{L^\infty} \le \Lambda_1 s \le \Lambda_1 .
\]
Since the limit argument uses only these two bounds, neither the size of the root square nor $N(Q_0)$ enters.

\subsection{The Inequality Between Length and Growth}
\label{sec:3.3}

We now prove the main estimate of this section.

\begin{theorem}[Length and growth]\label{thm:3.3}
Fix $\Lambda_0, \Lambda_1 > 0$. There exists a constant $C = C(\Lambda_0, \Lambda_1) > 0$ such that for every connected open domain $\Omega \subset \mathbb{R}^2$, every $q \in \mathcal{P}(\Omega; \Lambda_0, \Lambda_1)$, every $k > 0$, every nonzero real solution $u \in C^\infty(\Omega)$ of \eqref{eq:3.1}, and every closed square $Q_0 \subset \Omega$ of side length $\ell_0 = s(Q_0) \in (0, 1]$ satisfying $D_{2R\ell_0}(x_{Q_0}) \subset \Omega$ (with $R = 1000$), one has
\begin{equation}\label{eq:3.10}
\mathcal{H}^1(Q_0 \cap Z_u) \le C \ell_0^2 k + C \ell_0 \bigl(1 + E(Q_0, 0)\bigr).
\end{equation}
\end{theorem}

\begin{proof}
Let $\varepsilon, C_{\mathrm{RF}}, A, C_0, C_1, a_0 = \varepsilon/A, L, C_{\mathrm{st}}, H, \delta, J$, and $D_* = 20 A$ be the constants from Proposition~\ref{prop:3.2}, depending only on $\Lambda_0, \Lambda_1$, and $R = 1000$. We divide the proof according to whether $k \ell_0$ lies below or above $\varepsilon$.

\emph{Case 1: Wavelength scale ($k \ell_0 \le \varepsilon$).} Since $D_{R \ell_0}(x_{Q_0}) \subset D_{2R\ell_0}(x_{Q_0}) \subset \Omega$ and $\ell_0 \le 1$, the square $Q_0$ is admissible and satisfies $k \ell_0 \le \varepsilon$. From Proposition~\ref{prop:3.2}(1) we get $\mathcal{H}^1(Q_0 \cap Z_u) \le C_{\mathrm{RF}} \ell_0 (1 + E(Q_0, 0))$, which implies \eqref{eq:3.10}.

\emph{Case 2: Multi-wavelength scale ($k \ell_0 > \varepsilon$).} Take the unique integer $d \ge 1$ such that $s_{\mathrm{term}} := A^{-d} \ell_0$ satisfies
\begin{equation}\label{eq:3.11}
a_0 = \frac{\varepsilon}{A} < k s_{\mathrm{term}} \le \varepsilon.
\end{equation}
In the $A$-adic subdivision tree $\mathcal{T}_d(Q_0)$ of root $Q_0$ and depth $d$, every square $Q$ satisfies $s(Q) \le \ell_0 \le 1$ and $K_Q = k s(Q) \ge k s_{\mathrm{term}} > a_0$. Consider a descending path $Q_0 \succ Q_1 \succ \dots \succ Q_d$. As in \cite[Definition~5.1]{Ope26}, we say that an \emph{excursion} starts at a square with $N > H$ when no excursion is active, and ends at the next square on the path with $N \le L$.

In \cite{Ope26} the initial growth is bounded, so no excursion starts at the root. Here we may have $N(Q_0) > H$, and then the root itself starts an excursion that we call the \emph{root excursion}. Let $\Omega_{\mathrm{root}} \subset Q_0$ be the union of the terminal squares on whose path the root excursion never ends. Thus $\Omega_{\mathrm{root}} = \emptyset$ if $N(Q_0) \le H$, and otherwise $\Omega_{\mathrm{root}}$ consists of the terminal squares whose path satisfies $N(Q_i) > L$ for all $0 \le i \le d$. Let $\mathcal{E}_{\mathrm{post}} \subset \mathcal{T}_d(Q_0) \setminus \{Q_0\}$ be the family of all squares other than $Q_0$ where an excursion starts. Whether a square lies in $\mathcal{E}_{\mathrm{post}}$ depends only on the square and its ancestors.

Both hypotheses (a) and (b) of Proposition~\ref{prop:3.2}(3) hold for $\mathcal{E}_{\mathrm{post}}$. Right before any $Q \in \mathcal{E}_{\mathrm{post}}$ no excursion is active, which forces $N(Q^p) \le H < N(Q)$. Along any descending path, between two distinct nested entries $F_1 \supsetneq F_2$ in $\mathcal{E}_{\mathrm{post}}$, the excursion begun at $F_1$ must first end at an intermediate square $S$ ($F_1 \supsetneq S \supsetneq F_2$) with $N(S) \le L$ before the path can enter $F_2$.

Applying Proposition~\ref{prop:3.2}(3) to $\mathcal{F} := \mathcal{E}_{\mathrm{post}}$ supplies \eqref{eq:3.8} and witness sets $Y_Q \subset D_* Q$ satisfying \eqref{eq:3.9} for every $Q \in \mathcal{E}_{\mathrm{post}}$. Since \cite[Lemma~5.4]{Ope26} is a purely geometric packing lemma valid for any finite family of squares in an $A$-adic subdivision tree of $Q_0$ equipped with witnesses satisfying \eqref{eq:3.9}, we obtain
\begin{equation}\label{eq:3.12}
\sum_{Q \in \mathcal{E}_{\mathrm{post}}} |Q| \le C_{\mathrm{pack}} |Q_0|,
\end{equation}
where $C_{\mathrm{pack}} = C_{\mathrm{pack}}(A, D_*, \delta, J)$ depends only on $\Lambda_0, \Lambda_1$, and $R$.

Define the piecewise constant function $N_{\mathrm{term}} : Q_0 \to [0, \infty)$ by setting
\[
N_{\mathrm{term}}(x) := N(q)
\quad \text{for } x \in q^\circ,\;
q \in \mathcal{T}_{\mathrm{term}}(Q_0).
\]
The grid edges form a null set and play no role in integration. Every terminal square belongs to one of three pairwise disjoint subsets of $Q_0$:

\begin{enumerate}
\item \emph{The set $\Omega_{\mathrm{root}}$, where the root excursion is active at the end.} Suppose $\Omega_{\mathrm{root}} \neq \emptyset$, so $N(Q_0) > H > L$. Run the stopped descent of Proposition~\ref{prop:3.2}(3) from $I = Q_0$ with tilt $b_{Q_0} = 0$ up to the stopping time
\[
T := \min\bigl(\{0 \le i \le d : N(Q_i) \le L\} \cup \{d\}\bigr).
\]
Every step before $T$ satisfies $N(Q_i) > L$, so the criterion of \cite[Lemma~4.1]{Ope26} holds throughout. Any path ending in $\Omega_{\mathrm{root}}$ reaches $T = d$, and from \eqref{eq:3.3} with $b_0 = 0$ we get
\[
N(Q_T) \le m(Q_T, b_T) + (R + 1)|b_T| \le m(Q_T, b_T) + (R + 1)\sum_{i=0}^{T-1} |b_{i+1} - b_i|.
\]

Since the uniform law on descending paths coincides with normalized planar area on $Q_0$, we restrict this nonnegative random variable to $\Omega_{\mathrm{root}}$ and use \eqref{eq:3.7}, which yields
\begin{align}
\int_{\Omega_{\mathrm{root}}} N_{\mathrm{term}}(x)\,dx &\le (R + 1)|Q_0|\,\mathbb{E}\!\left[\sum_{i=0}^T m(Q_i, b_i) + \sum_{i=0}^{T-1} |b_{i+1} - b_i|\right] \notag \\
&\le (R + 1) C_{\mathrm{st}} |Q_0|\bigl(N(Q_0) + 1\bigr). \label{eq:3.13}
\end{align}
When $\Omega_{\mathrm{root}} = \emptyset$, the bound \eqref{eq:3.13} holds trivially.

\item \emph{The sets $\Omega_Q$ ($Q \in \mathcal{E}_{\mathrm{post}}$), where the excursion that started at $Q$ is active at the end.} For each $Q \in \mathcal{E}_{\mathrm{post}}$, let $\Omega_Q \subset Q$ be the union of the terminal squares on whose path the excursion that started at $Q$ never ends. We repeat the stopped-descent argument from $I = Q$ with $b_Q = 0$, stopping at the first square with $N \le L$ or at the bottom, and bound $N(Q)$ by \eqref{eq:3.8}, so we get
\[
\int_{\Omega_Q} N_{\mathrm{term}}(x)\,dx \le (R + 1) C_{\mathrm{st}} |Q|\bigl(N(Q) + 1\bigr) \le C' |Q|,
\]
where $C' = C'(\Lambda_0, \Lambda_1, R)$. We sum over $Q \in \mathcal{E}_{\mathrm{post}}$ and apply \eqref{eq:3.12}; we obtain
\begin{equation}\label{eq:3.14}
\sum_{Q \in \mathcal{E}_{\mathrm{post}}} \int_{\Omega_Q} N_{\mathrm{term}}(x)\,dx \le C' C_{\mathrm{pack}} |Q_0|.
\end{equation}

\item \emph{The set without an active excursion, $\Omega_{\mathrm{inact}} := Q_0 \setminus \bigl(\Omega_{\mathrm{root}} \cup \bigcup_{Q \in \mathcal{E}_{\mathrm{post}}} \Omega_Q\bigr)$.} On every terminal square $q \subset \Omega_{\mathrm{inact}}$, no excursion is active at the terminal level, so $N(q) \le H$ pointwise and
\begin{equation}\label{eq:3.15}
\int_{\Omega_{\mathrm{inact}}} N_{\mathrm{term}}(x)\,dx \le H |Q_0|.
\end{equation}
\end{enumerate}

Adding \eqref{eq:3.13}, \eqref{eq:3.14}, and \eqref{eq:3.15}, we have
\begin{equation}\label{eq:3.16}
\int_{Q_0} N_{\mathrm{term}}(x)\,dx \le C_2 |Q_0|\bigl(1 + N(Q_0)\bigr),
\end{equation}
with $C_2 := (R + 1) C_{\mathrm{st}} + C' C_{\mathrm{pack}} + H$. Every terminal square $q \in \mathcal{T}_{\mathrm{term}}(Q_0)$ has side $s_{\mathrm{term}}$ meeting \eqref{eq:3.11}, so we apply Proposition~\ref{prop:3.2}(1) to each $q \in \mathcal{T}_{\mathrm{term}}(Q_0)$. Since the $(\ell_0 / s_{\mathrm{term}})^2$ closed terminal squares cover $Q_0$ and overlap only on finitely many grid edges of planar measure zero (so $s_{\mathrm{term}} E(q, 0) = k \int_q N_{\mathrm{term}}(x)\,dx$ and $\sum_q \int_q N_{\mathrm{term}} = \int_{Q_0} N_{\mathrm{term}}$), by finite subadditivity of $\mathcal{H}^1$ we get
\begin{align*}
\mathcal{H}^1(Q_0 \cap Z_u) &\le \sum_{q \in \mathcal{T}_{\mathrm{term}}(Q_0)} C_{\mathrm{RF}}\, s_{\mathrm{term}}\bigl(1 + E(q, 0)\bigr) \\
&= C_{\mathrm{RF}} \frac{\ell_0^2}{s_{\mathrm{term}}} + C_{\mathrm{RF}}\, k \int_{Q_0} N_{\mathrm{term}}(x)\,dx.
\end{align*}

Substituting $s_{\mathrm{term}}^{-1} < k / a_0$ from \eqref{eq:3.11} together with \eqref{eq:3.16}, and using $|Q_0| = \ell_0^2$ and $k \ell_0^2 N(Q_0) = k \ell_0^2 \cdot \frac{E(Q_0, 0)}{k \ell_0} = \ell_0 E(Q_0, 0)$, we arrive at
\begin{align*}
\mathcal{H}^1(Q_0 \cap Z_u) &\le C_{\mathrm{RF}} \frac{k}{a_0} \ell_0^2 + C_{\mathrm{RF}} C_2 k \ell_0^2 \bigl(1 + N(Q_0)\bigr) \\
&= C_{\mathrm{RF}}\!\left(\frac{1}{a_0} + C_2\right) \ell_0^2 k + C_{\mathrm{RF}} C_2 \ell_0 E(Q_0, 0).
\end{align*}
We set $C = C(\Lambda_0, \Lambda_1) := C_{\mathrm{RF}} \max\{a_0^{-1} + C_2, 1\}$ and get \eqref{eq:3.10} in both cases.
\end{proof}

\subsection{Equations with a Potential}
\label{sec:3.4}

We can also apply Theorem~\ref{thm:3.3} to equations with a smooth potential $V$ and any real $\lambda$.

\begin{corollary}[Length and growth with a potential]\label{cor:3.4}
Let $\Omega$, $p$, $V$, $\lambda$ and $k_{\lambda, V}$ be as in Theorem~\ref{thm:1.2}(a). There is a constant $C = C(p_+, \Lambda_p) > 0$ such that \eqref{eq:1.6} holds for every nonzero real solution $u \in C^\infty(\Omega)$ of \eqref{eq:1.5} and every closed square $Q_0 \subset \Omega$ of side $\ell_0 \in (0, 1]$ with $D_{2R\ell_0}(x_{Q_0}) \subset \Omega$. When $V \equiv 0$ and $\lambda > 0$, the same holds with $k_{\lambda, V}$ replaced by $\sqrt{\lambda}$.
\end{corollary}

\begin{proof}
We may assume $\Lambda_p > 0$. When $V \equiv 0$ and $\lambda > 0$, equation \eqref{eq:1.5} is \eqref{eq:3.1} with $k = \sqrt{\lambda} > 0$ and $q = p \in \mathcal{P}(\Omega; p_+, \Lambda_p)$, so we get \eqref{eq:1.6} directly from Theorem~\ref{thm:3.3} with $k = \sqrt{\lambda}$.

For general $V \in C^\infty(\Omega)$ and $\lambda \in \mathbb{R}$, we set $k := k_{\lambda, V} \ge 1$ and define
\[
q(x) := p(x)\,\frac{\lambda - V(x)}{k^2} \in C^\infty(\Omega).
\]
Then \eqref{eq:1.5} reads $\Delta u + k^2 q(x) u = 0$. Throughout $\Omega$, we have $|\lambda - V(x)| \le |\lambda| + \|V\|_{L^\infty(\Omega)} < k^2$ and $|\nabla V(x)| \le \|V\|_{W^{1,\infty}(\Omega)} < k^2$, so we get the $V$- and $\lambda$-independent $C^1$ bounds
\[
\|q\|_{L^\infty(\Omega)} \le p_+, \qquad \|\nabla q\|_{L^\infty(\Omega)} \le \|\nabla p\|_{L^\infty(\Omega)} \cdot 1 + \|p\|_{L^\infty(\Omega)} \cdot \frac{\|\nabla V\|_{L^\infty(\Omega)}}{k^2} \le \Lambda_p + p_+.
\]
Thus $q \in \mathcal{P}(\Omega; p_+, \Lambda_p + p_+)$, and from Theorem~\ref{thm:3.3} we get \eqref{eq:1.6} with $C = C(p_+, \Lambda_p + p_+)$.
\end{proof}

Corollary~\ref{cor:3.4} is Theorem~\ref{thm:1.2}(a). To prove part~(b) we cover $K$ by finitely many squares in isothermal charts and compare the chart disks with geodesic balls; we write out the details in Appendix~\ref{app:B}.

\section{Frequency and Doubling Near the Boundary}
\label{sec:4}

In this section we bound the growth of the reflected lift in the collar of Lemma~\ref{lem:2.2}. We treat Theorems~\ref{thm:1.1}, \ref{thm:1.3}, and~\ref{thm:1.4} at once and work with the reflected equations \eqref{eq:2.10} and \eqref{eq:2.11} on $U \subset \mathbb{R}^d$ with $d = 3$. A reader who wants only Theorem~\ref{thm:1.1} may take $\mathcal{V} \equiv 0$ and $\sigma \equiv 1$ throughout. We make the following assumptions:
\begin{itemize}
\item $\widetilde{A}$ is a symmetric uniformly elliptic Lipschitz matrix with $\widetilde{A}(z, -s) = I_- \widetilde{A}(z, s) I_-$ and $\widetilde{A}_{3\alpha}(z, 0) = 0$ for $\alpha = 1, 2$;

\item $\mathcal{V}$ is a Lipschitz potential, even in $s$, with
\begin{equation}\label{eq:4.0}
\mathcal{V}(y) \ge 0, \qquad \|\mathcal{V}\|_{L^\infty} \le q_{\max}, \qquad |\nabla \mathcal{V}(y)| \le \Lambda_{\mathcal{V}}\, \mathcal{V}(y) \quad \text{for a.e. } y
\end{equation}
(this holds for $\mathcal{V} \equiv 0$ with $\Lambda_{\mathcal{V}} = 0$; it also holds when $0 < q_{\min} \le \mathcal{V} \le q_{\max}$ and $\|\mathcal{V}\|_{C^{0,1}} \le L_{\mathcal{V}}$, where we put $\Lambda_{\mathcal{V}} := L_{\mathcal{V}} / q_{\min}$); and

\item on each boundary component $\Gamma_j$ we have either the even reflection \eqref{eq:2.10} with boundary weight $\tilde{b}(z) = \alpha_j b_*(z)$, where $\alpha_j \in [0, \infty)$ and $b_*(z) := (\sigma \circ \gamma)(x_1)\, b(z) \in [b_{\min}, b_{\max}]$ is Lipschitz and uniformly positive with $\|b_*\|_{C^{0,1}} \le L_b$, or, for the Dirichlet condition $\alpha_j = \infty$, the odd reflection \eqref{eq:2.11} with $\tilde{b} \equiv 0$.
\end{itemize}

Every constant in Proposition~\ref{prop:4.1} and Lemmas~\ref{lem:4.2} and~\ref{lem:4.4} depends only on the fixed ellipticity, Lipschitz, and positivity bounds $(\lambda_0, \Lambda_{\mathrm{ell}}, L_0, b_{\min}, b_{\max}, L_b, q_{\max}, \Lambda_{\mathcal{V}})$. The constants in Proposition~\ref{prop:4.3} depend also on the fixed finite atlas, while those in Lemma~\ref{lem:4.5} depend also on $\mathcal{N}_0$. Every constant is independent of $\alpha_j \in [0, \infty]$ and of the lift frequency parameter $k$.

\subsection{The Frequency Function}
\label{sec:4.1}

Fix a center $p$ in a boundary collar chart $U$ from Lemma~\ref{lem:2.2} or in an interior product chart $W_\beta \times \mathbb{R}$ from Lemma~\ref{lem:2.1} (where there is no interface and $\tilde{b} \equiv 0$). Following \cite[Section~2]{LTY26}, we apply a linear change of variables $y = p + KY$ (spelled out in Appendix~\ref{app:C}) that sends $\widetilde{A}(p)$ to the identity while leaving the interface a flat plane $\Pi = \{Y_3 = a\}$. Write $B_r := \{|Y| < r\}$, $S_r := \partial B_r$, $\mathcal{E}_p(r) := p + KB_r$ for the corresponding ellipsoid, and $v(Y)$ for $v(p + KY)$. The transformed coefficients $A$, $\widehat{\mathcal{V}}$, and $b$ satisfy $A(0) = I_3$ and the same kind of bounds as before, with constants independent of $p$, and both \eqref{eq:2.10} and \eqref{eq:2.11} become
\begin{equation}\label{eq:4.3}
\int \bigl(A \nabla v \cdot \nabla \psi + \widehat{\mathcal{V}} v \psi\bigr)\,dY + 2\alpha \int_{\Pi} b v \psi\,dY' = 0,
\end{equation}
where the boundary integral is omitted in the Dirichlet case $\alpha = \infty$.
Across $\Pi$, the conormal derivative jumps by $(A \nabla v)_3^\pm = \pm \alpha b v$ under even reflection, while under odd Dirichlet reflection $(A \nabla v)_3^+ = (A \nabla v)_3^-$ is continuous. For $Y \neq 0$, put $\theta := Y / |Y|$, $\gamma := \theta \cdot A \theta$, $e := \nabla v \cdot A \nabla v$, and $q_{\mathrm{con}} := \theta \cdot A \nabla v$.

Set $\Sigma_r := B_r \cap \Pi$ and $L_r := S_r \cap \Pi$; for $r > |a|$, the intersection $L_r$ is a circle of radius $\rho(r) := \sqrt{r^2 - a^2}$. Define the height, the energy and the frequency by
\begin{equation}\label{eq:4.4}
\begin{aligned}
H_p(r) &:= \int_{S_r} \gamma v^2, \\
E_p(r) &:= \int_{B_r} \bigl(e + \widehat{\mathcal{V}} v^2\bigr)
+ 2\alpha \int_{\Sigma_r} b v^2, \qquad
N_p(r) := \frac{r E_p(r)}{H_p(r)}.
\end{aligned}
\end{equation}
We drop the interface term $2\alpha \int_{\Sigma_r} b v^2$ in the Dirichlet odd-reflection case and in interior charts.

\begin{proposition}[Almost-monotone frequency]\label{prop:4.1}
There exist constants $r_0 > 0$ and $C > 0$, depending only on the uniform ellipticity, Lipschitz, and positivity bounds $(\lambda_0, \Lambda_{\mathrm{ell}}, L_0, b_{\min}, b_{\max}, L_b, q_{\max}, \Lambda_{\mathcal{V}})$, such that for every center $p$, every $0 < R \le r_0$ with $\mathcal{E}_p(R)$ contained in its chart, every $\alpha \in [0, \infty]$, and every weak solution $v$ of \eqref{eq:4.3} that does not vanish identically on $B_R$, one has $H_p(r) > 0$ for all $r \in (0, R)$ and
\begin{equation}\label{eq:4.5}
r \longmapsto e^{C r} N_p(r)
\end{equation}
is nondecreasing on $(0, R)$, provided that whenever the interface term is present $v$ obeys the separate one-sided conormal laws $(A \nabla v)_3^\pm = \pm \alpha b v$ on $\Pi$.

The same holds for weak solutions of the equation without the interface term, and then no assumption on the parity of $v$ is needed. The constants $r_0$ and $C$ are independent of $p$, $a$, and $\alpha \in [0, \infty]$.
\end{proposition}

Every even-reflected solution satisfies the one-sided conormal laws. We get the interface-free equation for odd-reflected Dirichlet solutions, in interior charts, and for the auxiliary solutions $g$ of $-\operatorname{div}(\widetilde{A}\nabla g) + \mathcal{V} g = 0$ in the proof of Lemma~\ref{lem:4.4}.

We give the proof in Appendix~\ref{app:C}, where we adapt \cite[Proposition~2.1]{LTY26} (see also \cite{LW23} for frequency functions with a potential on $C^{1,1}$ domains). The new term is $\widehat{\mathcal{V}} v^2$, and we include it in the Rellich vector field. Then the relative bound \eqref{eq:4.0} controls the derivative of $\widehat{\mathcal{V}}$ by $\widehat{\mathcal{V}}$ itself, so every extra term is either nonnegative or absorbed into $e^{Cr}$. The interface term with $\alpha$ has a favorable sign, which is why no constant depends on $\alpha$.

\subsection{Doubling Bounds}
\label{sec:4.2}

For each center $p$ and admissible radius $r$, define
\begin{equation}\label{eq:4.15}
M_p(r) := \operatorname*{ess\,sup}_{\mathcal{E}_p(r)} |v|, \qquad D_p(r) := \log \frac{M_p(2r)}{M_p(r)}, \qquad S_p(r) := \bigl(r^{-2} H_p(r)\bigr)^{1/2}.
\end{equation}

\begin{lemma}[Local boundedness, doubling and three balls]\label{lem:4.2}
Under the hypotheses of Proposition~\ref{prop:4.1}, there exist constants $C, c > 0$ and $\vartheta \in (0, 1)$, independent of $p$, $a$, and $\alpha \in [0, \infty]$, such that whenever the outer ellipsoids lie in one chart with radii less than $r_0$,
\begin{equation}\label{eq:4.16}
M_p(r)^2 \le C r^{-3} \int_{\mathcal{E}_p(2r)} v^2,
\end{equation}
\begin{equation}\label{eq:4.17}
C^{-1} S_p(r) \le M_p(r) \le C S_p(2r), \qquad D_p(r) \le C\bigl(1 + N_p(4r)\bigr),
\end{equation}
\begin{equation}\label{eq:4.18}
\log \frac{M_p(R)}{M_p(s)} \ge \bigl(c D_p(r) - C\bigr)\log \frac{R}{2s} - C \qquad (4r \le s,\ 2s < R),
\end{equation}
\begin{equation}\label{eq:4.19}
M_p(2r) \le C M_p(r)^\vartheta M_p(8r)^{1 - \vartheta}.
\end{equation}
The three-ball inequality \eqref{eq:4.19} also holds for any weak solution $g$ of the interface-free equation $-\operatorname{div}(\widetilde{A}\nabla g) + \mathcal{V} g = 0$.
\end{lemma}

We give the proof in Appendix~\ref{app:C}. In the Moser iteration for \eqref{eq:4.16}, both the potential and the Robin term have a favorable sign, so we can drop them. We get the other inequalities when we integrate the frequency bound of Proposition~\ref{prop:4.1} in $r$.

On some boundary components we reflect evenly and on others oddly, so the reflected function has no global sign. But $M_p(r)$ and $D_p(r)$ depend only on $|v|$, and in every chart $|v|$ agrees with the single function $e^{kt}|w(x)|$ on two copies of $\overline{M} \times \mathbb{R}$ glued along the boundary. Ellipsoids with the same center in two charts are comparable up to a fixed factor in the radius, so the charts fit together and we can compare $M_p$ at distant centers $p$.

\begin{proposition}[Global doubling bound]\label{prop:4.3}
Let $h(x, t) = e^{k t} w(x)$ ($k > 0$) be the lift of a function $w = e^{\phi} u$, where $u$ is a nontrivial eigenfunction and $\phi \in C(\overline{M})$ (with $\phi = 0$ except in part (b) of Theorem~\ref{thm:1.4}), and suppose that its chart-local reflections solve \eqref{eq:2.10}--\eqref{eq:2.11} with $\mathcal{V}$ obeying \eqref{eq:4.0} on every boundary collar chart and interior product chart of the finite atlas in Section~\ref{sec:2.3}. On smaller charts that cover a fixed neighborhood of $|t| \le 3/2$, there exist $r_{\mathrm{glob}} \in (0, 1]$ and $C > 0$, depending only on the fixed geometry, finite atlas, and coefficient bounds (independent of $k$ and $\boldsymbol{\alpha} = (\alpha_1, \dots, \alpha_m) \in [0, \infty]^m$), such that for every center $p$ in these smaller charts,
\begin{equation}\label{eq:4.20}
D_p(r) \le C(1 + k) \qquad (0 < r \le r_{\mathrm{glob}}).
\end{equation}
\end{proposition}

We give the proof in Appendix~\ref{app:C}, following \cite[Proposition~2.3]{LTY26}. For $|t| \le 4$, the function $e^{kt}|w|$ is at most $e^{4k}\max|w|$. We start a chain of three-ball inequalities \eqref{eq:4.19} where $|w|$ is close to its maximum and show that $M_p(r) \ge e^{-C(1 + k)}\max|w|$ for a fixed radius $r$ and for all centers $p$ with $|t| \le 2$. From \eqref{eq:4.18} we then get \eqref{eq:4.20}.

\subsection{Subdivision of Boundary Cubes}
\label{sec:4.3}

We return to the reflected collar coordinates $y = (z, s)$ on a fixed boundary chart $U_0 \Subset U$ from Proposition~\ref{prop:4.3}, with interface $\Pi = \{s = 0\}$. By a \emph{boundary cube} $Q \subset U_0$ we mean a closed axis-parallel coordinate cube centered on $\Pi$ with side length $\ell(Q)$, and we write $Q^+ := Q \cap \{s > 0\}$. We choose $K_0 > 1$ large enough in terms of the uniform ellipticity and collar chart constants, and we shrink $r_0$ and $r_{\mathrm{glob}}$ if needed so that $r_0, r_{\mathrm{glob}} \le 1$.

We call a boundary cube $Q \subset U_0$ \emph{admissible} if $K_0 \ell(Q) \le \min\{r_{\mathrm{glob}}, r_0 / 4\}$ (so $\ell(Q) < 1$) and $\mathcal{E}_p(2 K_0 \ell(Q)) \subset U$ for all $p \in Q$. Every subcube $q \subset Q$ stays admissible automatically. We define the local boundary doubling index of $Q$ by
\begin{equation}\label{eq:4.21}
\mathcal{N}(Q) := \sup\bigl\{D_p(r) : p \in Q,\ 0 < r < K_0 \ell(Q)\bigr\}.
\end{equation}
By Proposition~\ref{prop:4.3}, we have $0 \le \mathcal{N}(Q) \le C(1 + k) < \infty$, and $q \subset Q$ implies $\mathcal{N}(q) \le \mathcal{N}(Q)$. Note that $\mathcal{N}(Q)$ is a three-dimensional cube index, not the plane ratio $N(Q)$ of Section~\ref{sec:3}. When we divide $Q$ into $J^3$ congruent closed subcubes for an odd integer $J \ge 3$, we get $J^2$ middle cubes meeting $\Pi$, and we write $\mathcal{B}_J(Q)$ for their collection.

\begin{lemma}[The doubling index drops]\label{lem:4.4}
There exist constants $\mathcal{N}_0 \ge 1$ and an odd integer $J_0 \ge 3$, depending only on the fixed chart and coefficient bounds (independent of $\alpha \in [0, \infty]$ and $k$), such that for every odd $J \ge J_0$, every admissible boundary cube $Q$ with $\mathcal{N}(Q) > \mathcal{N}_0$ contains at least one middle subcube $q \in \mathcal{B}_J(Q)$ satisfying
\begin{equation}\label{eq:4.22}
\mathcal{N}(q) \le \frac{\mathcal{N}(Q)}{2}.
\end{equation}
\end{lemma}

For flat domains this is \cite[Lemma~3.1]{LTY26}, and the idea goes back to Logunov's hyperplane lemma \cite[Lemma~4.1]{Log18a} (see also \cite[Lemma~7]{LMNN21}). We prove it by contradiction in Appendix~\ref{app:C}. If every middle subcube had doubling index above $\mathcal{N}(Q)/2$, then $v$ would be very small in a thin layer around $\Pi$. We cut $v$ off in that layer and apply the three-ball inequality \eqref{eq:4.19} to an interface-free solution, so the smallness spreads to a full ball around the center of $Q$ and contradicts the bound $\mathcal{N}(Q)$ on the growth of $v$.

\begin{lemma}[A cube without zeros]\label{lem:4.5}
For every $\mathcal{N}_0 < \infty$, there exist $\ell_{\max} > 0$ and an odd integer $J_1 \ge 3$, independent of $\alpha \in [0, \infty]$ and $k$, such that every admissible boundary cube $Q$ with $\ell(Q) \le \ell_{\max}$ and $\mathcal{N}(Q) \le \mathcal{N}_0$ admits, for every odd $J \ge J_1$, at least one middle subcube $q \in \mathcal{B}_J(Q)$ satisfying
\begin{equation}\label{eq:4.23}
\{v = 0\} \cap q^+ = \emptyset.
\end{equation}
\end{lemma}

For flat domains this is \cite[Lemma~3.2]{LTY26}, and for the Dirichlet condition it is \cite[Lemma~8]{LMNN21}. We give the compactness proof in Appendix~\ref{app:C}. On small cubes the rescaled solutions converge to a nonzero solution of a constant-coefficient problem in a half ball, which has a fixed sign above some disk of $\Pi$. Using a quadratic barrier, we then carry that sign back to the solutions themselves down to the interface.

\section{Proofs of Theorems~\ref{thm:1.1} and~\ref{thm:1.3}}
\label{sec:5}

We now combine Sections~\ref{sec:3} and~\ref{sec:4}. Theorem~\ref{thm:1.1} is the case $\sigma \equiv 1$, $\alpha_j = \mu_j$ of Theorem~\ref{thm:1.3}, so we prove Theorem~\ref{thm:1.3} with a constant that depends only on $(M, g, \sigma)$.

Let $(M, g)$ be a compact smooth surface with $C^{1,1}$ boundary, and fix a weight $\sigma \in C^{0,1}(\partial M)$ with $\sigma \ge \sigma_0 > 0$ and parameters $\boldsymbol{\alpha} \in [0, \infty]^m$. Take a nontrivial real eigenfunction $u$ solving
\[
-\Delta_g u = \lambda u \quad (\lambda > 0),
\qquad
\mathcal{B}_{\alpha_j \sigma} u = 0 \quad \text{on } \Gamma_j.
\]
Put $k := \sqrt{\lambda} > 0$ and form the harmonic lift $h(x, t) := e^{k t} u(x)$ on $D = M^\circ \times \mathbb{R}$, where $\mathcal{V} \equiv 0$. Fix an odd integer $J \ge \max\{J_0, J_1\}$ from Lemmas \ref{lem:4.4} and \ref{lem:4.5} for their common threshold $\mathcal{N}_0 \ge 1$. For any admissible boundary cube $Q$ inside a collar chart $U_0 \Subset U$, define its weight and its layer by
\begin{equation}\label{eq:5.1}
W(Q) := \bigl(1 + \mathcal{N}(Q)\bigr)\,\ell(Q)^2, \qquad U(Q) := Q^+ \setminus \bigcup_{q \in \mathcal{B}_J(Q)} q^+.
\end{equation}
The layer $U(Q)$ keeps a distance from the interface:
\begin{equation}\label{eq:5.2}
U(Q) \subset Q^+ \cap \left\{s \ge \frac{\ell(Q)}{2 J}\right\}.
\end{equation}

\subsection{From Doubling to Growth on One Layer}
\label{sec:5.1}

On flat domains, \cite[eq.~(4.2)]{LTY26} bounds the length in a layer by the Donnelly--Fefferman estimate for harmonic functions. On smooth surfaces we use the next lemma in its place, passing from the three-dimensional doubling index $\mathcal{N}(Q)$ to the two-dimensional growth $E(Q_0, 0)$.

We cover two cases in the lemma:
\begin{enumerate}
\item[(i)] $V \equiv 0$, $\phi \equiv 0$, $\lambda > 0$, and $k = \sqrt{\lambda}$. This case is enough for Theorems~\ref{thm:1.1} and~\ref{thm:1.3}, and we put $k_{\mathrm{eff}} := \sqrt{\lambda}$.
\item[(ii)] $k \ge 1$ is the shifted frequency that we use in Section~\ref{sec:6}. Here we put $k_{\mathrm{eff}} := \max\{k, k_{\lambda, V}\}$, where we compute $k_{\lambda, V}$ in the charts of Lemma~\ref{lem:2.1}.
\end{enumerate}

\begin{lemma}[Length in one layer]\label{lem:5.1}
Let $u$ be a nontrivial solution of $-\Delta_g u + V u = \lambda u$ in $M^\circ$ with $V \in C^\infty(\overline{M})$, let $\phi \in C(\overline{M})$, and suppose the lift $h(x, t) = e^{k t} w(x)$ of $w = e^{\phi} u$ satisfies the hypotheses of Section \ref{sec:4} on a boundary collar chart $(U, \Phi)$, in case (i) or in case (ii). There exist constants $\ell_1 > 0$ and $C_J > 0$, depending only on $(M, g)$, $J$, and the fixed data $\sigma$ (together with $V$, $\|\phi\|_{L^\infty}$ and bounds for the coefficients of the lifted equation in case (ii)), and independent of $\lambda$, $k$, $\boldsymbol{\alpha} \in [0, \infty]^m$, and $\ell(Q)$, such that every admissible boundary cube $Q \subset U_0$ with $\ell(Q) \le \ell_1$ obeys
\begin{equation}\label{eq:5.3}
\int_{I_t(Q)} \mathcal{H}_g^1\bigl(Z_u \cap \pi_M(\Phi(\overline{U(Q)}))\bigr)\,dt \le C_J \operatorname{Vol}_{\bar{g}}\bigl(\Phi(U(Q))\bigr)\, k_{\mathrm{eff}} + C_J W(Q),
\end{equation}
where $I_t(Q)$ is the $t$-interval of $Q$ (of length $\ell(Q)$) and $\pi_M : M \times \mathbb{R} \to M$ is the projection onto the surface factor.
\end{lemma}

\begin{proof}
We first assume $\phi \equiv 0$, so that $w = u$. Write $\ell := \ell(Q)$. The set $\pi_M(\Phi(\overline{U(Q)}))$ is the $\Phi_M$-image of
\[
I_{x_1}(Q) \times \left[\frac{\ell}{2J}, \frac{\ell}{2}\right],
\]
and its distance from $\partial M$ is at least a constant times $\ell / J$. If $\ell_1$ is small, it lies in one isothermal chart $(W_\beta, \psi_\beta)$ of Lemma~\ref{lem:2.1}. Let $t_0$ be the midpoint of $I_t(Q)$. For a point $x_0$ of this set put
\[
x_{Q_0} := \psi_\beta(x_0), \qquad p_0 := \Phi^{-1}(x_0, t_0) \in \overline{U(Q)} \subset Q .
\]
There are constants $a, c_J > 0$ and an integer $m_0 \ge 2$, depending only on $(M, g)$ and $J$ (and, in case (ii), on bounds for the coefficients of the lifted equation), such that the lengths
\[
\ell_0 := c_J \ell \le 1, \qquad r_{\mathrm{in}} := a\ell_0, \qquad r_{\mathrm{out}} := 2^{m_0} r_{\mathrm{in}} < K_0 \ell
\]
have the following properties. The disk $D_{2R\ell_0}(x_{Q_0})$ lies in $\psi_\beta(M^\circ \cap W_\beta)$, the ellipsoid $\mathcal{E}_{p_0}(2r_{\mathrm{in}})$ lies in $U \cap \{s > 0\}$, and
\begin{equation}\label{eq:5.4}
\Phi\bigl(\mathcal{E}_{p_0}(2 r_{\mathrm{in}})\bigr) \subset \psi_\beta^{-1}\bigl(D_{\ell_0}(x_{Q_0})\bigr) \times (t_0 - \ell_0, t_0 + \ell_0),
\end{equation}
\begin{equation}\label{eq:5.5}
\psi_\beta^{-1}\bigl(D_{R\ell_0}(x_{Q_0})\bigr) \times \{t_0\} \subset \Phi\bigl(\mathcal{E}_{p_0}(r_{\mathrm{out}})\bigr).
\end{equation}
The constants are chosen in Appendix~\ref{app:C}.

Cover the compact planar set $\psi_\beta(\pi_M(\Phi(\overline{U(Q)})))$ by at most $N_J = O_J(1)$ closed coordinate squares $Q_0^{(1)}, \dots, Q_0^{(N_J)}$ of side length $\ell_0 = c_J \ell$, each centered at $x_{Q_0^{(i)}} = \psi_\beta(x_0^{(i)})$ with $x_0^{(i)} \in \pi_M(\Phi(\overline{U(Q)}))$. Fix one square $Q_0 = Q_0^{(i)}$ with center $x_{Q_0} = \psi_\beta(x_0)$ and center $p_0 = \Phi^{-1}(x_0, t_0) \in \overline{U(Q)} \subset Q$. Because $h$ is smooth and hence continuous on $M^\circ \times \mathbb{R}$, its pointwise restriction to the slice $\{t = t_0\}$ in \eqref{eq:5.5} is dominated by the essential supremum $M_{p_0}(r_{\mathrm{out}})$: on $D_{R\ell_0}(x_{Q_0})$ we have $|u \circ \psi_\beta^{-1}(x)| = e^{-k t_0} |h(\psi_\beta^{-1}(x), t_0)| \le e^{-k t_0} M_{p_0}(r_{\mathrm{out}})$. Integrating the square over the disk $D_{R\ell_0}(x_{Q_0})$ of area $\pi R^2 \ell_0^2$ gives the numerator bound
\begin{equation}\label{eq:5.6}
\|u \circ \psi_\beta^{-1}\|_{L^2(D_{R\ell_0}(x_{Q_0}))} \le \sqrt{\pi} R \ell_0 \, e^{-k t_0} M_{p_0}(r_{\mathrm{out}}).
\end{equation}

For the denominator, apply the estimate \eqref{eq:4.16} to $v = h \circ \Phi$ at the same center $p_0$ and radius $r_{\mathrm{in}} \asymp \ell_0$. Combining \eqref{eq:5.4} with the uniform Jacobian comparability between $\Phi(\mathcal{E}_{p_0}(2 r_{\mathrm{in}}))$ and $D_{\ell_0}(x_{Q_0}) \times (t_0 - \ell_0, t_0 + \ell_0)$, we get
\begin{equation}\label{eq:5.7}
\begin{aligned}
M_{p_0}(r_{\mathrm{in}})^2
&\le C r_{\mathrm{in}}^{-3} \int_{\mathcal{E}_{p_0}(2 r_{\mathrm{in}})} v^2\,dy \\
&\le C' \ell_0^{-3} \int_{t_0 - \ell_0}^{t_0 + \ell_0} e^{2 k t}\,dt \int_{D_{\ell_0}(x_{Q_0})} |u \circ \psi_\beta^{-1}(x)|^2\,dx \\
&\le 2 C' \ell_0^{-2} e^{2 k (t_0 + \ell_0)} \|u \circ \psi_\beta^{-1}\|_{L^2(D_{\ell_0}(x_{Q_0}))}^2.
\end{aligned}
\end{equation}
Taking square roots shows that $\|u \circ \psi_\beta^{-1}\|_{L^2(D_{\ell_0}(x_{Q_0}))} \ge C''^{-1} \ell_0 e^{-k(t_0 + \ell_0)} M_{p_0}(r_{\mathrm{in}})$. Dividing \eqref{eq:5.6} by this lower bound cancels both $\ell_0$ and $e^{-k t_0}$. Iterating $D_{p_0}(2^j r_{\mathrm{in}}) \le \mathcal{N}(Q)$ for $0 \le j < m_0$ (valid because $2^{m_0 - 1} r_{\mathrm{in}} < r_{\mathrm{out}} < K_0 \ell$) produces
\begin{equation}\label{eq:5.8}
\begin{aligned}
E(Q_0, 0)
&= \log \frac{\|u \circ \psi_\beta^{-1}\|_{L^2(D_{R\ell_0}(x_{Q_0}))}}{\|u \circ \psi_\beta^{-1}\|_{L^2(D_{\ell_0}(x_{Q_0}))}} \\
&\le \log(\sqrt{\pi} R C'') + k \ell_0 + \log \frac{M_{p_0}(2^{m_0} r_{\mathrm{in}})}{M_{p_0}(r_{\mathrm{in}})}
\le C_0 + k \ell_0 + m_0 \mathcal{N}(Q).
\end{aligned}
\end{equation}

We now apply Corollary \ref{cor:3.4} on each connected open disk $\Omega_i := D_{2R\ell_0}(x_{Q_0^{(i)}})$ ($1 \le i \le N_J$), where $u \circ \psi_\beta^{-1}$ is nontrivial by the remark after Lemma~\ref{lem:3.1}, using $k_{\mathrm{eff}} = \sqrt{\lambda}$ in case (i) and $k_{\mathrm{eff}} = \max\{k, k_{\lambda, V}\}$ in case (ii). Inserting \eqref{eq:5.8} into \eqref{eq:1.6} and noting that $k \ell_0$ multiplies $\ell_0$ to produce $\ell_0^2 k \le \ell_0^2 k_{\mathrm{eff}}$, we obtain
\begin{equation}\label{eq:5.9}
\begin{aligned}
\mathcal{H}^1\bigl(Q_0^{(i)} \cap Z_{u \circ \psi_\beta^{-1}}\bigr)
&\le C \ell_0^2 k_{\mathrm{eff}} + C \ell_0\bigl(1 + C_0 + k \ell_0 + m_0 \mathcal{N}(Q)\bigr) \\
&\le C' \ell_0^2 k_{\mathrm{eff}} + C' \ell_0\bigl(1 + \mathcal{N}(Q)\bigr).
\end{aligned}
\end{equation}
Since $\psi_\beta^{-1}$ is $\sqrt{p_{\max}}$-Lipschitz into $(M, g)$ and $\ell_0 = c_J \ell$, summing \eqref{eq:5.9} over the $N_J = O_J(1)$ squares covering $\pi_M(\Phi(\overline{U(Q)}))$ gives
\begin{equation}\label{eq:5.10}
\mathcal{H}_g^1\bigl(Z_u \cap \pi_M(\Phi(\overline{U(Q)}))\bigr) \le C_1(J) \ell^2 k_{\mathrm{eff}} + C_1(J) \ell\bigl(1 + \mathcal{N}(Q)\bigr).
\end{equation}
Integrating the constant right-hand side of \eqref{eq:5.10} over $I_t(Q)$ (of length $\ell$) and using $\operatorname{Vol}_{\bar{g}}(\Phi(U(Q))) \asymp_J \ell^3$ (as $\Phi$ is uniformly bi-Lipschitz and $U(Q)$ has Euclidean volume $(1 - J^{-1})\ell^3 / 2$), we conclude that
\[
\begin{aligned}
\int_{I_t(Q)} \mathcal{H}_g^1\bigl(Z_u \cap \pi_M(\Phi(\overline{U(Q)}))\bigr)\,dt
&\le C_1(J) \ell^3 k_{\mathrm{eff}} + C_1(J) \ell^2\bigl(1 + \mathcal{N}(Q)\bigr) \\
&\le C_J \operatorname{Vol}_{\bar{g}}\bigl(\Phi(U(Q))\bigr)\, k_{\mathrm{eff}} + C_J W(Q),
\end{aligned}
\]
which proves \eqref{eq:5.3} when $\phi \equiv 0$. For general $\phi$, the steps up to \eqref{eq:5.8} hold with $w$ in place of $u$. Since $u = e^{-\phi} w$, the growth of $u$ on the two disks differs from that of $w$ by at most $2\|\phi\|_{L^\infty}$. The function $u$ has the same zeros as $w$ and solves an equation with smooth coefficients, so Corollary~\ref{cor:3.4} applies to $u$ as before.
\end{proof}

\subsection{Summation over All Layers}
\label{sec:5.2}

We now sum over the generations of boundary cubes and integrate in $t$, as in \cite[Section~4]{LTY26}.

\begin{proposition}[Length in a root cube]\label{prop:5.2}
Under the hypotheses of Lemma~\ref{lem:5.1}, fix an odd integer $J \ge \max\{J_0, J_1\}$ from Lemmas \ref{lem:4.4} and \ref{lem:4.5}, and let $Q_{\mathrm{root}} \subset U_0$ be any admissible boundary cube with $\ell(Q_{\mathrm{root}}) \le \min\{\ell_{\max}, \ell_1\}$. Then
\begin{equation}\label{eq:5.11}
\begin{aligned}
\int_{I_t(Q_{\mathrm{root}})} \mathcal{H}_g^1\bigl(Z_u \cap \pi_M(\Phi(Q_{\mathrm{root}}^+))\bigr)\,dt
&\le C_J \operatorname{Vol}_{\bar{g}}\bigl(\Phi(Q_{\mathrm{root}}^+)\bigr)\, k_{\mathrm{eff}} \\
&\qquad + 4 J^2 C_J W(Q_{\mathrm{root}}).
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Starting from $\mathcal{A}_0 := \{Q_{\mathrm{root}}\}$, define inductively the collection $\mathcal{A}_j$ of active boundary cubes at depth $j \ge 0$. Subdivide each $Q \in \mathcal{A}_j$ into $J^3$ equal subcubes, and place a middle child $q \in \mathcal{B}_J(Q)$ in $\mathcal{A}_{j+1}$ if and only if $\{v = 0\} \cap q^+ \neq \emptyset$. Every $Q \in \mathcal{A}_j$ has side $\ell(Q) = J^{-j} \ell(Q_{\mathrm{root}}) \le \min\{\ell_{\max}, \ell_1\}$ and inherits admissibility. We claim that every active cube $Q \in \mathcal{A}_j$ satisfies
\begin{equation}\label{eq:5.12}
\sum_{q \in \mathcal{B}_J(Q) \cap \mathcal{A}_{j+1}} W(q) \le \left(1 - \frac{1}{4 J^2}\right) W(Q).
\end{equation}

To check \eqref{eq:5.12}, note that $\#\mathcal{B}_J(Q) = J^2$, and each $q \in \mathcal{B}_J(Q)$ has $\ell(q)^2 = J^{-2} \ell(Q)^2$ and $\mathcal{N}(q) \le \mathcal{N}(Q)$, so $W(q) \le J^{-2} W(Q)$. When $\mathcal{N}(Q) > \mathcal{N}_0 \ge 1$, Lemma \ref{lem:4.4} supplies a child $q_* \in \mathcal{B}_J(Q)$ with $\mathcal{N}(q_*) \le \mathcal{N}(Q)/2$, so $1 + \mathcal{N}(q_*) \le \frac{3}{4}(1 + \mathcal{N}(Q))$ and at least $\frac{1}{4} J^{-2} W(Q)$ is saved. When $\mathcal{N}(Q) \le \mathcal{N}_0$, Lemma \ref{lem:4.5} supplies an inactive child $q_* \in \mathcal{B}_J(Q)$ with $\{v = 0\} \cap q_*^+ = \emptyset$, saving a full $J^{-2} W(Q) > \frac{1}{4} J^{-2} W(Q)$. Iterating \eqref{eq:5.12} across depths $j \ge 0$ yields
\begin{equation}\label{eq:5.13}
\sum_{j=0}^\infty \sum_{Q \in \mathcal{A}_j} W(Q) \le \sum_{j=0}^\infty \left(1 - \frac{1}{4 J^2}\right)^j W(Q_{\mathrm{root}}) = 4 J^2 W(Q_{\mathrm{root}}).
\end{equation}

Now consider the slice decomposition of $Z_u$ inside $\Phi(Q_{\mathrm{root}}^+)$. For any $t \in I_t(Q_{\mathrm{root}})$ and $x \in Z_u \cap \pi_M(\Phi(Q_{\mathrm{root}}^+))$, the point $y := \Phi^{-1}(x, t) \in Q_{\mathrm{root}}^+$ has normal coordinate $s(y) > 0$ and satisfies $v(y) = e^{k t + \phi(x)} u(x) = 0$. At depth $j$, the active middle upper halves $\bigcup_{Q \in \mathcal{A}_j} Q^+$ stay inside $\{0 < s \le \ell(Q_{\mathrm{root}}) / (2 J^j)\}$, whose thickness vanishes as $j \to \infty$. Some finite depth $j \ge 0$ and active cube $Q \in \mathcal{A}_j$ must therefore satisfy $y \in U(Q) \subset \overline{U(Q)}$ (two adjacent closed active cubes at the same depth may share a face containing $y$), forcing $t \in I_t(Q)$ and $x \in Z_u \cap \pi_M(\Phi(\overline{U(Q)}))$. Hence, for all $t \in I_t(Q_{\mathrm{root}})$,
\begin{equation}\label{eq:5.14}
Z_u \cap \pi_M(\Phi(Q_{\mathrm{root}}^+)) \subset \bigcup_{j=0}^\infty \bigcup_{\substack{Q \in \mathcal{A}_j \\ t \in I_t(Q)}} \bigl(Z_u \cap \pi_M(\Phi(\overline{U(Q)}))\bigr).
\end{equation}

Countable subadditivity of $\mathcal{H}_g^1$ on each fixed slice $t$, Tonelli's theorem on $I_t(Q_{\mathrm{root}})$, and Lemma~\ref{lem:5.1} (eq.~\eqref{eq:5.3}) together give
\begin{equation}\label{eq:5.15}
\begin{aligned}
&\int_{I_t(Q_{\mathrm{root}})} \mathcal{H}_g^1\bigl(Z_u \cap \pi_M(\Phi(Q_{\mathrm{root}}^+))\bigr)\,dt \\
&\qquad \le \sum_{j=0}^\infty \sum_{Q \in \mathcal{A}_j} \left(C_J \operatorname{Vol}_{\bar{g}}\bigl(\Phi(U(Q))\bigr)\, k_{\mathrm{eff}} + C_J W(Q)\right).
\end{aligned}
\end{equation}
The layers $\{U(Q) : j \ge 0,\ Q \in \mathcal{A}_j\}$ are pairwise disjoint inside $Q_{\mathrm{root}}^+$ up to boundary faces of measure zero, and $\Phi$ is a diffeomorphism on $U$. Hence
\begin{equation}\label{eq:5.16}
\sum_{j=0}^\infty \sum_{Q \in \mathcal{A}_j} \operatorname{Vol}_{\bar{g}}\bigl(\Phi(U(Q))\bigr) \le \operatorname{Vol}_{\bar{g}}\bigl(\Phi(Q_{\mathrm{root}}^+)\bigr).
\end{equation}
Combining \eqref{eq:5.13}, \eqref{eq:5.15}, and \eqref{eq:5.16} gives \eqref{eq:5.11}.
\end{proof}

\begin{proof}[Proof of Theorems \ref{thm:1.1} and \ref{thm:1.3}]
Let $u$ be a nontrivial real eigenfunction of $-\Delta_g u = \lambda u$ ($\lambda > 0$) obeying $\mathcal{B}_{\alpha_j \sigma} u = 0$ on $\Gamma_j$ ($\alpha_j \in [0, \infty]$). The case $Z_u = \emptyset$ is trivial, so assume $Z_u \neq \emptyset$. Choose a small collar width $\delta_{\mathrm{bdry}} = \delta_{\mathrm{bdry}}(M, g, \sigma) > 0$ using all fixed data including $\sigma$, and cover the collar slab $\{x \in M^\circ : \operatorname{dist}_g(x, \partial M) < \delta_{\mathrm{bdry}}\} \times [-1, 1]$ by finitely many root cubes $\Phi_\gamma(Q_{\mathrm{root}, \iota}^+)$ ($1 \le \iota \le M_1$) in the collar charts of Section \ref{sec:2.3}, with $\ell(Q_{\mathrm{root}, \iota}) \le \min\{\ell_{\max}, \ell_1\}$ and $I_t(Q_{\mathrm{root}, \iota}) \subset [-3/2, 3/2]$. Applying Proposition~\ref{prop:5.2} to each $Q_{\mathrm{root}, \iota}$ with $k = k_{\mathrm{eff}} = \sqrt{\lambda}$ and bounding $W(Q_{\mathrm{root}, \iota}) \le C(1 + \sqrt{\lambda})$ via Proposition \ref{prop:4.3}, we integrate over $t \in [-1, 1]$ to obtain
\begin{equation}\label{eq:5.17}
\begin{aligned}
&2\,\mathcal{H}_g^1\bigl(Z_u \cap \{0 < \operatorname{dist}_g(\cdot, \partial M) < \delta_{\mathrm{bdry}}\}\bigr) \\
&\qquad = \int_{-1}^1 \mathcal{H}_g^1\bigl(Z_u \cap \{0 < \operatorname{dist}_g(\cdot, \partial M) < \delta_{\mathrm{bdry}}\}\bigr)\,dt \\
&\qquad \le \sum_{\iota=1}^{M_1} \int_{I_t(Q_{\mathrm{root}, \iota})} \mathcal{H}_g^1\bigl(Z_u \cap \pi_M(\Phi_\gamma(Q_{\mathrm{root}, \iota}^+))\bigr)\,dt
\le C_1(M, g, \sigma)\bigl(1 + \sqrt{\lambda}\bigr).
\end{aligned}
\end{equation}

The compact set $K_{\mathrm{int}} := \{x \in M^\circ : \operatorname{dist}_g(x, \partial M) \ge \delta_{\mathrm{bdry}}\} \Subset M^\circ$ is treated with Theorem~\ref{thm:1.2}(b). Set $U_{\mathrm{int}} := \{x \in M^\circ : \operatorname{dist}_g(x, \partial M) > \delta_{\mathrm{bdry}}/2\} \Subset M^\circ$ and apply the theorem with $U$ a connected component of $U_{\mathrm{int}}$ and $K = K_{\mathrm{int}} \cap U$; only finitely many components meet $K_{\mathrm{int}}$. Take $\ell_0 \le \ell_*$ in Theorem~\ref{thm:1.2}(b), and let $r_{\mathrm{int}, 0} = \ell_0/\Lambda$ and $r_{\mathrm{int}, 1} = \Lambda R \ell_0$ be its two radii. We choose $\ell_0$ so small that every $x \in K_{\mathrm{int}}$ satisfies $B_g(x, r_{\mathrm{int}, 1}) \Subset U_{\mathrm{int}}$, while the interior chart ellipsoids centered at $p = (x, 0)$ satisfy $\Phi_{\mathrm{int}}(\mathcal{E}_p(2 \tilde{r}_0)) \subset B_g(x, r_{\mathrm{int}, 0}) \times (-r_{\mathrm{int}, 0}, r_{\mathrm{int}, 0})$ and $B_g(x, r_{\mathrm{int}, 1}) \times \{0\} \subset \Phi_{\mathrm{int}}(\mathcal{E}_p(2^{m_{\mathrm{int}}} \tilde{r}_0))$ with $2^{m_{\mathrm{int}} - 1} \tilde{r}_0 \le r_{\mathrm{glob}}$ for a fixed integer $m_{\mathrm{int}}$.

At $t_0 = 0$, the estimate \eqref{eq:5.6}--\eqref{eq:5.8} combined with Proposition \ref{prop:4.3} gives
\[
\sup_{x \in K_{\mathrm{int}}} \log\frac{\|u\|_{L^2(B_g(x, r_{\mathrm{int}, 1}))}}{\|u\|_{L^2(B_g(x, r_{\mathrm{int}, 0}))}}
\le C_0 + r_{\mathrm{int}, 0} \sqrt{\lambda} + m_{\mathrm{int}} C(1 + \sqrt{\lambda})
\le C'(1 + \sqrt{\lambda}).
\]
Substituting this into Theorem~\ref{thm:1.2}(b) produces
\begin{equation}\label{eq:5.18}
\mathcal{H}_g^1(Z_u \cap K_{\mathrm{int}}) \le C_2(M, g, \sigma)\bigl(1 + \sqrt{\lambda}\bigr).
\end{equation}
Adding \eqref{eq:5.17} and \eqref{eq:5.18} gives
\begin{equation}\label{eq:5.19}
\mathcal{H}_g^1(Z_u) \le C_3(M, g, \sigma)\bigl(1 + \sqrt{\lambda}\bigr),
\end{equation}
where $C_3$ is independent of $\lambda > 0$ and $\boldsymbol{\alpha} \in [0, \infty]^m$, and depends only on $(M, g)$ when $\sigma \equiv 1$.

It remains to absorb $1$ into $\sqrt{\lambda}$, as at the end of \cite[Section~4]{LTY26}. On $M^\circ$, $u$ must change sign: if $u \ge 0$ and $u \not\equiv 0$, then $-\Delta_g u = \lambda u \ge 0$ implies $u > 0$ in $M^\circ$ by the strong minimum principle, which contradicts $Z_u \neq \emptyset$. Set $u_+ := \max\{u, 0\}$ and $u_- := \max\{-u, 0\}$. Both are nonzero in $H^1_{\Gamma_D}(M) \subseteq H^1(M)$, with $u_+ u_- = 0$ and $\langle \nabla_g u_+, \nabla_g u_- \rangle_g = 0$ almost everywhere. Testing \eqref{eq:1.2} with weights $\alpha_j \sigma$ against $u_\pm$ and dropping the nonnegative boundary terms gives
\[
\int_M |\nabla_g u_\pm|_g^2\,d\operatorname{vol}_g
\le \lambda \int_M u_\pm^2\,d\operatorname{vol}_g.
\]
The functions $u_+$ and $u_-$ span a two-dimensional subspace of $H^1(M)$ on which the Neumann Rayleigh quotient is at most $\lambda$. Write $\lambda_2^{\mathrm{Neu}}(M, g)$ for the first positive Neumann eigenvalue of the compact connected $C^{1,1}$ surface $(M, g)$; it is strictly positive by compactness of $H^1(M) \hookrightarrow L^2(M)$. By the Courant--Fischer min--max principle,
\[
\lambda \ge \lambda_2^{\mathrm{Neu}}(M, g) > 0,
\qquad
1 \le \bigl(\lambda_2^{\mathrm{Neu}}(M, g)\bigr)^{-1/2} \sqrt{\lambda}.
\]
Substituting this into \eqref{eq:5.19} gives $\mathcal{H}_g^1(Z_u) \le C(M, g, \sigma)\sqrt{\lambda}$ uniformly over all $\boldsymbol{\alpha} \in [0, \infty]^m$ and all $\lambda > 0$. Setting $\sigma \equiv 1$ proves Theorem \ref{thm:1.1}, while general positive $\sigma \in C^{0,1}(\partial M)$ proves Theorem \ref{thm:1.3}.
\end{proof}

\section{Proof of Theorem~\ref{thm:1.4}}
\label{sec:6}

Part~(a) requires only one adjustment to the proof of Theorem~\ref{thm:1.3}. Every eigenvalue satisfies $\lambda \ge -\|V\|_{L^\infty}$, so setting $M_0 := \|V\|_{L^\infty} + 1$ and lifting $u$ via $h = e^{kt}u$ with $k = \sqrt{\lambda + M_0} \ge 1$ yields
\[
-\Delta_{\bar{g}} h + \bigl(V + M_0\bigr) h = 0,
\]
with a smooth positive potential $V + M_0 \ge 1$. Since Section~\ref{sec:4} already allows such potentials, the doubling index is again at most $C(1 + k)$, while inside the surface Corollary~\ref{cor:3.4} handles any smooth potential.

In part~(b), the Robin term can have the wrong sign, so we cannot apply Section~\ref{sec:4} directly. We remove the term by a change of the unknown function. For constant $\mu$, Zhu \cite[Section~2]{Zhu23} used the factor $e^{-\mu d}$, with $d$ the distance to the boundary, to turn a Robin condition into a Neumann condition; the idea comes from the work of Bellov\'a and Lin \cite{BL15} on Steklov eigenfunctions. Below we build such a factor for a variable coefficient $\tau$ and a boundary that is only $C^{2,1}$.

\begin{lemma}[Gauge function]\label{lem:6.1}
Let $(M, g)$ be a compact smooth Riemannian surface with $C^{2,1}$ boundary $\partial M = \Gamma_D \sqcup \Gamma_R$, and let $\tau \in C^{1,1}(\partial M)$ be any real-valued function. There exists a real-valued function $\phi \in C^{2,1}(\overline{M})$ such that
\begin{equation}\label{eq:6.5}
\phi|_{\partial M} = 0, \qquad \partial_\nu \phi = \tau \quad \text{on } \Gamma_R, \qquad \partial_\nu \phi = 0 \quad \text{on } \Gamma_D,
\end{equation}
so that $\Delta_g \phi \in C^{0,1}(\overline{M})$ is globally Lipschitz on $\overline{M}$.
\end{lemma}

Near $\Gamma_R$ we take $\phi$ to be the distance-like coordinate $\tilde{s}$ times an average of $-\tau / |\nabla_g \tilde{s}|_g$ over the scale $\tilde{s}$, since averaging gains the derivative that $\tau \in C^{1,1}$ lacks.

We put $w := e^\phi u$. Then $w$ has the same zeros as $u$, vanishes on $\Gamma_D$, and satisfies the Neumann condition on $\Gamma_R$. The equation for $w$ stays in divergence form with no first-order term:
\[
-\operatorname{div}_g\bigl(e^{-2\phi}\nabla_g w\bigr) + e^{-2\phi}\bigl(V + \Delta_g \phi - |\nabla_g \phi|_g^2\bigr) w = \lambda e^{-2\phi} w .
\]
By Lemma~\ref{lem:6.1} the new potential is Lipschitz, so we lift $w$ as in part~(a) and get the doubling bound from Section~\ref{sec:4}. Inside the surface, however, we apply the growth-to-length inequality to $u$ itself, which solves an equation with smooth coefficients. We can do this because the growths of $u$ and $w$ differ by at most $2\|\phi\|_{L^\infty}$. We give the proofs of Lemma~\ref{lem:6.1}, Theorem~\ref{thm:1.4}, and Remark~\ref{rem:1.6} in Appendix~\ref{app:D}.

\section{Discussion}
\label{sec:7}

In our proof we handle the boundary and the interior in two separate ways. Near the boundary we care only about the growth of $u$, and we control it with a Lipschitz reflection in three dimensions. Inside the surface we use only the smoothness of $g$, and the boundary condition plays no role.

The restriction to surfaces is essential. On closed manifolds the upper bound fails for some smooth metrics in every dimension $n \ge 3$ \cite{Ope26b, Ope26c}. When we take a product with an interval, as in \cite{XZ26} for Steklov eigenfunctions, we get examples with boundary for every $n \ge 4$.

\begin{proposition}[Failure in higher dimensions]\label{prop:7.1}
For every $n \ge 4$ there is a compact smooth Riemannian manifold $M$ of dimension $n$ with smooth boundary such that, for every choice of the parameters $\boldsymbol{\mu} \in [0, \infty]^2$ on its two boundary components, there are eigenfunctions $v_j$ of the $n$-dimensional analogue of \eqref{eq:1.1} on $M$ with eigenvalues $\Lambda_j \to \infty$ and
\[
\frac{\mathcal{H}^{n-1}(Z_{v_j})}{\sqrt{\Lambda_j}} \longrightarrow \infty .
\]
\end{proposition}

\begin{proof}
By \cite{Ope26b, Ope26c} there is a closed connected smooth manifold $N$ of dimension $n - 1 \ge 3$ with eigenfunctions $u_j$ and eigenvalues $\lambda_j \to \infty$ satisfying $\mathcal{H}^{n-2}(Z_{u_j}) / \sqrt{\lambda_j} \to \infty$. Equip $M = N \times [0, 1]$ with the product metric, and let $\varphi > 0$ on $(0, 1)$ be the first eigenfunction of $-\varphi'' = \kappa \varphi$ on $[0, 1]$ for the boundary parameters $\mu_1, \mu_2$, so that $0 \le \kappa \le \pi^2$. Then $v_j(x, y) = u_j(x)\varphi(y)$ is an eigenfunction on $M$ with eigenvalue $\Lambda_j = \lambda_j + \kappa$ and interior nodal set $Z_{u_j} \times (0, 1)$. Since nodal sets are rectifiable \cite{HS89}, the product has measure $\mathcal{H}^{n-2}(Z_{u_j})$, and therefore
\[
\frac{\mathcal{H}^{n-1}(Z_{v_j})}{\sqrt{\Lambda_j}} = \frac{\mathcal{H}^{n-2}(Z_{u_j})}{\sqrt{\lambda_j + \kappa}} \longrightarrow \infty . \qedhere
\]
\end{proof}

In dimension three this construction yields nothing, since closed surfaces satisfy the upper bound. Yet the counterexamples on $S^3$ in \cite{Ope26b} modify the round metric only inside a fixed region, which suggests that the failure is local and cannot be prevented by a distant boundary.

\begin{conjecture}[Dimension three]\label{conj:7.2}
There is a compact smooth Riemannian manifold of dimension three with nonempty smooth boundary on which the upper bound $C\sqrt{\lambda}$ fails for Dirichlet eigenfunctions.
\end{conjecture}

On surfaces we next ask how much regularity the boundary needs.

\begin{conjecture}[Dirichlet condition on $C^1$ boundaries]\label{conj:7.3}
Let $(M, g)$ be a compact smooth Riemannian surface with $C^1$ boundary. There is a constant $C(M, g)$ such that every Dirichlet eigenfunction with eigenvalue $\lambda$ satisfies $\mathcal{H}_g^1(Z_u) \le C(M, g)\sqrt{\lambda}$.
\end{conjecture}

For flat $C^1$ domains this is a theorem \cite{LMNN21}. There analyticity is used only inside the domain, and we can put Theorem~\ref{thm:1.2} in place of that step. What remains is to extend the growth bound near a $C^1$ boundary to curved metrics. For Neumann and Robin conditions we do not know what to expect below $C^{1,1}$.

Next we ask about large negative Robin parameters.

\begin{conjecture}[Negative Robin parameters]\label{conj:7.4}
Let $(M, g)$ be a compact smooth Riemannian surface with smooth boundary. There is a constant $C(M, g)$ such that every eigenfunction with $\partial_\nu u + \mu u = 0$ on $\partial M$ and constant $\mu < 0$ satisfies
\[
\mathcal{H}_g^1(Z_u) \le C(M, g)\bigl(1 + \sqrt{\lambda_+} + |\mu|\bigr).
\]
\end{conjecture}

We cannot omit the term $|\mu|$. On the unit disk, take $u = r^j \cos(j\theta)$ with an integer $j \ge 1$. Then $\Delta u = 0$ and $\partial_\nu u = j u$, so $u$ is an eigenfunction with $\mu = -j$ and $\lambda = 0$, and its nodal set consists of $j$ diameters of total length $2j = 2|\mu|$. The conjecture is known in three cases. For bounded $\mu$ it follows from Remark~\ref{rem:1.6}, and for $\lambda = 0$ it is the upper bound for Steklov eigenfunctions \cite[Theorem~1.1]{XZ26}. For analytic metrics and boundaries, Zhu proved the bound $C(|\mu| + \sqrt{|\lambda|})$ when $|\mu|$ or $|\lambda|$ is large \cite[Theorem~2 and Remark~1]{Zhu23}, which has the form of the conjecture since $\lambda \ge -C(M, g)(1 + \mu^2)$ by the trace inequality. On any compact subset of $M^\circ$, we already get the bound for smooth metrics from Zhu's doubling inequality and Theorem~\ref{thm:1.2}(b), so the difficulty lies near the boundary. Our proof does not yield the general case, since the coefficient $e^{-2\phi}$ in Section~\ref{sec:6} has size $e^{C|\mu|}$ when $\mu$ is large.

\begin{question}[Change of condition inside a component]\label{ques:7.5}
Suppose that the boundary components are divided into finitely many arcs, with a parameter $\mu \in [0, \infty]$ on each arc. Is there a constant $C$, depending only on $(M, g)$ and on the arcs, for which the bound $C\sqrt{\lambda}$ still holds?
\end{question}

At a point where a Dirichlet arc meets a Neumann arc, the eigenfunction behaves in general like the square root of the distance. It is then not Lipschitz, and the reflections of Section~\ref{sec:2.3} do not apply. If the boundary is of class $C^{2,\alpha}$, we can first flatten it by a conformal map. Then $z = \zeta^2$ turns the two arcs into the sides of a right angle, and we remove the boundary with an even and an odd reflection. That points to a positive answer for Dirichlet and Neumann arcs on such boundaries, but for $C^{1,1}$ boundaries and for Robin conditions uniformly in $\mu$ we do not know the answer.

\section*{Acknowledgments}

This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\appendix

\section{Proofs for Section~\ref{sec:2}: the Atlas and the Collar}
\label{app:A}

\begin{proof}[Proof of Lemma~\ref{lem:2.1}]
View $M$ as a compact $C^{1,1}$ submanifold-with-boundary of a smooth surface $\widehat{M}_0$. Since $g$ and $V$ are smooth up to $\partial M$, Whitney's extension theorem \cite{Whi34} applies, and each $x_0 \in \overline{M}$ has a neighborhood $U_{x_0} \subset \widehat{M}_0$ on which they extend smoothly to $g_{x_0}$ and $V_{x_0}$. Patching a finite subcover with a smooth partition of unity gives a smooth symmetric $2$-tensor $\hat{g}$ and $\widehat{V} \in C^\infty$ matching $g$ and $V$ on $\overline{M}$. By compactness, $\hat{g}$ stays positive definite on a smaller open surface $\widehat{M} \Supset \overline{M}$.

Smooth local isothermal coordinates exist on every smooth Riemannian surface~\cite[Section~1]{DK81}. Each $x \in \overline{M}$ therefore admits an open neighborhood $\widetilde{W}_x \Subset \widehat{M}$ mapped diffeomorphically by smooth isothermal coordinates $\psi_x$ onto a planar disk, containing a compactly contained concentric disk $\Omega_x \Subset \psi_x(\widetilde{W}_x)$ (with $W_x := \psi_x^{-1}(\Omega_x)$) where $\hat{g} = p_x(dx_1^2 + dx_2^2)$ and $p_x \in C^\infty(\overline{\Omega_x})$ is strictly positive.

Because $\Omega_x$ is convex inside $\psi_x(\widetilde{W}_x)$, straight coordinate segments give $d_{\hat{g}}(y, z) \le \sqrt{\sup p_x}\,|\psi_x(y) - \psi_x(z)|$. Cutting off $\psi_x$ smoothly with compact support in $\widetilde{W}_x$ bounds $|\nabla_{\hat{g}}(\chi \psi_x)|_{\hat{g}} \le C_x$ globally on $\widehat{M}$ and gives the reverse bound $|\psi_x(y) - \psi_x(z)| \le C_x d_{\hat{g}}(y, z)$ for all $y, z \in W_x$. Taking smaller concentric subdisks $W_x^0 \Subset W_x$ and a finite subcover $\{W_\beta^0\}_{\beta=1}^{N_0}$ of $\overline{M}$ gives \eqref{eq:2.1}, uniform bi-Lipschitz equivalence on each $W_\beta$, and a positive Lebesgue number $\delta_{\mathrm{iso}} > 0$ by compactness.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:2.2}]
Work in a smooth ambient coordinate chart $(U_0, \xi)$ of $\widehat{M}$ centered at $x_0 \in \Gamma_j$, identifying $U_0$ with an open neighborhood of $0 \in \mathbb{R}^2$ where $g$ is represented by a smooth positive-definite matrix field $g(x) \in C^\infty(\overline{U_0}; \mathbb{R}^{2 \times 2}_{\mathrm{sym}})$. Since $\Gamma_j$ is $C^{1,1}$, near $x_0$ it admits a unit $g$-speed $C^{1,1}$ parametrization $\gamma : (-r_*, r_*) \to U_0$ with $|\gamma'(x_1)|_g = 1$ and $\gamma'' \in L^\infty$. The unique $g$-unit inward normal $n_{\mathrm{in}}(x_1) \in \mathbb{R}^2$ along $\gamma$ is expressed algebraically in terms of $\gamma'(x_1)$ and $g(\gamma(x_1))$. Both are Lipschitz, so $n_{\mathrm{in}} \in C^{0,1}((-r_*, r_*); \mathbb{R}^2)$, and we extend $n_{\mathrm{in}}$ to a bounded Lipschitz map on $\mathbb{R}$.

Let $\eta \in C_c^\infty((-1, 1))$ be an even nonnegative mollifier with $\int_{\mathbb{R}} \eta(\tau)\,d\tau = 1$. For $s \neq 0$, write $\eta_{|s|}(\tau) := |s|^{-1}\eta(\tau / |s|)$ and $n_s(x_1) := (\eta_{|s|} * n_{\mathrm{in}})(x_1)$, with $n_0 := n_{\mathrm{in}}$, and set
\begin{equation}\label{eq:2.7}
\Phi_M(x_1, s) := \gamma(x_1) + s\, n_{|s|}(x_1), \qquad \Phi(x_1, t, s) := \bigl(\Phi_M(x_1, s), t\bigr).
\end{equation}
As in~\cite[Section~2]{LTY26}, the moment bounds $\int_{\mathbb{R}} D^k_{x_1, s} \eta_{|s|}(\tau)\,d\tau = 0$ and $\int_{\mathbb{R}} |\tau|\, |D^k_{x_1, s} \eta_{|s|}(\tau)|\,d\tau \le C |s|^{1-k}$ ($k = 1, 2$) pair with Lipschitz continuity of $n_{\mathrm{in}}$ to give
\begin{equation}\label{eq:2.8}
|n_{|s|} - n_{\mathrm{in}}| \le C|s|, \qquad |D_{x_1, s} n_{|s|}| + |s|\,|D^2_{x_1, s} n_{|s|}| \le C \qquad (s \neq 0).
\end{equation}
Differentiating \eqref{eq:2.7} with the bounds \eqref{eq:2.8} gives the boundary Jacobian and second-derivative control
\[
D\Phi_M(x_1, 0) = \bigl(\gamma'(x_1),\, n_{\mathrm{in}}(x_1)\bigr),
\qquad
\|D^2 \Phi_M\|_{L^\infty} \le C.
\]
Because $\gamma'$ and $n_{\mathrm{in}}$ are $g$-orthonormal, $D\Phi_M(x_1, 0)$ is invertible. Shrink $I_{x_1} \subset (-r_*, r_*)$ and $s_* > 0$. Then $\Phi_M$ is a $C^{1,1}$ diffeomorphism on $I_{x_1} \times (-s_*, s_*)$ that maps $\{s > 0\}$ into $M^\circ$ and $\{s = 0\}$ onto $\Gamma_j \cap \Phi_M(U)$.

Both $D\Phi$ and $\bar{g} \circ \Phi = \operatorname{diag}(g \circ \Phi_M, 1)$ are Lipschitz. The pullback metric $G = D\Phi^T (\bar{g} \circ \Phi) D\Phi$ is then Lipschitz, symmetric, uniformly positive definite, and independent of $t$. At $s = 0$, the columns $(\gamma'(x_1), 0)$, $(0, 1)$, and $(n_{\mathrm{in}}(x_1), 0)$ of $D\Phi(x_1, t, 0)$ are $\bar{g}$-orthonormal, so
\[
G(x_1, t, 0) = I_3, \qquad
b(z) = \sqrt{\det\bigl(G|_{\Pi_0}(z)\bigr)} = 1.
\]
Thus \eqref{eq:2.5} holds, with $b \equiv 1$ in arclength coordinates; for any other nondegenerate $C^{1,1}$ parametrization of $\Gamma_j$, one still has $0 < b_0 \le b \le b_1$.

Given $\varphi \in C_c^\infty(U)$, set $\tilde{\varphi} := \varphi \circ \Phi^{-1}$ and integrate by parts over $\Phi(U) \cap D$ via
\[
\partial_{\nu_{\bar{g}}} h = -\partial_{n_{\mathrm{in}}} h, \qquad
d\operatorname{vol}_{\bar{g}} = \sqrt{\det G}\,dy, \qquad
d\sigma_{\bar{g}} = b(z)\,dz.
\]
Pulling the resulting integrals back to $U \cap \{s > 0\}$ gives \eqref{eq:2.6}.
\end{proof}

\section{Proofs for Section~\ref{sec:3}: Growth and Uniform Constants}
\label{app:B}

\begin{proof}[Proof of Lemma~\ref{lem:3.1}]
By the classical unique continuation theorem \cite{Aro57}, a solution of \eqref{eq:3.1} that vanishes on a nonempty open subset of the connected set $\Omega$ vanishes on all of $\Omega$. This proves the first statement. It follows that $\|u\|_{L^2(D_s(x_Q))} > 0$, so $\|e^{-k b \cdot (x - x_Q)} u\|_{L^2(D_s(x_Q))} > 0$ as well. Since $D_{Rs}(x_Q) \Subset \Omega$ and $u \in C^\infty(\Omega)$, the outer norm $\|e^{-k b \cdot (x - x_Q)} u\|_{L^2(D_{Rs}(x_Q))}$ stays finite.

The nesting $D_s(x_Q) \subset D_{Rs}(x_Q)$ keeps the ratio in \eqref{eq:3.2} at least $1$, so $E(Q, b)$, $m(Q, b)$, and $N(Q)$ lie in $[0, \infty)$. On the two disks we have
\[
\begin{aligned}
e^{k b \cdot (x - x_Q)} &\le e^{K_Q R |b|} && \text{on } D_{Rs}(x_Q), \\
e^{k b \cdot (x - x_Q)} &\ge e^{-K_Q |b|} && \text{on } D_s(x_Q).
\end{aligned}
\]
When we plug these inequalities into \eqref{eq:3.2} we get $E(Q, 0) \le E(Q, b) + K_Q (R + 1)|b|$, and dividing by $K_Q$ yields \eqref{eq:3.3}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:3.2}]
We follow \cite[Sections~2--6]{Ope26} and track which quantities the constants depend on. Here $q$ may change sign and may vary along a sequence of squares, and neither the size of $Q_0$ nor $N(Q_0)$ enters.

For Item~1, let $\varepsilon_0 > 0$ be the universal constant in Roy-Fortin's planar nodal bound \cite[Theorem~2.1.1]{RF15a}. This estimate appears in \cite[Theorem~6.1]{Ope26}, and \cite[Theorem~3.1.1]{RF15b} proves an $L^q$ variant on radii $11/4$ and $1/4$. It applies to any smooth $q_{\mathrm{res}} \in C^\infty(D_3)$ with $\|q_{\mathrm{res}}\|_{L^\infty(D_3)} < \varepsilon_0$ and no sign condition. We pick $\varepsilon \in (0, 1]$ with
\[
(60\varepsilon)^2 \Lambda_0 < \varepsilon_0.
\]
Take an admissible square $I$ of side $s$ with $ks \le \varepsilon$. Since $R = 1000$, we have $D_{180s}(x_I) \subset D_{Rs}(x_I) \subset \Omega$, and we rescale by setting
\[
\begin{aligned}
F(z) &:= u(x_I + 60sz), \\
q_{\mathrm{res}}(z) &:= (60ks)^2 q(x_I + 60sz).
\end{aligned}
\]
On $D_3$ we have $\Delta F + q_{\mathrm{res}} F = 0$ and $\|q_{\mathrm{res}}\|_{L^\infty(D_3)} \le (60\varepsilon)^2 \Lambda_0 < \varepsilon_0$. By Lemma~\ref{lem:3.1}, $\|u\|_{L^2(D_{15s}(x_I))} > 0$. The interior $H^2$-to-$L^\infty$ bound and $L^2$ nesting of \cite[Lemma 6.2]{Ope26} use only this strict positivity and $\|q_{\mathrm{res}}\|_{L^\infty(D_3)} < \varepsilon_0$, so \eqref{eq:3.4} follows with a universal constant $C_{\mathrm{RF}} > 0$.

For Item~2, the subharmonicity theorem \cite[Theorem~2.2]{Ope26} and its Carleman commutator \cite[Lemma~2.3, eq.~(2.4)]{Ope26} contain no condition on the sign. They hold for every sequence of smooth real potentials $p_j$ on a planar disk with
\[
\sup_j \|p_j\|_\infty < \infty,
\qquad
\frac{K_j}{D_j} \to 0,
\qquad
\frac{K_j^2 \|\nabla p_j\|_\infty}{S_j D_j} \to 0.
\]
In \cite[Proposition~3.4]{Ope26}, the parameters $A > 10 R$ and $C_1$ come only from the potential-theoretic bounds \cite[Lemmas~3.2 and~3.3]{Ope26}.

Suppose a failure sequence $(Q_j, k_j, q_j, u_j, b_j, S_j)$ exists at $C_0 = j$. Rescale by $U_j(X) := u_j(x_{Q_j} + s_j X)$ and $p_j(X) := q_j(x_{Q_j} + s_j X)$ to obtain
\[
\begin{aligned}
\|p_j\|_{L^\infty(D_R)} &\le \Lambda_0, \\
\|\nabla p_j\|_{L^\infty(D_R)}
&= s_j \|\nabla q_j\|_{L^\infty(D_{Rs_j}(x_{Q_j}))}
\le \Lambda_1 s_j.
\end{aligned}
\]
Write $B_j := K_j b_j$ and $D_j := S_j + |B_j|$. The hypotheses \eqref{eq:3.5} at $C_0 = j$ force
\[
S_j \to \infty,
\qquad
\frac{K_j}{D_j} \to 0,
\qquad
\frac{K_j^2 \|\nabla p_j\|_\infty}{S_j D_j}
\le \frac{\Lambda_1 K_j^2 s_j}{S_j D_j} \to 0.
\]
Applying \cite[Lemma~2.1, Theorem~2.2, Lemma~3.2, and Lemma~3.3]{Ope26}, we reach a contradiction and prove \eqref{eq:3.6} with $A, C_0, C_1$ depending only on $\Lambda_0, \Lambda_1$, and $R$.

For Item~3, we keep $a_0 := \varepsilon / A > 0$ fixed and set $L := 2 C_0(R + 1)$ and $f_Q := C_0 / K_Q + s(Q)$. As in \cite[Lemma~4.1]{Ope26}, every square $Q$ with $N(Q) > L$ or $|b| > L$ then meets \eqref{eq:3.5} for $S = E(Q, b) + C_0 + K_Q s(Q)$. Along any descending path from $I$ (with $s(I) \le 1$ and $K_{Q_d} \ge a_0$), the geometric sum satisfies $\sum_{i=0}^d f_{Q_i} \le \frac{A}{A-1}(C_0 / a_0 + 1)$, independent of $s(I)$ and $d$. From the optional-stopping calculation of \cite[Lemma~4.2]{Ope26} we then get \eqref{eq:3.7}, with $C_{\mathrm{st}}$ depending only on $A, C_0, C_1$, and $a_0$.

We also need \cite[Proposition~4.4]{Ope26}, which states that there are constants $P_* \ge 1$ and $\kappa_* > 0$ with the following property: if $|b_I| \ge P_*$ and $m(I, b_I) \le \kappa_* |b_I|$, then on at least half of the paths from $I$ to the terminal level every square $Q$ satisfies $N(Q) > L$. Its proof combines \cite[Lemma~4.3]{Ope26} with \eqref{eq:3.7} and Markov's inequality. In the contradiction proof of \cite[Lemma~4.3]{Ope26} we rescale $q_j \in \mathcal{P}(\Omega_j; \Lambda_0, \Lambda_1)$ as above using only $s(Q_j) \le 1$, $K_{Q_j} \ge a_0$, $\|p_j\|_\infty \le \Lambda_0$, and $\|\nabla p_j\|_\infty \le \Lambda_1 s_j$, so $P_*$ and $\kappa_*$ depend only on $\Lambda_0, \Lambda_1, R$, and $a_0$.

Now consider any family $\mathcal{F} \subset \mathcal{T}_d(Q_0) \setminus \{Q_0\}$ satisfying properties (a) and (b). For each $Q \in \mathcal{F}$, property (a) says $N(Q^p) \le H < N(Q)$. We apply Item~2 at $Q^p$ with $b = 0$ and $S = H K_{Q^p} + C_0$, as in \cite[Lemma~5.2]{Ope26}, to prove \eqref{eq:3.8} for all sufficiently large $H$ using only $s(Q^p) \le 1$ and $K_{Q^p} \ge a_0$. To prove \eqref{eq:3.9}, we follow the contradiction proof of \cite[Proposition~5.3]{Ope26}: if no uniform triple $(H, \delta, J)$ works over all $(\Omega, q, k, u, Q_0, \mathcal{T}_d(Q_0), \mathcal{F})$, we take $H_j \to \infty$, $\delta_j = 1/H_j$, $J_j = \lceil H_j \rceil$, and failing squares $Q_j \in \mathcal{F}_j$. There must be more than $J_j$ tree levels strictly below $Q_j$, since otherwise $Y_{Q_j} = Q_j$ satisfies \eqref{eq:3.9}.

Rescaling about the center $x_j$ of the parent $Q_j^p$ by $s_j = s(Q_j^p) \le s(Q_0) \le 1$ defines $p_j(\xi) = q_j(x_j + s_j \xi)$ with $\|p_j\|_\infty \le \Lambda_0$ and $\|\nabla p_j\|_\infty \le \Lambda_1 s_j \le \Lambda_1$. With $S_j = H_j K_j$, we have $S_j \ge H_j a_0 \to \infty$, $K_j / S_j = 1/H_j \to 0$, and $K_j^2 \|\nabla p_j\|_\infty / S_j^2 \le \Lambda_1 s_j / H_j^2 \to 0$. Thus \cite[Lemma~2.1 and Theorem~2.2]{Ope26} produce a subharmonic profile $V \le 0$ on $D_R$ with $\sup_{\overline{D_1}} V \ge -1$. Passing to a further subsequence, the rescaled center of the child $Q_j$ inside $Q_j^p$ is a fixed point $y_e$.

The entry bound $N(Q_j) > H_j$ gives $E(Q_j, 0)/S_j > 1/A$. Combine the compact upper bound on $\overline{D_{R/A}(y_e)}$ and the open lower bound on $D_{1/A}(y_e)$ from \cite[Lemma~2.1]{Ope26} to get
\[
\sup_{\overline{D_{R/A}(y_e)}} V - \sup_{D_{1/A}(y_e)} V
\ge \frac{1}{A} > 0.
\]
So $V$ is nonconstant on $D_2$. We pick a Lebesgue point $z \in D_2$ of $\nabla V$ with $c := \nabla V(z) \neq 0$, and we get a fixed integer $m \ge 2$ satisfying $R A^{-m} \le 1/4$ and an extended-grid square $I_j \subset 20 A Q_j$ of side $A^{-m} s_j$ that meets the hypotheses of \cite[Proposition~4.4]{Ope26} with tilt $b_{I_j} = H_j c$. Since $Q_j^p \subset Q_0$ and $D_{2R s(Q_0)}(x_{Q_0}) \subset \Omega_j$, every disk needed for the subtree of $I_j$ down to the terminal level stays inside
\[
D_{5 s_j}(x_j) \subset D_{6 s(Q_0)}(x_{Q_0})
\subset D_{2R s(Q_0)}(x_{Q_0}) \subset \Omega_j.
\]
Apply \cite[Proposition~4.4]{Ope26} to obtain a measurable subset $Y_{Q_j} \subset I_j \subset D_* Q_j$ with area
\[
|Y_{Q_j}| \ge \frac{1}{2} |I_j| = \frac{1}{2} A^{2 - 2m} |Q_j|,
\]
such that whenever $y \in Y_{Q_j} \cap Q_0$, every grid square in $\mathcal{T}_d(Q_0)$ containing $y$ at or below the level of $I_j$ satisfies $N > L$.

By property (b) of $\mathcal{F}_j$, any two nested elements of $\mathcal{F}_j$ along a descending path are separated by an intermediate square with $N \le L$. At most one square of $\mathcal{F}_j$ containing $y$ can sit at or below the level of $I_j$, and at most $m$ tree levels lie strictly between $Q_j$ and the level of $I_j$. We conclude that
\[
\#\{F \in \mathcal{F}_j : s(F) < s(Q_j),\; y \in F\} \le m + 1
\]
for almost every $y \in Y_{Q_j}$. This bound also holds for $y \notin Q_0$, where the count vanishes. For large $j$, the set $Y_{Q_j}$ satisfies \eqref{eq:3.9} with $\delta_j = 1/H_j$ and $J_j = \lceil H_j \rceil$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:1.2}(b)]
Take a smooth connected Riemannian surface $(M, g)$ and nested subsets $K \Subset U \Subset M^\circ$, where $K$ is nonempty and compact and $U$ is connected and relatively compact in $M^\circ$. Let $u \in C^\infty(U; \mathbb{R})$ be a nonzero solution of $-\Delta_g u + V u = \lambda u$ in $U$ with $\lambda \in \mathbb{R}$ and $V \in C^\infty(U; \mathbb{R})$ satisfying $\|V\|_{W^{1,\infty}_g(U)} < \infty$. Local smooth isothermal coordinates~\cite[Section~1]{DK81} exist around every point of $K$, so that $g$ takes the form $p_\alpha(x)(dx_1^2 + dx_2^2)$ with smooth $p_\alpha > 0$.

Since $K$ is compact, we can cover it by finitely many such charts $\psi_\alpha : W_\alpha \to \Omega_\alpha \subset \mathbb{R}^2$ ($1 \le \alpha \le N$) with $W_\alpha \Subset U$ on which
\[
0 < p_- \le p_\alpha(x) \le p_+, \qquad \|\nabla p_\alpha\|_{L^\infty(\Omega_\alpha)} \le \Lambda_p \quad (\Lambda_p > 0),
\]
and so that $\psi_\alpha$ and $\psi_\alpha^{-1}$ are globally bi-Lipschitz with a common constant $\Lambda \ge 1$ between $(W_\alpha, d_g)$ and $(\Omega_\alpha, |\cdot|)$. Inside each chart $\Omega_\alpha$, the pushforward $u_\alpha := u \circ \psi_\alpha^{-1}$ solves $\Delta u_\alpha + p_\alpha(x)(\lambda - V_\alpha(x)) u_\alpha = 0$ with $V_\alpha := V \circ \psi_\alpha^{-1}$, and satisfies $\|V_\alpha\|_{W^{1,\infty}(\Omega_\alpha)} \le \Lambda \|V\|_{W^{1,\infty}_g(U)}$.

By compactness of $K$ in $U$, there is $\ell_* = \ell_*(K, U, g) \in (0, 1]$ such that for every $\ell_0 \in (0, \ell_*]$ and every $x \in K$ we have $B_g(x, \Lambda R \ell_0) \Subset U$, and $x$ lies in a chart $W_\alpha$ with $D_{2R\ell_0}(\psi_\alpha(x)) \subset \Omega_\alpha$. Fix such an $\ell_0$. Choose finitely many closed coordinate squares $Q_1, \dots, Q_M$ of side $\ell_0$ whose preimages cover $K$. Each square $Q_i \subset \Omega_{\alpha(i)}$ is centered at $x_{Q_i} = \psi_{\alpha(i)}(p_i)$ for some $p_i \in K$ and satisfies $D_{2R \ell_0}(x_{Q_i}) \subset \Omega_{\alpha(i)}$.

By the remark after Lemma~\ref{lem:3.1}, $u$ is nontrivial on every coordinate disk. We apply Corollary~\ref{cor:3.4} to each square $Q_i$ and obtain
\[
\mathcal{H}^1(Q_i \cap Z_{u_{\alpha(i)}})
\le C \ell_0^2 k_{\lambda, V} + C \ell_0\bigl(1 + E(Q_i, 0)\bigr).
\]
Set $k_{\lambda, V, U} := \sqrt{|\lambda| + 1 + \|V\|_{W^{1,\infty}_g(U)}}$. The chart frequency satisfies
\[
k_{\lambda, V}
\le \sqrt{|\lambda| + 1 + \Lambda \|V\|_{W^{1,\infty}_g(U)}}
\le \sqrt{\Lambda}\, k_{\lambda, V, U}.
\]
On each convex square $Q_i$, the inverse map $\psi_{\alpha(i)}^{-1}$ is $\sqrt{p_+}$-Lipschitz into $(M, d_g)$, so
\[
\mathcal{H}_g^1\bigl(\psi_{\alpha(i)}^{-1}(Q_i) \cap Z_u\bigr)
\le \sqrt{p_+}\,\mathcal{H}^1(Q_i \cap Z_{u_{\alpha(i)}}).
\]
Summing over $i = 1, \dots, M$ bounds $\mathcal{H}_g^1(K \cap Z_u)$ by $k_{\lambda, V, U}$ and the numbers $E(Q_i, 0)$.

To express the right-hand side intrinsically via Riemannian ball doubling on $K$, recall that $r_0 = \ell_0 / \Lambda$ and $r_1 = \Lambda R \ell_0$. By bi-Lipschitz equivalence of $\psi_{\alpha(i)}$ and our choice of $\ell_0$, every center $p_i \in K$ satisfies
\[
B_g(p_i, r_0) \subset \psi_{\alpha(i)}^{-1}\bigl(D_{\ell_0}(x_{Q_i})\bigr) \subset \psi_{\alpha(i)}^{-1}\bigl(D_{R\ell_0}(x_{Q_i})\bigr) \subset B_g(p_i, r_1) \Subset U.
\]
Since $p_- \,dx \le d\mathrm{vol}_g = p_{\alpha(i)}(x)\,dx \le p_+ \,dx$ on each chart, we have for every $i = 1, \dots, M$
\[
E(Q_i, 0) = \log \frac{\|u_{\alpha(i)}\|_{L^2(D_{R\ell_0}(x_{Q_i}))}}{\|u_{\alpha(i)}\|_{L^2(D_{\ell_0}(x_{Q_i}))}} \le \frac{1}{2}\log\frac{p_+}{p_-} + \log \frac{\|u\|_{L^2(B_g(p_i, r_1))}}{\|u\|_{L^2(B_g(p_i, r_0))}}.
\]

Because $B_g(x, r_1) \Subset U$ for every $x \in K$, the two-ball ratio stays finite on $K$. We sum over $i = 1, \dots, M$. Since $k_{\lambda, V, U} \ge 1$, the additive constants are absorbed, and \eqref{eq:1.7} follows.
\end{proof}

\section{Proofs for Sections~\ref{sec:4} and~\ref{sec:5}: Frequency and Boundary Cubes}
\label{app:C}

\subsection*{Coordinates centered at a point}
Consider a boundary collar chart $U$ from Lemma~\ref{lem:2.2} (with $\Pi_0 = \{s = 0\}$) or a smooth interior product chart $W_\beta \times \mathbb{R}$ from Lemma~\ref{lem:2.1} (with $\Pi_0 = \emptyset$ and $\tilde{b} \equiv 0$). For any center $p \in U$, write $\widetilde{A}_y$, $\mathcal{V}_y$, and $b_{*, y}$ for the coefficients in the $y$-coordinates. Following \cite[Section~2]{LTY26}, we choose an invertible $3 \times 3$ matrix $K$ such that
\begin{equation}\label{eq:4.1}
K K^T = \widetilde{A}_y(p), \qquad K^T e_3 = \kappa e_3, \qquad \kappa := |K^T e_3| > 0,
\end{equation}
and change variables via $y = p + K Y$. Write $\mathcal{E}_p(r) := p + K B_r$, where $B_r := \{Y \in \mathbb{R}^3 : |Y| < r\}$ is the Euclidean ball of radius $r$ and $S_r := \partial B_r$.

In the normalized $Y$-coordinates, the boundary hyperplane becomes $\Pi := \{Y_3 = a\}$ with $a := -p_3 / \kappa$, and the transformed coefficients
\begin{equation}\label{eq:4.2}
\begin{aligned}
A(Y) &:= K^{-1} \widetilde{A}_y(p + K Y) K^{-T}, \qquad \widehat{\mathcal{V}}(Y) := \mathcal{V}_y(p + K Y), \\
b(Y) &:= \kappa^{-1} b_{*, y}(p + K Y) \qquad (Y \in \Pi)
\end{aligned}
\end{equation}
satisfy $A(0) = I_3$, $|A(Y) - I_3| \le C|Y|$, uniform ellipticity and Lipschitz bounds independent of $p$, and $0 < c_b \le b \le C_b$ with $\|b\|_{C^{0,1}} \le C$. Because $\|K\| \le C$, we also have $\widehat{\mathcal{V}} \ge 0$, $\|\widehat{\mathcal{V}}\|_{L^\infty} \le q_{\max}$, and $|\nabla \widehat{\mathcal{V}}| \le C \Lambda_{\mathcal{V}} \widehat{\mathcal{V}}$ almost everywhere.

\begin{proof}[Proof of Proposition~\ref{prop:4.1}]
We adapt the argument of \cite[Proposition~2.1]{LTY26} to the curved-collar coefficients \eqref{eq:4.2} and absorb the nonnegative potential $\widehat{\mathcal{V}}$ into a modified Rellich vector field.

\emph{Step 1 (Energy--flux identity and height derivative).} Testing \eqref{eq:4.3} with $\psi = v \eta_\varepsilon$ for smooth radial cutoffs $\eta_\varepsilon \to \mathbf{1}_{B_r}$ gives, without dividing by $H_p(r)$,
\begin{equation}\label{eq:4.6}
E_p(r) = \int_{S_r} v q_{\mathrm{con}} \qquad \text{for a.e. } r \in (0, R).
\end{equation}
Decomposing $q_{\mathrm{con}} = \gamma v_r + \tau \cdot \nabla_{S_r} v$ with $\tau := A \theta - \gamma \theta$ (so $|\tau| \le C r$ and $|\operatorname{div}_{S_r} \tau| \le C$) and differentiating $H_p(r)$ gives, as in \cite[eqs.~(2.9)--(2.10)]{LTY26},
\begin{equation}\label{eq:4.7}
H_p'(r) = \frac{d - 1}{r} H_p(r) + 2 E_p(r) + R_H(r), \qquad |R_H(r)| \le C H_p(r).
\end{equation}

\emph{Step 2 (Modified Rellich identity with nonnegative potential).} Define $X := A Y / \gamma$ (with $X(0) = 0$), $P := A \nabla v$, and the modified Rellich vector field
\begin{equation}\label{eq:4.8}
\widetilde{\Xi} := X\bigl(e + \widehat{\mathcal{V}} v^2\bigr) - 2(X \cdot \nabla v) P.
\end{equation}
On each side of $\Pi$, the PDE \eqref{eq:4.3} states $\operatorname{div} P = \widehat{\mathcal{V}} v$. Applying the Rellich divergence identity of \cite[Proposition~2.1, Step~2]{LTY26} to $\Xi := X e - 2(X \cdot \nabla v) P$ gives
\[
\operatorname{div} \Xi = (\operatorname{div} X) e + X_k (\partial_k A_{ij}) v_i v_j - 2 P_i (\partial_i X_j) v_j - 2(X \cdot \nabla v)\widehat{\mathcal{V}} v.
\]

Because $-2(X \cdot \nabla v)\widehat{\mathcal{V}} v = -\widehat{\mathcal{V}} X \cdot \nabla(v^2) = -\operatorname{div}(\widehat{\mathcal{V}} v^2 X) + \operatorname{div}(\widehat{\mathcal{V}} X) v^2$, moving the divergence term to the left side gives
\begin{equation}\label{eq:4.9}
\operatorname{div} \widetilde{\Xi} = (\operatorname{div} X) e + X_k (\partial_k A_{ij}) v_i v_j - 2 P_i (\partial_i X_j) v_j + \operatorname{div}(\widehat{\mathcal{V}} X) v^2.
\end{equation}
Since $DX = I_d + O(|Y|)$ and $X = Y + O(|Y|^2)$, the first three terms on the right of \eqref{eq:4.9} equal $(d - 2) e + R_1$ with $|R_1(Y)| \le C |Y| e(Y)$. Expanding the potential divergence produces
\begin{equation}\label{eq:4.10}
\operatorname{div}(\widehat{\mathcal{V}} X) = \widehat{\mathcal{V}} \operatorname{div} X + X \cdot \nabla \widehat{\mathcal{V}} = (d - 2)\widehat{\mathcal{V}} + 2\widehat{\mathcal{V}} + O(|Y|)\widehat{\mathcal{V}} + X \cdot \nabla \widehat{\mathcal{V}}.
\end{equation}

By the relative Lipschitz bound \eqref{eq:4.0}, we have $|\nabla \widehat{\mathcal{V}}| \le C \Lambda_{\mathcal{V}} \widehat{\mathcal{V}}$ almost everywhere, so $|X \cdot \nabla \widehat{\mathcal{V}}| \le C' |Y| \widehat{\mathcal{V}}$ almost everywhere. Dropping the nonnegative term $2\widehat{\mathcal{V}} v^2 \ge 0$ then gives
\begin{equation}\label{eq:4.11}
\operatorname{div} \widetilde{\Xi} \ge (d - 2)\bigl(e + \widehat{\mathcal{V}} v^2\bigr) - C |Y|\bigl(e + \widehat{\mathcal{V}} v^2\bigr) \qquad \text{on } B_r \setminus \Pi.
\end{equation}
Here $C$ depends only on the uniform ellipticity, Lipschitz, and relative potential bounds, with no lower bound on $\widehat{\mathcal{V}}$ required. On the outer sphere $S_r$, using $X \cdot \theta = r$ and $X \cdot \nabla v = r q_{\mathrm{con}} / \gamma$ gives
\begin{equation}\label{eq:4.12}
\widetilde{\Xi} \cdot \theta = r\!\left(e + \widehat{\mathcal{V}} v^2 - \frac{2 q_{\mathrm{con}}^2}{\gamma}\right).
\end{equation}

\emph{Step 3 (Interface jump and sign of the edge term).} Across $\Pi$, the potential $\widehat{\mathcal{V}}$ is continuous (so its two one-sided traces match), $v^2$ is continuous under both even and odd reflections, and $X_3$ is continuous by continuity of $A$. The potential term $\widehat{\mathcal{V}} v^2 X_3$ therefore has zero jump across $\Pi$:
\[
\widetilde{\Xi}_3^- - \widetilde{\Xi}_3^+ = \Xi_3^- - \Xi_3^+.
\]
In the interface-free case (covering odd-reflected Dirichlet solutions, interior charts, and auxiliary solutions $g$ of $-\operatorname{div}(\widetilde{A}\nabla g) + \mathcal{V} g = 0$), the hyperplane $\Pi$ is omitted altogether. In that setting $v \in H^2_{\mathrm{loc}}(B_R)$ solves $\operatorname{div} P = \widehat{\mathcal{V}} v$ across the whole ball $B_R$, so the divergence theorem applies directly on $B_R$ and gives \eqref{eq:4.14} immediately.

When the interface term is present ($\alpha \in [0, \infty)$ with $P_3^\pm = \pm \alpha b v$ on $\Pi$), we decompose $A = \bigl(\begin{smallmatrix} A' & c \\ c^T & \beta \end{smallmatrix}\bigr)$ and set $T := X' - (X_3 / \beta) c$ on $\Pi$, as in \cite[Proposition~2.1, Step~3]{LTY26}. Since $(P_3^+)^2 = (P_3^-)^2 = (\alpha b v)^2$, we get $e^+ = e^-$ on $\Pi$ and $\Xi_3^- - \Xi_3^+ = 2\alpha b\, T \cdot \nabla'(v^2)$. By the divergence theorem on $B_r \setminus \Pi$ and tangential integration by parts on $\Sigma_r$ (for a.e. $r > |a|$),
\begin{equation}\label{eq:4.13}
\begin{aligned}
r \int_{S_r}\!\left(e + \widehat{\mathcal{V}} v^2 - \frac{2 q_{\mathrm{con}}^2}{\gamma}\right)
&\ge (d - 2)\int_{B_r}\bigl(e + \widehat{\mathcal{V}} v^2\bigr) + 2\alpha \int_{\Sigma_r} \operatorname{div}'(b T) v^2 \\
&\quad - \frac{2\alpha}{\rho} \int_{L_r} b v^2 (T \cdot Y') - C r \int_{B_r}\bigl(e + \widehat{\mathcal{V}} v^2\bigr).
\end{aligned}
\end{equation}

Differentiating $E_p(r)$ gives $E_p'(r) = \int_{S_r}(e + \widehat{\mathcal{V}} v^2) + \frac{2\alpha r}{\rho}\int_{L_r} b v^2$ for a.e. $r > |a|$. We combine this formula with \eqref{eq:4.13} and the nonnegative algebraic identity $r^2 - T \cdot Y' = ((A Y)_3)^2 / (\gamma \beta) \ge 0$ on $L_r$ from \cite[eq.~(2.12)]{LTY26}. Using $|\operatorname{div}'(b T) - (d - 1)b| \le C r b$ and $2\alpha \int_{\Sigma_r} b v^2 \ge 0$, we obtain
\begin{equation}\label{eq:4.14}
E_p'(r) \ge \left(\frac{d - 2}{r} - C\right) E_p(r) + 2 \int_{S_r} \frac{q_{\mathrm{con}}^2}{\gamma} \qquad \text{for a.e. } r \in (0, R).
\end{equation}
The same bound holds without interface terms for $0 < r < |a|$ and in the Dirichlet case.

\emph{Step 4 (Regularity, height positivity, and frequency monotonicity).} Testing \eqref{eq:4.3} with tangential difference quotients $-\delta_{-h}(\zeta^2 \delta_h v)$ as in \cite[Proposition~2.1, Step~5]{LTY26} shows that $v^\pm \in H^2_{\mathrm{loc}}$ up to $\Pi$. Here $\|b\|_{C^{0,1}} \le C$ and $b \ge c_b > 0$ control the interface quotient $\delta_h(b v) = b_h \delta_h v + (\delta_h b) v$, while $\|\widehat{\mathcal{V}}\|_{C^{0,1}}$ bounds the extra potential quotient $\delta_h(\widehat{\mathcal{V}} v) = \widehat{\mathcal{V}}_h \delta_h v + (\delta_h \widehat{\mathcal{V}}) v$ directly in $L^2$. In the interface-free case, standard elliptic regularity for Lipschitz divergence-form operators gives $v \in H^2_{\mathrm{loc}}(B_R)$ directly. Hence $\widetilde{\Xi}^\pm \in W^{1,1}_{\mathrm{loc}}$, and both $H_p$ and $\int_{B_r}(e + \widehat{\mathcal{V}} v^2)$ belong to $AC_{\mathrm{loc}}((0, R))$.

Across first contact $r = |a|$, substituting $\xi = \sqrt{t^2 - a^2}$ in $\int_{\Sigma_r} b v^2 = \int_{|a|}^r t(t^2 - a^2)^{-1/2} \bigl(\int_{L_t} b v^2\bigr)\,dt$ (vanishing for $r < |a|$) shows that $E_p \in AC_{\mathrm{loc}}((0, R))$ as well. Identities \eqref{eq:4.6}, \eqref{eq:4.7}, and \eqref{eq:4.14} thus hold for a.e. $r \in (0, R)$. On any open subinterval $I \subset (0, R)$ where $H_p > 0$, the frequency $N_p$ lies in $AC_{\mathrm{loc}}(I)$, and substituting \eqref{eq:4.6}, \eqref{eq:4.7}, and \eqref{eq:4.14} into $N_p'(r)$ gives, by Cauchy--Schwarz,
\[
\begin{aligned}
N_p'(r) &= \frac{E_p(r) + r E_p'(r)}{H_p(r)} - \frac{r E_p(r) H_p'(r)}{H_p(r)^2} \\
&\ge -C N_p(r) + \frac{2r}{H_p(r)} \int_{S_r} \frac{1}{\gamma}\!\left(q_{\mathrm{con}} - \frac{E_p(r)}{H_p(r)} \gamma v\right)^2
\ge -C N_p(r)
\end{aligned}
\]
for a.e. $r \in I$, so $r \mapsto e^{Cr} N_p(r)$ is nondecreasing on $I$.

Next we show that $H_p(r) > 0$ for every $r \in (0, R)$. Suppose instead that $H_p(r) = 0$ for some $r \in (0, R)$. Then $v|_{S_r} = 0$, and extending $v|_{B_r}$ by zero gives an admissible test function in \eqref{eq:4.3}. That forces $E_p(r) = 0$, so $v \equiv 0$ on $B_r$. Set
\[
r_* := \sup\{r \in (0, R) : v \equiv 0 \text{ on } B_r\}.
\]
Because $v \not\equiv 0$ on $B_R$, we have $0 < r_* < R$ and $H_p(r_*) = 0$ by continuity of $H_p$. Also $H_p(s) > 0$ for every $s \in (r_*, R)$; if $H_p(s) = 0$ for some $s > r_*$, the same zero-trace test would force $v \equiv 0$ on $B_s$ against the definition of $r_*$.

Fix any $t \in (r_*, R)$. Monotonicity on $(r_*, R)$ gives
\[
0 \le N_p(s) \le e^{C(t - s)} N_p(t) \le e^{Ct} N_p(t)
\qquad \text{for all } s \in (r_*, t].
\]
By \eqref{eq:4.7}, the logarithmic derivative
\[
\frac{d}{ds} \log H_p(s) = \frac{d - 1 + 2 N_p(s)}{s} + O(1)
\]
remains uniformly bounded above on $(r_*, t]$, which contradicts $\lim_{s \downarrow r_*} H_p(s) = 0$. We conclude that $H_p(r) > 0$ on $(0, R)$ and that $r \mapsto e^{Cr} N_p(r)$ is nondecreasing on $(0, R)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:4.2}]
For any $q \ge 2$, test \eqref{eq:4.3} against a truncated version of $\psi = \eta^2 |v|^{q-2} v$. Both the potential and Robin terms have favorable sign:
\[
\int \widehat{\mathcal{V}} \eta^2 |v|^q \ge 0,
\qquad
2\alpha \int_{\Pi} b \eta^2 |v|^q \ge 0.
\]
We drop both terms from the left side, and standard Moser iteration gives \eqref{eq:4.16} uniformly in $\alpha \in [0, \infty]$ and $\mathcal{V} \ge 0$. From \eqref{eq:4.7} we read off
\[
\frac{d}{dr}\log S_p(r) = \frac{N_p(r)}{r} + O(1).
\]
Integrating this relation with $N_p(r) \ge 0$ and Proposition~\ref{prop:4.1}, as in \cite[Lemma~2.2]{LTY26}, proves \eqref{eq:4.17}--\eqref{eq:4.19}.

Now let $g$ be an interface-free weak solution of
\[
-\operatorname{div}(\widetilde{A}\nabla g) + \mathcal{V} g = 0.
\]
When $g \equiv 0$ on $\mathcal{E}_p(8r)$, the bound \eqref{eq:4.19} is trivial. If $g$ is not identically zero on $\mathcal{E}_p(8r)$, apply Proposition~\ref{prop:4.1} with $\alpha = 0$, $b \equiv 0$, and $R = 8r$ to get $H_p(s) > 0$ on $(0, 8r)$ and almost-monotonicity of $N_p$; integrating as above gives \eqref{eq:4.19} for $g$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:4.3}]
Let $\mathcal{D}$ be the double obtained by gluing two copies $\overline{D}^+$ and $\overline{D}^-$ of $\overline{D} = \overline{M} \times \mathbb{R}$ along $\partial D = \partial M \times \mathbb{R}$. Equip $\mathcal{D}$ with the path metric $d_*$ induced by $\bar{g} = g \oplus dt^2$ on each sheet. On $\mathcal{D}$ we consider the continuous nonnegative function
\[
F(x^\pm, t) := e^{k t} |w(x)|.
\]
Each boundary collar neighborhood $U_\gamma$ from Section~\ref{sec:2.3} meets a single component $\Gamma_j \times \mathbb{R}$.

On the matching open patch of $\mathcal{D}$, define the reflected chart map
\[
\widetilde{\Phi}_\gamma(x_1, t, s)
:= \bigl(\Phi_{M, \gamma}(x_1, |s|)^{\operatorname{sgn}(s)}, t\bigr).
\]
Here $\Phi_{M, \gamma}(x_1, |s|)$ lands in $\overline{D}^+$ for $s \ge 0$ and in $\overline{D}^-$ for $s \le 0$. For $v$ we take the even solution of \eqref{eq:2.10} when $\alpha_j < \infty$, and the odd solution of \eqref{eq:2.11} when $\alpha_j = \infty$. On every boundary or interior chart of $\mathcal{D}$, we have $|v| = F \circ \widetilde{\Phi}_\gamma$, so
\[
M_p(r)
= \operatorname*{ess\,sup}_{\mathcal{E}_p(r)} |v|
= \operatorname*{ess\,sup}_{\widetilde{\Phi}_\gamma(\mathcal{E}_p(r))} F
\]
depends only on $F$. Since $w = e^\phi u$ and $u \not\equiv 0$ on $M^\circ$, the remark after Lemma~\ref{lem:3.1} implies that $F$ cannot vanish on any nonempty open subset of $\mathcal{D}$. The function $v$ is therefore nontrivial on every ball in its chart.

Since $M_p$ and $D_p$ depend only on $F$, we transfer the propagation argument of \cite[Proposition~2.3]{LTY26} to the compact connected doubled slab
\[
\mathcal{K} := \{|t| \le 2\} \subset \mathcal{D}.
\]
By \eqref{eq:4.16} and compactness of $\overline{M}$, we normalize $\|w\|_{L^\infty(M)} = 1$. On $|t| < 4$ across both sheets, we obtain $F \le L := e^{4k}$. Once we fix a point $x_* \in M^\circ$ with $|w(x_*)| \ge 1/2$ and put $p_* := (x_*^+, 0)$, we have $M_{p_*}(r) \ge 1/2$ for every admissible $r$.

Choose $R_0 \in (0, r_0)$ small enough that every $p \in \mathcal{K}$ lies in a chart of the finite atlas where $\mathcal{E}_p(R_0)$ stays inside both the chart and $\{|t| < 4\}$. Whenever two charts contain $p$, the ellipsoids of one sit inside those of the other after multiplying the radius by a fixed factor, so a fixed number of steps of \eqref{eq:4.19} brings us back to the smaller radius; we then fix a small step $\delta > 0$ depending only on $R_0$ and the atlas.

Any $p \in \mathcal{K}$ can be joined to $p_*$ by a chain of at most $n_0$ steps of $d_*$-length at most $\delta$ inside the finite atlas covering $\mathcal{K}$. At each step we apply \eqref{eq:4.19} to the local signed solution $v$; this inequality involves only suprema of $F$. Since $F \le L$ on the largest ellipsoid at every step, iterating along the chain yields $M_p(R_0/8) \ge e^{-C(1 + k)}$ and hence
\[
\log\frac{M_p(R_0)}{M_p(R_0/8)} \le C(1 + k).
\]
Plugging the radii $R_0$ and $s = R_0/8$ into \eqref{eq:4.18}, we obtain \eqref{eq:4.20} on the smaller charts covering $|t| \le 3/2$ with radius $r_{\mathrm{glob}} := \min\{R_0/32, 1\}$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:4.4}]
Change variables via $y = c_Q + \ell x$ with $\ell = \ell(Q) < 1$ so that $Q$ maps onto $[-1/2, 1/2]^3$. Then $\tilde{v}(x) := v(c_Q + \ell x)$ solves the corresponding weak problem \eqref{eq:2.10}--\eqref{eq:2.11} with Robin parameter $m = \alpha \ell \in [0, \infty]$ and doubling index $\widetilde{D}_x(r) := D_{c_Q + \ell x}(\ell r)$. Normalizing at any center $x_0$ brings it into the form \eqref{eq:4.3} with coefficients
\[
\tilde{A}(x) = \widetilde{A}(c_Q + \ell x), \qquad
\tilde{b}(x) = b_*(c_Q + \ell x), \qquad
\tilde{\mathcal{V}}(x) := \ell^2 \mathcal{V}(c_Q + \ell x).
\]
Since $\ell \in (0, 1]$, we have $\|\tilde{\mathcal{V}}\|_{L^\infty} \le \ell^2 q_{\max} \le q_{\max}$, $\|\nabla_x \tilde{\mathcal{V}}\|_{L^\infty} \le \ell^3 L_{\mathcal{V}}$, and almost everywhere
\[
|\nabla_x \tilde{\mathcal{V}}(x)|
= \ell^3 |(\nabla \mathcal{V})(c_Q + \ell x)|
\le (\ell \Lambda_{\mathcal{V}})\,\tilde{\mathcal{V}}(x)
\le \Lambda_{\mathcal{V}}\,\tilde{\mathcal{V}}(x).
\]
Condition \eqref{eq:4.0} is preserved uniformly across $\ell \in (0, 1]$.

Set $\mathcal{N} := \mathcal{N}(Q)$ and $M_* := \operatorname*{ess\,sup}_{B_{1/4}(0)} |\tilde{v}| > 0$. Suppose for contradiction that each $q_i \in \mathcal{B}_J(Q)$ contains a point $p_i$ with $D_{p_i}(r_i) > \mathcal{N}/2$ for some $0 < r_i < K_0 / J$. Just as in \cite[eq.~(3.2)]{LTY26}, the bound \eqref{eq:4.18} implies
\[
\operatorname*{ess\,sup}_{B_{2\eta} \cap \{|s| \le 6/J\}} |\tilde{v}|
\le \varepsilon M_*,
\qquad
\varepsilon := C J^{C - c\mathcal{N}}.
\]
Let $\chi(s)$ be a smooth cutoff with $\chi = 0$ for $s \le J^{-1}$, $\chi = 1$ for $s \ge 2 J^{-1}$, and $|\chi'| \le C J$. Define $\mathcal{L} w := \operatorname{div}(\tilde{A} \nabla w) - \tilde{\mathcal{V}} w$ on $B_\eta$. Drop the nonnegative potential and Robin terms in Caccioppoli's inequality on $B_{2\eta} \cap \{|s| < 6/J\}$. We obtain
\[
\|\nabla \tilde{v}\|_{L^2(B_\eta \cap \{1/J < s < 2/J\})}
\le C J \varepsilon M_*.
\]
Put
\[
f := \mathcal{L}(\chi \tilde{v})
= \operatorname{div}(\tilde{v}\tilde{A}\nabla \chi)
+ \tilde{A}\nabla \tilde{v} \cdot \nabla \chi,
\]
so that $\|f\|_{H^{-1}(B_\eta)} \le C J^2 \varepsilon M_*$. Because $\tilde{\mathcal{V}} \ge 0$, the operator $-\mathcal{L}$ is coercive on $H_0^1(B_\eta)$, and the Lax--Milgram theorem gives a unique $w \in H_0^1(B_\eta)$ solving $\mathcal{L} w = f$ with $\|w\|_{H^1(B_\eta)} \le C J^2 \varepsilon M_*$. Set $g := \chi \tilde{v} - w$. Then $\mathcal{L} g = 0$ on $B_\eta$, and on a fixed ball $B_- \Subset B_{3\eta/4} \cap \{s < 0\}$ we have
\[
\|g\|_{L^2(B_\eta)} \le C M_*, \qquad
\|g\|_{L^2(B_-)} \le C J^2 \varepsilon M_*.
\]
Since $\tilde{\mathcal{V}}$ obeys \eqref{eq:4.0} with uniform constants $(q_{\max}, \Lambda_{\mathcal{V}})$ independent of $\ell$, the three-ball inequality \eqref{eq:4.19} for $\mathcal{L} g = 0$ propagates along a finite chain to give
\[
\|g\|_{L^2(B_{\eta/2})} \le C (J^2 \varepsilon)^\sigma M_*.
\]
Passing back from $g$ to $\tilde{v}$ gives $\|\tilde{v}\|_{L^2(B_{\eta/2} \cap \{s > 0\})} \le C (J^2 \varepsilon)^\sigma M_*$. Both even reflection ($\alpha < \infty$) and odd reflection ($\alpha = \infty$) satisfy $|\tilde{v}(z, -s)| = |\tilde{v}(z, s)|$, so the same $L^2$ estimate holds on $B_{\eta/2} \cap \{s < 0\}$. Moser local boundedness \eqref{eq:4.16} then implies $\operatorname*{ess\,sup}_{B_{\eta/4}} |\tilde{v}| \le C (J^2 \varepsilon)^\sigma M_*$. Comparing this with $M_* \le e^{L_\eta \mathcal{N}} \operatorname*{ess\,sup}_{B_{\eta/4}} |\tilde{v}|$, we arrive at
\[
1 \le C e^{C_\eta \mathcal{N}} J^{C - c\sigma\mathcal{N}} < \frac{1}{2}
\]
once $\mathcal{N}_0$ and $J_0$ are chosen sufficiently large. That contradiction proves \eqref{eq:4.22}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:4.5}]
We argue by contradiction as in \cite[Lemma~3.2]{LTY26}. Suppose there exist admissible cubes $Q_j$ with $\ell_j = \ell(Q_j) \le j^{-1}$, odd integers $J_j \ge j$, parameters $\alpha_j \in [0, \infty]$, and reflected solutions $v_j$ with $\mathcal{N}(Q_j) \le \mathcal{N}_0$ such that every $q \in \mathcal{B}_{J_j}(Q_j)$ contains a zero in $q^+$. Passing to a subsequence, we assume either that all $\alpha_j < \infty$ (even reflection) or that all $\alpha_j = \infty$ (Dirichlet odd reflection). Transport $Q_j$ to $[-1/2, 1/2]^3$. The rescaled data satisfy
\[
A_j \to A_*, \quad b_j \to b_* > 0, \quad
\tilde{\mathcal{V}}_j = \ell_j^2 \mathcal{V}_j \to 0, \quad
m_j := \alpha_j \ell_j \to m_* \in [0, \infty],
\]
where $A_*$ is constant, block-diagonal, and positive definite, $b_*$ is constant, $\|\nabla A_j\|_\infty + \|\nabla' b_j\|_\infty \le C \ell_j$, and $m_j = \infty$ in the Dirichlet case.

Normalize so that $\operatorname*{ess\,sup}_{B_{1/4}} |v_j| = 1$. Then $\operatorname*{ess\,sup}_{B_{1/2}} |v_j| \le M_0 = C(\mathcal{N}_0)$, and Caccioppoli's inequality gives uniform $H^1$ bounds with the nonnegative term $\tilde{\mathcal{V}}_j v_j^2$ kept on the left side. Cover $B_{1/4}$ by finitely many smaller balls and combine \eqref{eq:4.16} with the symmetry $|v_j(z, -s)| = |v_j(z, s)|$. This gives the uniform lower mass bound
\[
1 \le C \|v_j\|_{L^2(B_{3/8}^+)}.
\]
By Rellich compactness in $L^2(B_{3/8}^+)$ and interior De Giorgi--Nash--Moser H\"older estimates, a subsequence converges strongly in $L^2(B_{3/8}^+)$ and locally uniformly on $B_{3/8}^+$ to a nonzero limit $v_* \in H^1(B_{3/8}^+)$. Since $\tilde{\mathcal{V}}_j \to 0$ uniformly, $v_*$ solves $\operatorname{div}(A_* \nabla v_*) = 0$ in $B_{3/8}^+$ with boundary condition
\[
(A_*)_{33} \partial_s v_* = m_* b_* v_* \quad (m_* < \infty),
\qquad
v_* = 0 \quad (m_* = \infty)
\]
on $\Pi$. In the limit $m_* = \infty$, the trace vanishes directly when $\alpha_j = \infty$, and follows from $\|\operatorname{Tr} v_j\|_{L^2(D')}^2 \le C m_j^{-1} \to 0$ when $\alpha_j < \infty$ with $m_j \to \infty$.

Apply unique continuation across $\Pi$ for $\operatorname{div}(A_* \nabla \cdot)$ as in \cite[eq.~(3.6)]{LTY26}. After replacing $v_j$ by $-v_j$ if needed, we find concentric boundary disks $U' \Subset U \subset \Pi \cap B_{3/8}$ and constants $c_*, H_0 > 0$ such that
\[
v_*(z, H) \ge c_* H
\qquad \text{for all } z \in U \text{ and } 0 < H \le H_0.
\]
Pick $R > 0$ with $B'(z_0, R) \subset U$ for all $z_0 \in U'$. On $C_{z_0} := B'(z_0, R) \times (0, H)$, introduce the quadratic barrier
\[
P_{z_0}(z, s) := c s + K s^2 - B |z - z_0|^2
\]
with the parameter choices of \cite[p.~15]{LTY26}. Then $2 K (A_j)_{33} - 2 B \sum_{\alpha < 3} (A_j)_{\alpha\alpha} \ge 2$, while $P_{z_0} \le -M_0 \le v_j$ on the lateral boundary and $P_{z_0} \le c_* H / 2 \le v_j$ on the top $\{s = H\}$.

Because $|P_{z_0}| \le 1 + B R^2$ on $C_{z_0}$ and $\|\tilde{\mathcal{V}}_j\|_\infty = O(\ell_j^2) \to 0$, every sufficiently large $j$ obeys
\begin{equation}\label{eq:4.24}
\operatorname{div}(A_j \nabla P_{z_0}) - \tilde{\mathcal{V}}_j P_{z_0}
\ge 2 - O(\ell_j) - O(\ell_j^2) \ge 1 > 0
\qquad \text{in } C_{z_0}.
\end{equation}
Put $w := (P_{z_0} - v_j)_+$ on $C_{z_0}$, so $w = 0$ on the top and lateral sides of $C_{z_0}$. When $\alpha_j < \infty$, the barrier satisfies $-e_3 \cdot A_j \nabla P_{z_0} + m_j b_j P_{z_0} = -c(A_j)_{33} - m_j b_j B |z - z_0|^2 \le 0$ along $\{s = 0\}$, and using $w$ as a test function gives
\[
\int_{C_{z_0}} \bigl(A_j \nabla w \cdot \nabla w
+ \tilde{\mathcal{V}}_j w^2\bigr)\,dy
+ m_j \int_{B'(z_0, R)} b_j w(z, 0)^2\,dz \le 0.
\]
In the Dirichlet case ($\alpha_j = \infty$), the barrier satisfies $P_{z_0}(z, 0) = -B |z - z_0|^2 \le 0 = v_j(z, 0)$ on $\{s = 0\}$. Then $w \in H_0^1(C_{z_0})$ vanishes on all of $\partial C_{z_0}$, so testing gives
\[
\int_{C_{z_0}} \bigl(A_j \nabla w \cdot \nabla w
+ \tilde{\mathcal{V}}_j w^2\bigr)\,dy \le 0.
\]
In both cases $w = 0$ on $C_{z_0}$. We deduce that $v_j(z_0, s) \ge c s + K s^2 > 0$ for all $z_0 \in U'$ and $0 < s < H$. For large $j$, this contradicts the assumption that every $q^+ \subset U' \times (0, H)$ contains a zero.
\end{proof}

\begin{proof}[Choice of the constants in the proof of Lemma~\ref{lem:5.1}]
Lemma \ref{lem:2.1} gives a finite ambient smooth isothermal atlas $\{(W_\beta, \psi_\beta)\}_{\beta=1}^{N_0}$ covering $\overline{M}$, with uniform conformal bounds \eqref{eq:2.1}, bi-Lipschitz constant $\Theta_0 \ge 1$, and Lebesgue number $\delta_{\mathrm{iso}} > 0$. On $U$, $\Phi(x_1, t, s) = (\Phi_M(x_1, s), t)$ is uniformly bi-Lipschitz into $(M \times \mathbb{R}, \bar{g})$ with constant $\Theta_1 \ge 1$, and the normalized ellipsoids $\mathcal{E}_p(r)$ are uniformly $\Theta_2$-comparable to Euclidean $y$-balls $B(p, r)$ ($\Theta_2 \ge 1$). For any admissible cube $Q \subset U_0$ of side $\ell := \ell(Q) \le \ell_1$, the projection $\pi_M(\Phi(\overline{U(Q)})) \subset M^\circ$ is the $\Phi_M$-image of
\[
R_M(Q) := I_{x_1}(Q) \times \left[\frac{\ell}{2J}, \frac{\ell}{2}\right].
\]
Every $x \in \pi_M(\Phi(\overline{U(Q)}))$ lies at $g$-distance at least $c_1 \ell / J$ from $\partial M$, where $c_1 := (2 \Theta_1)^{-1}$. Write $\delta_{\mathrm{chart}} > 0$ for the minimum $\hat{g}$-distance from $\overline{W_\beta^0}$ to $\partial W_\beta$ across $\beta = 1, \dots, N_0$. Choose $\ell_1 > 0$ so that
\[
\Theta_1 \ell_1
< \min\{\delta_{\mathrm{iso}} / 4,\ \delta_{\mathrm{chart}} / 4\}.
\]
This places $\pi_M(\Phi(\overline{U(Q)}))$ inside a single ambient smooth isothermal chart $W_\beta^0 \Subset W_\beta$ from Lemma \ref{lem:2.1}, with chart-boundary margin at least $\delta_{\mathrm{chart}}$.

In case (ii) of the lemma, $\Theta_2$ and $K_0$ depend also on bounds for the coefficients of the lifted equation. We choose the constants in this order. Pick $a > 0$ small enough in terms of $\Theta_0, \Theta_1, \Theta_2$, and then fix an integer $m_0 \ge 2$ large enough that $2^{m_0} a$ exceeds the bi-Lipschitz comparison constant times $R$. For any $\ell_0 > 0$ meeting the margins below, set
\[
r_{\mathrm{in}} := a \ell_0, \qquad
r_{\mathrm{out}} := 2^{m_0} r_{\mathrm{in}} = 2^{m_0} a \ell_0.
\]
For every $p_0 = \Phi^{-1}(x_0, t_0) \in \overline{U(Q)}$, our choice of $a$ gives \eqref{eq:5.4} and keeps $\mathcal{E}_{p_0}(2 r_{\mathrm{in}}) \subset U \cap \{s > 0\}$, while our choice of $m_0$ gives \eqref{eq:5.5}. Next choose $c_J > 0$ small enough that $\ell_0 := c_J \ell$ obeys
\[
\begin{aligned}
\ell_0 &\in (0, \min\{1, \ell/4\}], \qquad 2^{m_0} a c_J < K_0, \\
2 R \Theta_0 c_J &< c_1 / J, \qquad
2 R \Theta_0 c_J < \delta_{\mathrm{chart}} / (2 \ell_1).
\end{aligned}
\]
These inequalities give $r_{\mathrm{out}} < K_0 \ell$ and make $\Omega_{Q_0} := D_{2R\ell_0}(x_{Q_0})$ a connected open disk with $\psi_\beta^{-1}(\Omega_{Q_0}) \Subset M^\circ \cap W_\beta$ for all $x_0 \in \pi_M(\Phi(\overline{U(Q)}))$.
\end{proof}

\section{Proofs for Section~\ref{sec:6}: Potentials and Signed Robin Coefficients}
\label{app:D}

\begin{proof}[Proof of Lemma~\ref{lem:6.1}]
Cover $\Gamma_R$ by finitely many smooth ambient coordinate charts $(U_\iota, \xi_\iota)$ of $\widehat{M}$ from Lemma \ref{lem:2.1}, chosen disjoint from $\Gamma_D$, in which $U_\iota \cap M^\circ = \{y_2 > f_\iota(y_1)\}$ for a $C^{2,1}$ graph $f_\iota : I_\iota \to \mathbb{R}$. Inside each chart, put $\tilde{s}_\iota(y_1, y_2) := y_2 - f_\iota(y_1) \in C^{2,1}(U_\iota)$. Along $\{y_2 = f_\iota(y_1)\}$, the outward $g$-unit normal is $\nu = -\nabla_g \tilde{s}_\iota / |\nabla_g \tilde{s}_\iota|_g$. Write
\[
a_\iota(y_1) := -\partial_\nu \tilde{s}_\iota
= |\nabla_g \tilde{s}_\iota|_g, \qquad
\psi_\iota(y_1) := -\frac{\tau(y_1, f_\iota(y_1))}{a_\iota(y_1)}.
\]
Because $\tilde{s}_\iota \in C^{2,1}$ and $g \in C^\infty$, the gradient $\nabla_g \tilde{s}_\iota$ is $C^{1,1}$. Hence $a_\iota \in C^{1,1}(I_\iota)$ stays bounded away from zero, and we may extend $\psi_\iota \in C^{1,1}(I_\iota)$ to a compactly supported $C^{1,1}$ function on $\mathbb{R}$.

Pick an even nonnegative bump $\eta \in C_c^\infty((-1, 1))$ with $\int_{\mathbb{R}} \eta(\zeta)\,d\zeta = 1$; by symmetry, $\int_{\mathbb{R}} \zeta \eta(\zeta)\,d\zeta = 0$. Writing $\eta_s(\zeta) := s^{-1}\eta(\zeta / s)$ for $s > 0$, set
\begin{equation}\label{eq:6.6}
F_\iota(y_1, s) := s\,(\eta_s * \psi_\iota)(y_1) \quad (s > 0), \qquad F_\iota(y_1, 0) := 0.
\end{equation}
For every $s > 0$ and $j \ge 1$, differentiating the zero- and first-moment identities in $s$ gives $\int \partial_s^j \eta_s(z)\,dz = 0$ and $\int z\,\partial_s^j \eta_s(z)\,dz = 0$, while scaling gives $\int |z|^2 |\partial_s^j \eta_s(z)|\,dz \le C s^{2 - j}$. Using the Taylor bound $\psi_\iota(y_1 - z) - \psi_\iota(y_1) + z \psi_\iota'(y_1) = O(|z|^2 \|\psi_\iota''\|_\infty)$ together with $\psi_\iota'' \in L^\infty(\mathbb{R})$, we obtain the third-order estimate
\begin{equation}\label{eq:6.7}
|\partial_{y_1}^{3-j} \partial_s^j F_\iota(y_1, s)| \le C \|\psi_\iota''\|_{L^\infty(\mathbb{R})} \qquad (j = 0, 1, 2, 3).
\end{equation}

To check \eqref{eq:6.7}, note that $\partial_{y_1}^3 F_\iota = s(\eta_s' * \psi_\iota'')$ and $\partial_{y_1}^2 \partial_s F_\iota = \eta_s * \psi_\iota'' + s \partial_s(\eta_s * \psi_\iota'')$ stay bounded by $C\|\psi_\iota''\|_\infty$ since $\int |\eta_s'|$ and $\int |\partial_s \eta_s|$ are $O(s^{-1})$. Next, $\partial_{y_1} \partial_s^2 F_\iota = 2\partial_s(\eta_s * \psi_\iota') + s\partial_s^2(\eta_s * \psi_\iota')$ is controlled by $|\psi_\iota'(y_1 - z) - \psi_\iota'(y_1)| \le |z|\|\psi_\iota''\|_\infty$ and $\int \partial_s^j \eta_s = 0$.

The bound for $\partial_s^3 F_\iota = 3\partial_s^2(\eta_s * \psi_\iota) + s\partial_s^3(\eta_s * \psi_\iota)$ comes straight from the second-order Taylor remainder above. Hence $F_\iota \in C^{2,1}(\mathbb{R} \times [0, \infty))$, $F_\iota(y_1, 0) = 0$, and $\partial_s F_\iota(y_1, 0) = \psi_\iota(y_1)$.

Pull $F_\iota$ back via $\phi_\iota(y_1, y_2) := F_\iota(y_1, \tilde{s}_\iota(y_1, y_2)) \in C^{2,1}(\overline{U_\iota \cap M})$. Along $\Gamma_R \cap U_\iota$, we get $\phi_\iota = 0$ and $\partial_\nu \phi_\iota = \psi_\iota(y_1)\,\partial_\nu \tilde{s}_\iota = \tau$. Pick a smooth partition of unity $\{\chi_\iota\} \subset C_c^\infty(U_\iota)$ on a neighborhood of $\Gamma_R$ disjoint from $\Gamma_D$, and set $\phi := \sum_\iota \chi_\iota \phi_\iota \in C^{2,1}(\overline{M})$.

By construction $\phi \equiv 0$ near $\Gamma_D$, while on $\Gamma_R$ we have $\phi = 0$ and $\partial_\nu \phi = \sum_\iota (\chi_\iota \partial_\nu \phi_\iota + (\partial_\nu \chi_\iota)\phi_\iota) = \sum_\iota \chi_\iota \tau = \tau$. This establishes \eqref{eq:6.5}. Since $g$ is smooth and $\phi$ is $C^{2,1}$, the Laplacian $\Delta_g \phi$ is globally Lipschitz on $\overline{M}$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:1.4}(a)]
Take a real-valued potential $V \in C^\infty(\overline{M})$, a boundary weight $\sigma \in C^{0,1}(\partial M)$ with $\sigma \ge \sigma_0 > 0$, and a nontrivial real eigenfunction $u$ of \eqref{eq:1.9} with eigenvalue $\lambda \in \mathbb{R}$ and parameters $\boldsymbol{\alpha} \in [0, \infty]^m$. Testing the weak formulation on $H^1_{\Gamma_D}(M)$ against $u$ and using $\alpha_j \ge 0$, $\sigma > 0$ gives
\[
\begin{aligned}
\lambda \int_M u^2\,d\operatorname{vol}_g
&= \int_M \bigl(|\nabla_g u|_g^2 + V u^2\bigr)\,d\operatorname{vol}_g + \sum_{\alpha_j < \infty} \alpha_j \int_{\Gamma_j} \sigma u^2\,d\sigma_g \\
&\ge -\|V\|_{L^\infty(M)} \int_M u^2\,d\operatorname{vol}_g,
\end{aligned}
\]
so every eigenvalue satisfies $\lambda \ge -\|V\|_{L^\infty(M)}$. We define the positive shift parameter, lifted frequency, and shifted potential by
\begin{equation}\label{eq:6.1}
\begin{aligned}
M_0 &:= \|V\|_{L^\infty(M)} + 1 \ge 1, \qquad k := \sqrt{\lambda + M_0} \ge 1, \\
q(x) &:= V(x) + M_0 \in [1, 2 M_0].
\end{aligned}
\end{equation}
Since $M_0$ depends only on $\|V\|_{L^\infty(M)}$, we have $1 \le k \le C(V)(1 + \sqrt{\lambda_+})$, and $q \in C^\infty(\overline{M})$ is strictly positive and smooth up to $\partial M$.

Form the lifted function
\begin{equation}\label{eq:6.2}
h(x, t) := e^{k t} u(x) \qquad \text{on } D = M^\circ \times \mathbb{R}.
\end{equation}
Since $\partial_t^2 h = k^2 h = (\lambda + M_0) h$ and $-\Delta_g u + V u = \lambda u$, the lift $h$ solves
\begin{equation}\label{eq:6.3}
-\Delta_{\bar{g}} h + q(x) h = 0 \quad \text{in } D, \qquad \mathcal{B}_{\alpha_j \sigma} h = 0 \quad \text{on } \Gamma_j \times \mathbb{R} \quad (j = 1, \dots, m).
\end{equation}
Pulling \eqref{eq:6.3} back along each curved $C^{1,1}$ collar chart $\Phi$ of Lemma \ref{lem:2.2} and reflecting evenly ($\alpha_j < \infty$) or oddly ($\alpha_j = \infty$) yields a solution $v$ of \eqref{eq:2.10}--\eqref{eq:2.11} with $\widetilde{A} = A$ and evenly extended potential $\mathcal{V}(y) := \sqrt{\det G(y)}\,(q \circ \Phi_M)(y)$. Because $q \in [1, 2M_0]$ lies in $C^\infty(\overline{M})$ and $\sqrt{\det G}$ is Lipschitz and uniformly positive on $U$, we have $0 < q_{\min} \le \mathcal{V}(y) \le q_{\max}$ and $\|\mathcal{V}\|_{C^{0,1}} \le L_{\mathcal{V}}$ with constants depending only on $(M, g, V)$, independent of $\lambda$ and $\boldsymbol{\alpha} \in [0, \infty]^m$.

Propositions \ref{prop:4.1} and \ref{prop:4.3} together with Lemmas \ref{lem:4.2}, \ref{lem:4.4}, and \ref{lem:4.5} apply directly to $v$, so we get the global doubling bound $D_p(r) \le C(1 + k) \le C'(1 + \sqrt{\lambda_+})$ uniformly in $\boldsymbol{\alpha} \in [0, \infty]^m$. Meanwhile, in each ambient smooth isothermal chart $(W_\beta, \psi_\beta)$ of Lemma \ref{lem:2.1}, $V \circ \psi_\beta^{-1}$ has uniform $W^{1,\infty}$ norm controlled by $(M, g, V)$, so the effective frequency of Corollary \ref{cor:3.4} satisfies $k_{\lambda, V} = \sqrt{|\lambda| + 1 + \|V\|_{W^{1,\infty}}} \le C(M, g, V)(1 + \sqrt{\lambda_+})$ (since $\lambda \ge -\|V\|_{L^\infty}$). We set $k_{\mathrm{eff}} := \max\{k, k_{\lambda, V}\} \le C(M, g, V)(1 + \sqrt{\lambda_+})$ and apply Lemma~\ref{lem:5.1}, Proposition~\ref{prop:5.2}, and Theorem~\ref{thm:1.2}(b) on the collar and interior region exactly as in \eqref{eq:5.17}--\eqref{eq:5.18} to get
\begin{equation}\label{eq:6.4}
\mathcal{H}_g^1(Z_u) \le C(M, g, V, \sigma)\bigl(1 + k_{\mathrm{eff}}\bigr) \le C'(M, g, V, \sigma)\bigl(1 + \sqrt{\lambda_+}\bigr),
\end{equation}
uniformly over all $\lambda \in \mathbb{R}$ and all $\boldsymbol{\alpha} \in [0, \infty]^m$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:1.4}(b)]
Take the gauge function $\phi \in C^{2,1}(\overline{M})$ from Lemma~\ref{lem:6.1}, and set
\begin{equation}\label{eq:6.8}
w(x) := e^{\phi(x)} u(x), \qquad \omega(x) := e^{-2\phi(x)} \in C^{2,1}(\overline{M}).
\end{equation}
Since $e^{\phi} > 0$ everywhere on $\overline{M}$, the nodal sets agree identically: $Z_w = Z_u$. On $\Gamma_D$ we have $w = e^\phi u = 0$, while on $\Gamma_R$ the relations $\partial_\nu \phi = \tau$ and $\partial_\nu u + \tau u = 0$ convert the Robin condition into the pure Neumann condition
\begin{equation}\label{eq:6.9}
\partial_\nu w = e^\phi (\partial_\nu u + (\partial_\nu \phi) u) = e^\phi (\partial_\nu u + \tau u) = 0 \qquad \text{on } \Gamma_R.
\end{equation}

Inside $M^\circ$, using $\nabla_g w = e^\phi(\nabla_g u + u \nabla_g \phi)$ gives
\begin{equation}\label{eq:6.10}
\operatorname{div}_g\bigl(e^{-2\phi}\nabla_g w\bigr) = \operatorname{div}_g\bigl(e^{-\phi}\nabla_g u + e^{-\phi} u \nabla_g \phi\bigr) = e^{-\phi}\bigl(\Delta_g u + u \Delta_g \phi - u |\nabla_g \phi|_g^2\bigr).
\end{equation}
Inserting $\Delta_g u = (V - \lambda) u$ and $u = e^{-\phi} w$ into \eqref{eq:6.10} leads to
\begin{equation}\label{eq:6.11}
-\operatorname{div}_g\bigl(\omega \nabla_g w\bigr) + \omega\bigl(V + \Delta_g \phi - |\nabla_g \phi|_g^2\bigr) w = \lambda \omega w \qquad \text{in } M^\circ,
\end{equation}
with $w = 0$ on $\Gamma_D$ and $\partial_\nu w = 0$ on $\Gamma_R$. Putting $W(x) := V(x) + \Delta_g \phi(x) - |\nabla_g \phi(x)|_g^2$, Lemma~\ref{lem:6.1} shows that $W \in C^{0,1}(\overline{M})$ is globally Lipschitz on $\overline{M}$, and testing \eqref{eq:6.11} against $w$ implies $\lambda \ge -\|W\|_{L^\infty(M)}$.

Set $M_1 := \|W\|_{L^\infty(M)} + 1 \ge 1$ (depending only on $(M, g, V, \tau)$), define
\begin{equation}\label{eq:6.12}
k := \sqrt{\lambda + M_1} \ge 1, \qquad q_1(x) := \omega(x)\bigl(W(x) + M_1\bigr) \in C^{0,1}(\overline{M}),
\end{equation}
and lift $w$ to $h_w(x, t) := e^{k t} w(x)$ on $D = M^\circ \times \mathbb{R}$. Because $\omega > 0$ does not depend on $t$, we have $-\operatorname{div}_{\bar{g}}(\omega \nabla_{\bar{g}} h_w) = -\operatorname{div}_g(\omega \nabla_g h_w) - \omega \partial_t^2 h_w$. Thus \eqref{eq:6.11} becomes
\begin{equation}\label{eq:6.13}
\begin{aligned}
-\operatorname{div}_{\bar{g}}\bigl(\omega \nabla_{\bar{g}} h_w\bigr) + q_1(x) h_w &= 0 \quad \text{in } D, \\
\partial_{\nu_{\bar{g}}} h_w = 0 \quad \text{on } \Gamma_R \times \mathbb{R}, &\qquad h_w = 0 \quad \text{on } \Gamma_D \times \mathbb{R},
\end{aligned}
\end{equation}
where $q_1 \in C^{0,1}(\overline{M})$ satisfies $0 < q_{\min} \le q_1(x) \le q_{\max}$ on $\overline{M}$ with constants depending only on $(M, g, V, \tau)$.

We pull \eqref{eq:6.13} back along the curved $C^{1,1}$ collar map $\Phi$ of Lemma \ref{lem:2.2} and reflect evenly on $\Gamma_R$ and oddly on $\Gamma_D$. The pullback $v = h_w \circ \Phi$ solves the interface-free equation \eqref{eq:2.11} with $\alpha_j = 0$ on $\Gamma_R$, $\alpha_j = \infty$ on $\Gamma_D$, and coefficients
\[
\tilde{b} \equiv 0, \qquad
\widetilde{A}(y) = (\omega \circ \Phi_M)(y) A(y), \qquad
\mathcal{V}(y) = \sqrt{\det G(y)}\,(q_1 \circ \Phi_M)(y).
\]
Here $\widetilde{A}$ is symmetric, uniformly elliptic, and Lipschitz, while $\mathcal{V}$ is strictly positive and Lipschitz. We apply Propositions \ref{prop:4.1} and \ref{prop:4.3} together with Lemmas \ref{lem:4.2}, \ref{lem:4.4}, and \ref{lem:4.5} directly to $v$, so we get the global doubling bound $D_p(r) \le C(1 + k) \le C'(1 + \sqrt{\lambda_+})$ on the doubled slab, and the sum over boundary cubes in Section~\ref{sec:5.2} works for $v$ without change.

On every layer $U(Q)$ of an active cube $Q$ and every interior isothermal square covering $K_{\mathrm{int}}$, we apply Corollary \ref{cor:3.4} directly to the original smooth eigenfunction $u$ on $\psi_\beta(W_\beta \cap M^\circ)$, where $u$ solves
\[
\Delta(u \circ \psi_\beta^{-1})
+ p_\beta\bigl(\lambda - V \circ \psi_\beta^{-1}\bigr)
(u \circ \psi_\beta^{-1}) = 0,
\]
so no $C^\infty$ regularity of $\phi$ is needed. Since $u = e^{-\phi} w$ and $e^{-\|\phi\|_\infty} \le e^{-\phi(x)} \le e^{\|\phi\|_\infty}$ on $\overline{M}$, the unweighted two-dimensional $L^2$ growth of $u$ differs from that of $w$ by at most $2\|\phi\|_\infty$:
\begin{equation}\label{eq:6.14}
\begin{aligned}
E_u(Q_0, 0)
&= \log \frac{\|u \circ \psi_\beta^{-1}\|_{L^2(D_{R\ell_0})}}{\|u \circ \psi_\beta^{-1}\|_{L^2(D_{\ell_0})}}
\le 2\|\phi\|_{L^\infty(M)} + \log \frac{\|w \circ \psi_\beta^{-1}\|_{L^2(D_{R\ell_0})}}{\|w \circ \psi_\beta^{-1}\|_{L^2(D_{\ell_0})}} \\
&\le 2\|\phi\|_{L^\infty(M)} + C_0 + k \ell_0 + m_0 \mathcal{N}_v(Q),
\end{aligned}
\end{equation}
where the last step is \eqref{eq:5.8} for the lift $h_w(x, t) = e^{k t} w(x)$.

We have $Z_u = Z_w$, and $\{v = 0\} \cap q^+ = \emptyset$ implies $Z_u \cap \pi_M(\Phi(q^+)) = \emptyset$. We apply Lemma~\ref{lem:5.1} in its shifted case (ii) and Proposition~\ref{prop:5.2} to $Z_u$ with $k_{\mathrm{eff}} = \max\{k, k_{\lambda, V}\} \le C(M, g, V, \tau)(1 + \sqrt{\lambda_+})$, which holds even when $V \equiv 0$ and $\lambda$ may be negative. So we get
\[
\mathcal{H}_g^1(Z_u) \le C(M, g, V, \tau)\bigl(1 + \sqrt{\lambda_+}\bigr).
\]
Since $\partial M$ has finitely many connected components, we take the maximum over all $2^m$ partitions $\partial M = \Gamma_D \sqcup \Gamma_R$ to remove any dependence on the partition and complete the proof of Theorem \ref{thm:1.4}(b).
\end{proof}

\begin{proof}[Proof of Remark~\ref{rem:1.6}]
Let $\|\tau\|_{C^{1,1}(\partial M)} \le T$. In the proof of Lemma~\ref{lem:6.1} we extend $\psi_\iota$ to $\mathbb{R}$ by a fixed linear extension operator, so the construction is linear in $\tau$. At $s = 0$ the only nonzero derivatives of $F_\iota$ of order at most two are $\partial_s F_\iota = \psi_\iota$ and $\partial_{y_1}\partial_s F_\iota = \psi_\iota'$, since $\eta$ has integral one and vanishing first moment. The charts use only a bounded range of $s$, and when we integrate \eqref{eq:6.7} from $s = 0$ over this range we bound all derivatives of order at most two by $C\|\psi_\iota\|_{C^{1,1}}$ and get
\[
\|\phi\|_{C^{2,1}(\overline{M})} \le C(M, g)\, T .
\]
Hence $\omega = e^{-2\phi}$ lies between two positive constants that depend only on $(M, g, T)$. Likewise, the Lipschitz norms of $\omega$ and $W$, the number $M_1$, and the upper and lower bounds for $q_1$ depend only on $(M, g, V, T)$. Moreover, $\tau$ enters the constants of Section~\ref{sec:4}, the bounds for $k$ and $k_{\lambda, V}$ by $C(1 + \sqrt{\lambda_+})$, and the comparison \eqref{eq:6.14} only through these quantities. In the compactness proof of Lemma~\ref{lem:4.5} the coefficients may vary along the sequence, since we use only their common bounds.
\end{proof}

\begingroup\raggedright

\endgroup

\end{document}